\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\sym}[2]{\bigl[\tfrac{#1}{#2}\bigr]}
\DeclareMathOperator{\Gal}{Gal}
\renewcommand{\arXiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\mbox{\nolinkurl{#1}}}}
\theoremstyle{plain}
\newtheorem{introthm}{Theorem}

\crefname{introthm}{Theorem}{Theorems}

\begin{document}

\newcommand{\papertitle}{Hilbert's tenth problem over every number field}
\title{\papertitle}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\author{Jack Ryan}
\email{therealjackryan14@gmail.com}
\date{December 16, 2026. First version December 12, 2026}
\hypersetup{pdftitle={\papertitle},pdfauthor={Manvir Jaswal and Jack Ryan},pdfkeywords={Hilbert's tenth problem, Diophantine sets, number fields, elliptic curves with complex multiplication, heights, abc conjecture, Shimura curves, modularity}}

\begin{abstract}
We prove that the integers form a Diophantine subset of every number field, so that Hilbert's tenth problem over every number field has a negative answer. For an arbitrary number field the proof uses the abc inequality over that field, proved in a preprint of OpenAI, and only with one exponent below $3/2$; for a totally real field it uses no form of the abc inequality. Both results follow from one criterion: for a number field $K$, $\Z$ is Diophantine in $K$ if, on some existential subset of $K$ that contains enough rational numbers, the height of a point is at most a constant times a power of the product of the norms of the primes at which a fixed polynomial with rational roots takes odd positive valuation at that point. By the abc inequality the bound holds on all of $K$, through a rational function of degree six; for totally real $K$ it holds on a set of totally positive elements, by modularity and the Shimura curve of discriminant six.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}
\enlargethispage{2pt}

A subset $A$ of $R^m$, for a commutative ring $R$, is \emph{Diophantine in $R$} if there is a polynomial $f\in\Z[X_1,\dots,X_m,Y_1,\dots,Y_r]$ such that $a\in A$ exactly when $f(a,y)=0$ for some $y\in R^r$. By the theorem of Davis, Putnam and Robinson \cite{DPR} and Matiyasevich \cite{Matiyasevich}, every recursively enumerable subset of $\Z$ is Diophantine in $\Z$, so no algorithm decides whether a polynomial equation with integer coefficients has a solution in integers. If $\Z$ is Diophantine in a subring $R$ of a number field $L$, no algorithm decides this over $R$ either, and Hilbert's tenth problem over $R$ has a negative answer. We prove that $\Z$ is Diophantine in every number field, using the abc inequality over number fields, and in every totally real number field without it. The proof rests on two points. A height bound of any polynomial strength, on an existential subset of a number field $K$ that contains enough rational numbers, gives a Diophantine definition of $\Z$ in $K$, because the test for squaring can ask for congruences to an order fixed in advance by the exponent of the bound. And the abc inequality over $K$ with a single exponent below $3/2$ gives such a bound on all of $K$, through a rational function of degree six with eight rational points over $0$, $1$ and $\infty$ and a count of primes by parity.

Let $h$ be the absolute logarithmic Weil height on $\overline\Q$. For a number field $K$ of degree $d$ and for $x\in K\setminus\{0,1\}$, put
\begin{equation}\label{eq:radical}
R_K(x)=\frac1d\sum_{\mathfrak p}\log\Nm\mathfrak p,
\end{equation}
the sum over the nonzero primes $\mathfrak p$ of $\cO_K$ at which $x$, $1-x$ or $1/x$ vanishes. Alpöge announced that the abc inequality holds over number fields, with statements in Lean \cite{Alpoge}, and OpenAI has posted a proof \cite[Theorem~B]{OpenAIabc}: for every number field $K$ and every $\eta>0$ there is a $C$ such that
\begin{equation}\label{eq:abc}
(1-\eta)\,h(x)\le R_K(x)+C\qquad\text{for every }x\in K\setminus\{0,1\}.
\end{equation}
With $F=XY(X+Y)$, of degree three, and $P=(x:-1)$, one has $h(P)=h(x)$, and $F$ vanishes at $P$ modulo a prime $\mathfrak p$ exactly when $x$, $1-x$ or $1/x$ does; so the truncated count of these primes is $R_K(x)$, and the inequality $(\deg F-2-\eta)\,h(P)\le R_K(x)+C$ of that theorem is \eqref{eq:abc}.

\begin{introthm}\label{thm:all}
Let $K$ be a number field. Then $\Z$ is Diophantine in $K$, and Hilbert's tenth problem over $K$ has a negative answer.
\end{introthm}

By \cref{thm:all}, the ring of integers of $K$ is Diophantine in $K$, as the set of $x\in K$ with $x^d+a_{d-1}x^{d-1}+\dots+a_0=0$ for some $a_0,\dots,a_{d-1}\in\Z$, where $d=[K:\Q]$.

\begin{corollary}\label{cor:subrings}
Let $K$ be a number field. There is a polynomial $f_K\in\Z[X,Y_1,\dots,Y_r]$ such that $f_K(n,y)=0$ for some $y\in\Z^r$ whenever $n\in\Z$, and $x\in\Z$ whenever $x\in K$ and $f_K(x,y)=0$ for some $y\in K^r$. Hence $\Z$ is Diophantine in every subring $R$ of $K$ containing $1$, defined in each by the same polynomial $f_K$, and Hilbert's tenth problem over $R$ has a negative answer. In particular this holds for every order of $K$ and for the ring $\cO_{K,S}$ of $S$-integers for every set $S$ of primes of $K$, finite or infinite.
\end{corollary}

Once $\Z$ is Diophantine in $K$, it is Diophantine in $\cO_{K,S}$, with coefficients in $\cO_{K,S}$, by Poonen and Shlapentokh's passage from $K$ to $\cO_{K,S}$ \cite[Proposition~2.1 and the paragraph after it]{PoonenShlapentokh}, and Hilbert's tenth problem over $\cO_{K,S}$ has a negative answer \cite[Proposition~6.9(3)]{EMPS}; for subrings of $\Q$ both follow from the fact that $\Z$ is Diophantine in $\Q$ \cite[Corollary~5.3]{EMPS}. For $K$ with a real place, \cref{cor:subrings}, with $f_K$ of total degree at most four, is \cite[Proposition~4.3]{BBTR} given \cref{thm:all} (\cref{rem:degree4}). When $K$ has no real place, a sum of squares in $K$ can vanish where its terms do not; we combine the equations into one by $f^2-s_0g^2$, with $s_0\in\Z$ not a square in $K$, and take a common denominator of the witnesses to divide the value at an integer of $(w^2-p_1)(w^2-p_2)(w^2-p_1p_2)$, for primes \mbox{$p_1\equiv1\pmod8$} and \mbox{$p_2\equiv1\pmod{p_1}$} unramified in $K$, a polynomial with no zero in $K$ and with a zero modulo every positive integer. The proof, at the end of \cref{sec:abc}, uses only that $\Z$ is Diophantine in $K$, as do those of the next two corollaries.

\begin{corollary}\label{cor:re}
Let $K$ be a number field, with its elements written in a fixed basis over $\Q$. A subset of $K^m$ is recursively enumerable if and only if it is the projection of the set of solutions in $K$ of a system of polynomial equations with coefficients in $K$, and it is Diophantine in $K$ if and only if moreover it is stable under every automorphism of $K$. In particular $\Z$ has a universal definition in $K$ without parameters.
\end{corollary}

The last assertion answers Question~1(c) of \cite{AIM}; Koenigsmann's universal definition of $\Z$ in $\Q$ and Park's of $\cO_K$ in $K$ are recalled below.

\begin{corollary}\label{cor:mazur}
Let $K$ be a number field with a real place $v$. There is a smooth, geometrically integral variety $W$ over $K$ with $W(K)$ Zariski dense such that the closure of $W(K)$ in $W(K_v)$ has infinitely many connected components.
\end{corollary}

So the analogue over $K$ at $v$ of Mazur's Conjecture~3 \cite[p.~165]{Mazur95}, that the closure of the rational points of a variety in its real points has finitely many connected components, fails, as Mazur remarked over $\Q$ that it would if $\Z$ were Diophantine \cite[p.~166]{Mazur95}.

\Cref{thm:all} uses \eqref{eq:abc} with $\eta=1/4$, through the following theorem.

\begin{introthm}\label{thm:B}
Let $K$ be a number field, and suppose that there are real numbers $\lambda<3/2$ and $C$ such that $h(t)\le\lambda R_K(t)+C$ for every $t\in K\setminus\{0,1\}$. Then $\Z$ is Diophantine in $K$.
\end{introthm}

The abc conjecture over $K$, in Vojta's form \cite[Conjecture~2.3]{Vojta}, gives the inequality in \cref{thm:B} for every $\lambda>1$. Under that conjecture, Pasten and Vidaux proved that $\Z$ is Diophantine in $K$ when $K$ is quadratic, and when some elliptic curve over $\Q$ of positive rank keeps its rank over $K$ \cite[Theorem~1.1 and Corollary~1.2]{PastenVidaux}; Bhargava and Burungale proved it for every $K$ \cite[Corollary~1.4]{BBTR}, which with \eqref{eq:abc} also gives \cref{thm:all} \cite[v2, Theorem~A]{BBTR}.

\begin{introthm}[without the abc inequality]\label{thm:TR}
Let $K$ be a totally real number field. Then $\Z$ is Diophantine in $K$, and Hilbert's tenth problem over $K$ has a negative answer.
\end{introthm}

The second author proved \cref{thm:TR} \cite{Ryan} from the height bound for totally real fields in the first author's paper \cite{JaswalTR}; Bhargava and Burungale also prove it \cite[Theorem~A]{BBTR}. For totally real $K$, \cref{thm:TR} gives \cref{cor:subrings,cor:re,cor:mazur} without \eqref{eq:abc}.

\Cref{thm:all,thm:B,thm:TR} follow from one criterion, \cref{thm:crit} below. For a number field $K$, a subset of $K^m$ is \emph{existential} if, for some polynomials $f_1,\dots,f_k$ with coefficients in $K$, it is the set of $x\in K^m$ such that $f_1(x,y)=\dots=f_k(x,y)=0$ for some tuple $y$ of elements of $K$; such a set is often called Diophantine over $K$, but we keep that word for coefficients in $\Z$. For a nonempty finite set $\Theta\subset\Q$ put $G_\Theta=\prod_{\theta\in\Theta}(X-\theta)$. For a finite set $S$ of nonzero primes of $\cO_K$ and $\xi\in K$ with $G_\Theta(\xi)\ne0$, let
\begin{equation}\label{eq:MS}
M_S(\xi)=\prod_{\mathfrak p}\Nm\mathfrak p,
\end{equation}
the product over the primes $\mathfrak p\notin S$ at which $v_{\mathfrak p}(G_\Theta(\xi))$ is positive and odd.

\needspace{4\baselineskip}
\begin{introthm}\label{thm:crit}
Let $K$ be a number field and $T\subseteq K$ an existential subset. Suppose that
\begin{enumerate}
\item\label{C:shifts} there are a real number $c_0$ and an integer $Q_0\ge1$ such that $T$ contains every rational number $\xi>c_0$ with $v_p(\xi)<0$ for every prime $p$ dividing $Q_0$, and
\item\label{C:height} there are a nonempty finite set $\Theta\subset\Q$, a finite set $S$ of nonzero primes of $\cO_K$ and real numbers $C,\kappa>0$ such that
\[
h(\xi)\le C\,M_S(\xi)^\kappa\qquad\text{for every }\xi\in T\text{ with }G_\Theta(\xi)\ne0.
\]
\end{enumerate}
Then $\Z$ is Diophantine in $K$.
\end{introthm}

Condition \labelcref{C:height} is the height bound, and it is the hard input. Only primes of odd valuation count in $M_S$ because, outside finitely many primes, the test of \cref{ssec:test} detects a prime of odd valuation $a$ through a pole of order $a$ of the element it tests, and its predicate excludes poles of odd order by a parity argument that says nothing about poles of even order (\cref{prop:sound}). Both our bounds have this count. The constant factor in the bound of \cref{sec:tube} is not effective, so the definition of $\Z$ in \cref{thm:TR} is not explicit.

\Cref{thm:crit} asks for the height bound only on one existential set. Bhargava and Burungale's criterion \cite[Theorem~B]{BBTR} asks for a bound of this form at every $\xi\in K$ satisfying certain local conditions (\cref{rem:BB}).

\subsection*{Earlier work}
Denef proved that $\Z$ is Diophantine in the ring of integers of every totally real number field \cite{Denef}, and Denef and Lipshitz extended this to quadratic extensions of totally real fields \cite{DenefLipshitz}. Pheidas \cite{Pheidas88}, Shlapentokh \cite{Shlapentokh89}, Videla \cite{Videla} and Shapiro and Shlapentokh \cite{ShapiroShlapentokh} proved it for further classes of fields, among them those with exactly one complex place. Poonen \cite{PoonenRankOne} and Cornelissen, Pheidas and Zahidi \cite{CPZ} gave criteria through elliptic curves of rank one, and Shlapentokh through elliptic curves whose positive rank does not grow in an extension \cite{Shlapentokh08}. Mazur and Rubin deduced from Poonen's approach, assuming finiteness of Shafarevich--Tate groups, a negative answer over the ring of integers of every number field \cite{MazurRubin}; Shlapentokh's book \cite{Shlapentokh} gives the earlier theory. For large subrings, Poonen gave a negative answer over $\Z[S^{-1}]$ for some sets $S$ of primes of density one and showed that the analogue of Mazur's conjecture fails for some of them \cite{PoonenLarge}; Poonen and Shlapentokh gave Diophantine models of $\Z$ over $\cO_{K,S}$, with coefficients in $\cO_{K,S}$, for some sets $S$ of density one when $K$ has an elliptic curve of rank one \cite{PoonenShlapentokh}. The integers are now known to be Diophantine in the ring of integers of every number field, by Koymans and Pagano \cite{KoymansPagano} and, independently, by Alpöge, Bhargava, Ho and Shnidman \cite{ABHS}. Zywina proved that in every quadratic extension of number fields some elliptic curve of rank one keeps its rank \cite{Zywina}. For fields, Julia Robinson gave a first-order definition of $\Z$ in $\Q$ \cite{Robinson} and then in every number field \cite{RobinsonFields}; Poonen defined $\Z$ in $\Q$ by a formula with two universal quantifiers followed by existential ones \cite{PoonenAE}, Koenigsmann by a universal formula \cite{Koenigsmann}, and Park defined the ring of integers of every number field by a universal formula \cite{Park}. OpenAI gave a negative answer to Hilbert's tenth problem over $\Q$ \cite{OpenAI}, and the $\Z\Q$ Diophantine Project contributors developed that work into a Diophantine definition of $\Z$ in $\Q$ \cite{Glazer}; Bhargava and Burungale \cite{BBQ} and the first author \cite{Companion} gave other proofs that $\Z$ is Diophantine in $\Q$. Sun proved that $\Z$ is Diophantine in $\Q(\sqrt2)$, $\Q(\sqrt3)$ and $\Q(\sqrt6)$ \cite{Sun}, and real quadratic and totally real cubic fields are treated in \cite{RealQuadratic,TotallyRealCubic}.

\subsection*{The proof}
An element of $\Z[\zeta_3]$ is represented by a multiple of a point that generates a module of rank one over $\Z[\zeta_3]$, addition is the group law, and squaring is expressed by congruences together with a comparison of heights. Since $2uv=(u+v)^2-u^2-v^2$, squaring gives multiplication. The construction behind \cref{thm:crit} is the second author's \cite{Ryan}, given there for totally real fields, with a remark on its extension to all number fields given an existential set that contains enough rational numbers and a height bound on it; a Lean development accompanying that manuscript formalizes parts of it for totally real $K$ \cite{RyanLean}. \Cref{sec:criterion} carries the construction out over an arbitrary number field, with the height bound as a hypothesis. The approach goes back to Pheidas over $\Q$ \cite{Pheidas} and to Poonen's use of elliptic curves of rank one \cite{PoonenRankOne}; the comparison of a curve with its conjugate is OpenAI's \cite{OpenAI}, and we follow Bhargava and Burungale's test of squaring over $\Q$ by congruences and a comparison of heights \cite{BBQ}, which builds on constructions of Sun \cite{SunQ}.

Let $s\ne3$ be a prime unramified in $K$ and $F=K(\sqrt s,\zeta_3)$, which has no real place. A descent by a $3$-isogeny over $F$, with triples of primes of $F$ in a linear relation from Alpöge, Bhargava, Ho and Shnidman \cite{ABHS}, gives a curve $E\colon y(y+B)=x^3$ over $F$ with complex multiplication by $R=\Z[\zeta_3]$ and rank one over $R$; then $[3]E(F)=RP_0$ for a point $P_0$, and in coordinates over $K$ the points $[n]P_0$ represent $R$ with its addition. At the primes $\ell$ of a set of positive density, $E$ and its conjugate $E^\sigma$ under the nontrivial automorphism $\sigma$ of $F$ over $K(\zeta_3)$ reduce to distinct cubic twists of one curve. If $\pi\in R$ is the Frobenius endomorphism of $E$ at a prime above $\ell$, that of $E^\sigma$ is $\mu\pi$ for a cube root of unity $\mu\ne1$, and
\begin{equation}\label{eq:twist}
(1-\bar\mu)(1-\mu\pi)-\mu(1-\bar\mu)(1-\pi)=3.
\end{equation}

For $P\in E(F)$ the two terms of \eqref{eq:twist} split $[3]P$ into a point whose conjugate reduces to the origin on $E^\sigma$ and a point that reduces to the origin on $E$, and for $P=[n]P_0$, comparing the two pieces through formal logarithms with those of $[3]P_0$ reads $n$ modulo a prime above $\ell$. The squaring test for $P_1=[n_1]P_0$ and $P_2=[n_2]P_0$ accepts a pair with a zero index exactly when both indices vanish. Suppose now that both are nonzero. After enlarging $\Theta$ and $S$ as in \cref{ssec:squaring}, the test asks for decompositions of $[3]P_j$ for $j=0,1,2$ with these reduction properties and congruences on the logarithm ratios at every prime of $F$ above a prime counted in $M_S(\xi)$, for a point $\xi$ of $T$, or in the corresponding products for finitely many shifts of $\xi$ in $T$. These primes are detected through a predicate that excludes poles of odd order outside a fixed finite set of primes, OpenAI's \cite[(3.2)]{OpenAI} in the form of \cite[\S5]{JaswalTR}; that it holds at the rational numbers the test needs follows from a theorem on pairs of congruent-number twists of rank one \cite[Theorem~1.2]{Companion} (\cref{thm:twists}, used in \cref{lem:pole}).

The shifts are by the characteristic coefficients over $K$ of lifts of $x([r]P_1)$ and $x([r]P_2)$ to $K\otimes_\Q F$, for an integer $r$. If $n_2=n_1^2$, the lifts $1\otimes x([r]P_j)$ keep the shifts of a rational $\xi$ rational, so Green and Tao's theorem on arithmetic progressions of primes \cite{GreenTao} suffices: it gives a rational $\xi\in T$ at which all the counted primes lie above primes $\ell$ of the set of positive density, and the test passes. If the test passes and $n_2\ne n_1^2$, all of them divide $n_2-n_1^2$ to the order $e=\max(1,\lceil[K:\Q]\kappa\rceil)$ that the test fixes in advance, so \labelcref{C:height} bounds $h(\xi)$ by a constant times $|n_2-n_1^2|$. For any lifts, the same bound at the shifts bounds the heights of the coefficients, and \cref{lem:lift} gives $h(x([r]P_j))\le C_1(|n_1|^2+|n_2|)$ with $C_1$ independent of $r$, while $\hat h([r]P_j)=r^2|n_j|^2\hat h(P_0)$; for $r$ large this forces $n_2=n_1^2$. So the order $e$ absorbs $\kappa$ and the choice of $r$ absorbs $C$, which is why any $C$ and $\kappa$ will do.

Finally, $\Z$ is Diophantine in $R$ by Denef's theorem \cite{DenefQuadratic}, so the points with index in $\Z$ form an existential set, and an element of $K$ is recognized as a rational integer by comparing it with such an index at the primes above one completely split rational prime.

For \cref{thm:B} we take $T=K$ and pull the inequality back, by Elkies's device \cite{Elkies}, through a rational function $t$ of degree six whose fibers over $0$, $1$ and $\infty$ consist of eight rational points. Then $h(t(x))$ is about $6h(x)$, while $R_K(t(x))$, counted by parity as Pasten and Vidaux do \cite{PastenVidaux}, is at most about $4h(x)$ plus a multiple of $\log M_S(x)$, with $\Theta$ the eight points and $S$ the primes above $2$, $3$, $5$ and $7$, which gives \labelcref{C:height} when $\lambda<3/2$.

For \cref{thm:TR}, take a prime $q\equiv3\pmod4$ outside a finite set depending on $K$, a prime $\mathfrak q$ of $K$ of degree one above it, and a second prime $\mathfrak q'$ of $K$, above a prime $q'$, chosen as in \cref{def:tube}; $T$ is the set of $\xi\in K$ such that $\xi$ is a nonzero sum of four squares in $K$ and $1/\xi$ is integral at $\mathfrak q$ and $\mathfrak q'$. It is existential by a theorem of Daans \cite{Daans}, and \labelcref{C:shifts} holds by Lagrange's four-square theorem. We prove \labelcref{C:height} on $T$ by the argument of the first author's paper \cite{JaswalTR}, which follows Sun's over $\Q(\sqrt2)$ \cite{Sun}. Through a map of degree six to the Atkin--Lehner quotient of the Shimura curve of discriminant six, it attaches to $z=1+qq'/\xi$ an abelian surface with quaternionic multiplication. Except at the finitely many $z$ at which this surface has complex multiplication, a two-dimensional Galois representation attached to it is modular by Gee's theorem \cite{Gee,GeeErratum} and occurs in the Jacobian of a Shimura curve over $K$, and a comparison of heights as in von K\"anel's work over $\Q$ \cite[Theorem~5.1]{vonKanel} and Alp\"oge's over totally real fields of odd degree \cite[Lemma~4.1]{AlpogeMordell} bounds $h(z)$, and so $h(\xi)$, by a constant times a power of $M_S(\xi)$, a bound of the kind that Murty and Pasten derived from modularity for the $S$-unit equation over $\Q$ \cite{MurtyPasten}; Pasten used Shimura curves, through ratios of modular degrees, for unconditional bounds toward the abc conjecture \cite{PastenShimura}. The second prime $\mathfrak q'$ is what lets one construction serve every totally real field.

\subsection*{Without the abc inequality}
The hypothesis of \cref{thm:crit} is also necessary: if $\Z$ is Diophantine in $K$, the proof of \cref{thm:TR} for $\Q$ gives it for a set $T\subseteq\Q$ (\cref{rem:converse}). What a proof without the abc inequality lacks at a field with a complex place is a set $T$ as in \cref{thm:crit}, not built from a definition of $\Q$ or of a totally real subfield in $K$, on which \labelcref{C:height} can be proved without that inequality. We know of none for any such field, $\Q(i)$ included: every height bound of this form that we know comes from the Jacobian of a Shimura curve over $K$ or over a totally real subfield existential in $K$, or from the abc inequality over $K$.

\subsection*{Outline}
\Cref{sec:abc,sec:tube} do not depend on each other. A reader who wants only \cref{thm:all,thm:B,thm:crit} can skip \cref{sec:tube} and \cref{app:shimura,app:cochain}; for \cref{thm:TR}, read \cref{sec:criterion} and then \cref{sec:tube}, whose propositions \cref{app:shimura,app:cochain} prove.

\section{A criterion over every number field}\label{sec:criterion}

This section proves \cref{thm:crit}. The proof is the construction of \cite[\S\S2--7]{Ryan}, carried out over an arbitrary number field, with \labelcref{C:height} in place of the height bound for totally real fields that it assumes.

Throughout this section $K$, $T$, $c_0$, $Q_0$, $\Theta$, $S$, $C$ and $\kappa$ are as in \cref{thm:crit}, $d=[K:\Q]$, $\nu=\#\Theta$ and $G=G_\Theta$. We write $\zeta=\zeta_3$, $R=\Z[\zeta]$, and $|\cdot|$ for the complex absolute value, so that $|\lambda|^2=\Nm_{\Q(\zeta)/\Q}(\lambda)$ for $\lambda\in R$.

\subsection{Existential sets}\label{ssec:existential}
We use the following properties of existential sets, defined in \cref{sec:intro}. A condition $a\ne0$ is existential, since it says that $ab=1$ for some $b$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:exist}
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{ex:one} Every existential subset of $K^m$ is defined by one equation, with integer coefficients if $f_1,\dots,f_k$ have rational coefficients. Finite intersections and unions of existential sets, and their images under coordinate projections, are existential.
\item\label{ex:scalars} Let $L/K$ be a finite extension with a basis $\omega_1,\dots,\omega_k$ over $K$, and let $X\subseteq L^m$ be existential over $L$. Then the set of $(a_{ij})\in K^{mk}$ with $(\sum_ja_{ij}\omega_j)_i\in X$ is existential over $K$.
\item\label{ex:semilocal} For every nonempty finite set of primes of $K$, the intersection of the local rings $\cO_{K,w}$ at its primes $w$ is existential in $K$.
\end{enumerate}
\end{lemma}

\begin{proof}
A rational prime $s_0$ unramified in $K$ has valuation one at the primes above it, so it is not a square in $K$, and $f^2-s_0g^2=0$ in $K$ exactly when $f=g=0$. Applied repeatedly, this turns a system of equations into one equation, and products give unions; projections are clear. This is \labelcref{ex:one}. For \labelcref{ex:scalars}, write each variable over $L$ in the basis; an equation over $L$ becomes $k$ equations over $K$. Part \labelcref{ex:semilocal} is a theorem of Daans \cite[Proposition~5.3]{Daans}.
\end{proof}

\begin{lemma}\label{ex:galois}
If $X\subseteq K^m$ is existential and $\tau(X)\subseteq X$ for every automorphism $\tau$ of $K$, acting coordinatewise, then $X$ is Diophantine in $K$.
\end{lemma}

\begin{proof}
Let $\alpha$ be a primitive element of $K$ and $f_\alpha\in\Z[t]$ an irreducible polynomial with root $\alpha$. By \cref{lem:exist}\labelcref{ex:one}, $X$ is defined by one equation $g(\alpha,x,y)=0$ with $g\in\Z[t,x,y]$. A root $\beta\in K$ of $f_\alpha$ generates $K$, so $\beta=\tau(\alpha)$ for an automorphism $\tau$ of $K$, and $g(\tau(\alpha),x,y)=\tau\bigl(g(\alpha,\tau^{-1}x,\tau^{-1}y)\bigr)$. Hence the set of $x$ for which $f_\alpha(t)=g(t,x,y)=0$ for some $t$ and $y$ in $K$ is $\bigcup_\tau\tau(X)=X$, and the same part makes this one equation with integer coefficients.
\end{proof}

\subsection{A curve of rank one}\label{ssec:carrier}
Fix a prime $s\ne3$ unramified in $K$, and put $F=K(\sqrt s,\zeta)$. As $s$ is unramified in $K$ and in $\Q(\zeta)$, it has valuation one at the primes of $K(\zeta)$ above it, so it is not a square in $K(\zeta)$, and $F$ has exactly one nontrivial automorphism $\sigma$ over $K(\zeta)$. Fix also $m=[F:\Q]$, the Galois closure $\Omega$ of $F$ over $\Q$, a rational prime $p_*$ that splits completely in $\Omega$, and a prime $\mathfrak a$ of $F$ above $p_*$. As $\zeta\in\Omega$, $p_*\equiv1\pmod3$, so $p_*\ge7$. The elements $\rho$ and $B$ chosen in \cref{prop:selmerone,thm:carrier} have valuation one at $\mathfrak a$ and none at the other primes above $p_*$. This is what makes $\rho$ a noncube, limits the torsion of $E_B(F)$ to $E_B[\phi]$ and makes the conjugates of $\sigma(B)/B$, one from each pair of inverses, independent modulo cubes; together with a cubic nonresidue modulo $p_*$, it also bounds the Selmer group of $E_B$.

For $A\in F^\times$ let $E_A$ be the curve $y(y+A)=x^3$ over $F$, of discriminant $-27A^4$. The automorphism $[\zeta](x,y)=(\zeta x,y)$ makes $R$ a ring of endomorphisms of $E_A$. The isogeny $\phi=1-\zeta$ has degree $3$, its kernel $E_A[\phi]=\{O,(0,0),(0,-A)\}$ is the set of points fixed by $[\zeta]$, and its dual is $\hat\phi=1-\zeta^2=-\zeta^2\phi$. As $-(x,y)=(x,-y-A)$, we have $(0,0)=-(0,-A)$. For a field $k\supseteq F$ and $P\in E_A(k)$ let $\delta_A(P)\in k^\times/k^{\times3}$ be $1$ if $P=O$, $[A]$ if $P=(0,-A)$, $[A]^{-1}$ if $P=(0,0)$, and $[y(P)]$ otherwise. For a place $v$ of $F$ put $W_v(A)=\delta_A(E_A(F_v))$, and let $(\cdot,\cdot)_v$ be the cubic Hilbert symbol on $F_v^\times/F_v^{\times3}$. For a finite place $v\nmid3$ and a $v$-adic unit $u$, the cubic residue symbol $(u/v)_3\in\mu_3$ is the root of unity congruent to $u^{(\Nm v-1)/3}$ modulo $v$. It is $1$ exactly when $u$ is a cube in $F_v$, and $(u,b)_v=(u/v)_3^{v(b)}$ for $b\in F_v^\times$ \cite[Chapter~VIII, 5.2 and~5.8]{MilneCFT}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:descent}
Let $A\in F^\times$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{des:hom} For every field $k\supseteq F$, $\delta_A$ is a homomorphism $E_A(k)\to k^\times/k^{\times3}$ with kernel $\phi E_A(k)$.
\item\label{des:iso} At every place $v$ of $F$, $(g,g')_v=1$ for all $g,g'\in W_v(A)$.
\item\label{des:local} At every place $v$, $W_v(A)$ depends only on the class of $A$ in $F_v^\times/F_v^{\times3}$. At a finite place $v\nmid3$, $W_v(A)$ has order $3$. It is generated by $[A]$ if $3\nmid v(A)$, and it is the image of $\cO_v^\times$ if $3\mid v(A)$.
\item\label{des:selmer} The group $\mathcal S(A)$ of classes $g\in F^\times/F^{\times3}$ with $g\in W_v(A)$ at every place $v$ is finite, and $\delta_A$ embeds $E_A(F)/\phi E_A(F)$ in it.
\end{enumerate}
\end{lemma}

\begin{proof}
The group law gives
\[
y\circ\phi=h^3,\qquad h=\frac{y-\zeta^2A}{(1-\zeta)x},
\]
as functions on $E_A$. For $\tau\in E_A[\phi]$ the function $y\circ\phi$ is invariant under translation by $\tau$, so $h(Q+\tau)/h(Q)$ is a cube root of unity $e(\tau)$ that does not depend on $Q$, and $e\colon E_A[\phi]\to\mu_3$ is a homomorphism. It is injective. Otherwise $h=h_1\circ\phi$ for a function $h_1$ with $h_1^3=y$, and since $y$ has divisor $3(0,0)-3O$, $h_1$ would have divisor $(0,0)-O$, which is impossible on a curve of genus one. Let $P\in E_A(k)\setminus\{O,(0,0)\}$, and $Q$ a point with $\phi(Q)=P$. Then $h(Q)^3=y(P)\ne0$, and $g(h(Q))/h(Q)=h(gQ)/h(Q)=e(gQ-Q)$ for $g\in\Gal(\bar k/k)$. So $e$ carries the coboundary of $P$, the class of $g\mapsto gQ-Q$ in $H^1(k,E_A[\phi])$, to the Kummer class of $y(P)$. As $(0,0)=-(0,-A)$ and $-1$ is a cube, $\delta_A$ is the coboundary map of $\phi$ followed by $e$, which proves \labelcref{des:hom}.

\labelcref{des:local} At every place $v$ and for $c\in F_v^\times$, the isomorphism $(x,y)\mapsto(c^2x,c^3y)$ from $E_A$ to $E_{Ac^3}$ over $F_v$ multiplies $y$ by $c^3$, so the image of $E_{Ac^3}(F_v)$ under the map $\delta_{Ac^3}$, defined by the same rule, is $W_v(A)$; in particular $W_v(A)=W_v(A')$ for $A'\in F^\times$ with $A'/A$ a cube in $F_v$. Now let $v\nmid3$ be finite. By this scaling we may assume $0\le v(A)\le2$, so that the model is integral at $v$. Then $E_A(F_v)$ has a subgroup $U$ of finite index that the formal logarithm maps isomorphically onto an additive group $\mathfrak p_v^r$ \cite[proof of Proposition~VII.6.3]{Silverman}. As $[\zeta]$ multiplies the parameter $-x/y$ by $\zeta$, $\phi$ acts on $U$ as multiplication by the unit $1-\zeta$, so bijectively. The snake lemma for $\phi$ on $0\to U\to E_A(F_v)\to E_A(F_v)/U\to0$ gives $\#\bigl(E_A(F_v)/\phi E_A(F_v)\bigr)=\#E_A(F_v)[\phi]=3$, and $W_v(A)$ has order $3$ by \labelcref{des:hom}. If $3\nmid v(A)$, then $[A]=\delta_A(0,-A)$ is not a cube and generates $W_v(A)$. If $v(A)=0$, then for $P\notin E_A[\phi]$ the equation gives $3v(x)=v(y)$ when $v(y)>0$ and $3v(x)=2v(y)$ when $v(y)<0$, so $\delta_A(P)$ is the class of a unit, as is $[A]$. The units give a subgroup of order $3$ of $F_v^\times/F_v^{\times3}$, which is therefore $W_v(A)$.

\labelcref{des:iso} At a complex place $F_v^\times/F_v^{\times3}$ is trivial. At a finite $v\nmid3$, $W_v(A)$ is cyclic by \labelcref{des:local}, and $(g,g)_v=1$ since the symbol is skew-symmetric \cite[Chapter~III, Theorem~4.4]{MilneCFT} with values of order dividing $3$. At $v\mid3$, Tate local duality \cite[Lemma~2.4]{Fisher} says that the images of the coboundary maps of $\phi$ and of $\hat\phi$ are exact annihilators under the Tate pairing, the cup product through the Weil pairing $E_A[\phi]\times E_A[\hat\phi]\to\mu_3$. Here $E_A[\hat\phi]=E_A[\phi]$, and since $\hat\phi=[-\zeta^2]\circ\phi$, the coboundary of $P$ for $\hat\phi$ is that of $[-\zeta]P$ for $\phi$, so both images are $W_v(A)$ after the identification by $e$. Under $e$ the Weil pairing becomes $(\eta,\eta')\mapsto(\eta\otimes\eta')^c$ for some $c\in(\Z/3\Z)^\times$, and the Hilbert symbol is the cup product through $\mu_3\otimes\mu_3$ \cite[Chapter~III, \S4]{MilneCFT}, so the Tate pairing on $F_v^\times/F_v^{\times3}$ is a nonzero power of $(\cdot,\cdot)_v$. Hence $W_v(A)$ is its own annihilator.

\labelcref{des:selmer} As $e$ is an isomorphism of Galois modules, the proof of \labelcref{des:hom} shows that it carries the $\phi$-Selmer group of $E_A$ over $F$ onto $\mathcal S(A)$, which is therefore finite \cite[Theorem~X.4.2(b)]{Silverman}. Since $\delta_A$ commutes with passing to $F_v$, it maps $E_A(F)$ into $\mathcal S(A)$, with kernel $\phi E_A(F)$ by \labelcref{des:hom}.
\end{proof}

\begin{lemma}\label{lem:compare}
Let $A,Q\in F^\times$, with $Q$ a cube in $F_v$ at every finite place $v$ such that $v\mid3$ or $v(A)\ne0$, and $v(Q)\in\{0,1\}$ at every other finite place $v$. Let $V$ be the set of the $j$ places $v$ with $v(Q)=1$, and $A'=AQ$. For $g\in\mathcal S(A)$ and $v\in V$ write $g=uc^3$ in $F_v$ with $u$ a unit, by \cref{lem:descent}\labelcref{des:local}, and put $\mathrm{ev}_v(g)=(u/v)_3$. Let $r_0$ be the dimension of the image of $\mathrm{ev}=(\mathrm{ev}_v)_{v\in V}\colon\mathcal S(A)\to\mu_3^V$ over $\FF_3$. Then $\dim\mathcal S(A')\le\dim\mathcal S(A)+j-2r_0$.
\end{lemma}

\begin{proof}
For $v\notin V$, $W_v(A')=W_v(A)$: at the infinite places both are trivial, at a finite $v$ with $v\mid3$ or $v(A)\ne0$ this is \cref{lem:descent}\labelcref{des:local}, as $Q$ is a cube in $F_v$, and at the other finite $v\notin V$ both are the image of the units, as $v(A)=v(A')=0$. For $v\in V$, $v\nmid3$, $v(A)=0$ and $v(A')=1$. Let $\mathrm{ord}\colon\mathcal S(A')\to(\Z/3\Z)^V$ record the valuations modulo $3$. At $v\in V$, $W_v(A)$ is the image of the units and $W_v(A')$ is generated by $[A']$, and these meet trivially. So $\ker\mathrm{ord}$ and $\ker\mathrm{ev}$ are both the set of classes that lie in $W_w(A)$ for $w\notin V$ and are cubes at every $v\in V$, and $\dim\ker\mathrm{ord}=\dim\mathcal S(A)-r_0$. For $g\in\mathcal S(A)$ and $g'\in\mathcal S(A')$ the product formula $\prod_w(g,g')_w=1$ \cite[Chapter~VIII, 5.10]{MilneCFT} has $(g,g')_w=1$ for $w\notin V$ by \cref{lem:descent}\labelcref{des:iso}, and $(g,g')_v=\mathrm{ev}_v(g)^{v(g')}$ for $v\in V$. Identifying $\mu_3$ with $\Z/3\Z$, the image of $\mathrm{ord}$ is therefore orthogonal to that of $\mathrm{ev}$ under the dot product, so it has dimension at most $j-r_0$, and $\dim\mathcal S(A')=\dim\ker\mathrm{ord}+\dim\operatorname{im}\mathrm{ord}\le\dim\mathcal S(A)+j-2r_0$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:selmerone}
There is $\rho\in\cO_F\setminus\{0\}$ such that $\mathcal S(\rho)$ is generated by $[\rho]$, $v(\rho)=0$ at every place $v\mid6$, $v_{\mathfrak a}(\rho)=1$, and $v_{\mathfrak a'}(\rho)=0$ at the other primes $\mathfrak a'$ of $F$ above $p_*$.
\end{proposition}

\begin{proof}
By the Chinese remainder theorem choose $A_0\in\cO_F$ with $A_0\equiv p_*\pmod{\mathfrak a^2}$, $A_0\equiv1$ modulo the other primes above $p_*$, and $A_0\equiv1$ modulo the primes above $6$. Then $A_0$ has the valuations asked of $\rho$, and $[A_0]=\delta_{A_0}(0,-A_0)$ is a nonzero element of $\mathcal S(A_0)$; let $n=\dim\mathcal S(A_0)\ge1$. If $n=1$, take $\rho=A_0$. Otherwise let $\mathfrak M=\prod_v\mathfrak p_v^{2v(3)+1}$, the product over the primes $v$ dividing $6p_*A_0$. By Hensel's lemma $1+\mathfrak p_v^{2v(3)+1}\subseteq F_v^{\times3}$ for $v\mid\mathfrak M$. Let $L$ be the field generated over $F$ by the cube roots of the elements of $\mathcal S(A_0)$. It is unramified outside $\mathfrak M$, by \cref{lem:descent}\labelcref{des:local}, and at $v\mid\mathfrak M$ its local norm groups contain $1+\mathfrak p_v^{2v(3)+1}$, so $L$ lies in the ray class field of $F$ of modulus $\mathfrak M$. Let $g_1,\dots,g_n$ be a basis of $\mathcal S(A_0)$ and $\chi_1,\dots,\chi_n\in\Gal(L/F)$ the dual basis under Kummer theory. By Chebotarev's theorem there are distinct primes $\mathfrak q_1,\dots,\mathfrak q_n$ not dividing $\mathfrak M$ whose Frobenius elements on $L$ are $\chi_1,\dots,\chi_n$, and a prime $\mathfrak q_{n+1}$ not dividing $\mathfrak M\mathfrak q_1\cdots\mathfrak q_n$ in the ray class of $(\mathfrak q_1\cdots\mathfrak q_n)^{-1}$. Then $\mathfrak q_1\cdots\mathfrak q_{n+1}=(Q_1)$ with $Q_1\in\cO_F$ and $Q_1\equiv1\pmod{\mathfrak M}$. Put $\rho=A_0Q_1$.

\Cref{lem:compare} applies to $A=A_0$ and $Q=Q_1$, which is a cube in $F_v$ at every $v\mid\mathfrak M$, with $V=\{\mathfrak q_1,\dots,\mathfrak q_{n+1}\}$. For its map $\mathrm{ev}$ and $i,k\le n$, $\mathrm{ev}_{\mathfrak q_i}(g_k)$ is $1$ for $i\ne k$ and a primitive cube root of unity for $i=k$, because $(u/\mathfrak q)_3$ measures the action of the Frobenius element at $\mathfrak q$ on the cube root of $u$. So already the first $n$ coordinates of $\mathrm{ev}$ have rank $n$, and $r_0=n$, and $\dim\mathcal S(\rho)\le n+(n+1)-2n=1$. As $Q_1\equiv1\pmod{\mathfrak M}$, $\rho$ has the valuations of $A_0$ at the places above $6p_*$, so $[\rho]=\delta_\rho(0,-\rho)$ is nonzero and generates $\mathcal S(\rho)$.
\end{proof}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:carrier}
There is $B\in\cO_F\setminus\{0\}$ such that
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{car:mark} $v_{\mathfrak a}(B)=1$, and $v_{\mathfrak a'}(B)=0$ at the other primes $\mathfrak a'$ of $F$ above $p_*$;
\item\label{car:rank} $E_B(F)$ has torsion subgroup $E_B[\phi]$, and $E_B(F)/E_B[\phi]$ is a free $R$-module of rank one;
\item\label{car:lambda} hence $\Lambda=[3]E_B(F)$ equals $RP_0$ for a point $P_0$ of infinite order, $[3]$ maps $E_B(F)/E_B[\phi]$ isomorphically onto $\Lambda$, and $\Lambda$ is existential over $F$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $\rho$ be as in \cref{prop:selmerone}, $C_\rho=54p_*|\Nm_{F/\Q}(\rho)|$ and $\beta=C_\rho^3\rho\in2\cO_F$. Every prime dividing $6p_*\rho$ divides $C_\rho$, and $1+C_\rho\cO_v\subseteq F_v^{\times3}$ at every $v\mid C_\rho$ by Hensel's lemma. Let $t_*\in\Z$ be a cubic nonresidue modulo $p_*$. Prescribe $m_1\equiv t_*$ and $n_1\equiv-t_*$ modulo $C_\rho\cO_{\mathfrak a}$, and $m_1\equiv n_1\equiv1$ modulo $C_\rho\cO_v$ at the other $v\mid C_\rho$; then $l_1=\beta m_1-n_1$ is congruent to $t_*$ at $\mathfrak a$ and to $-1$ at the other $v\mid C_\rho$. These residues are units modulo $C_\rho$. As $F$ is totally complex, Alpöge, Bhargava, Ho and Shnidman's theorem on prime triples \cite[Proposition~3.1]{ABHS}, applied to the triple $(-n_1,m_1,l_1)$ with $-n_1+\beta m_1=l_1$, gives elements $m_1,n_1,l_1\in\cO_F$ of prime norm with $l_1=\beta m_1-n_1$ and these residues. They are prime to $C_\rho$, hence to $\beta$. Multiplying the residues over the primes above $p_*$, which splits completely in $F$, gives $\Nm_{F/\Q}(m_1)\equiv t_*$ and $\Nm_{F/\Q}(n_1)\equiv-t_*$ modulo $p_*$; both norms are positive, so $(m_1)\ne(n_1)$, and then $l_1=\beta m_1-n_1$ shows that $(l_1)$ differs from both. Put
\[
B=\rho m_1n_1l_1,\qquad P_*=(C_\rho\rho m_1n_1,\ \rho m_1n_1^2).
\]
Since $n_1+l_1=\beta m_1$, $y(P_*)(y(P_*)+B)=\rho^2m_1^2n_1^3\beta m_1=x(P_*)^3$, so $P_*\in E_B(F)$, with $y(P_*)\ne0$. As $m_1n_1l_1$ is a unit above $p_*$, \labelcref{car:mark} holds.

At $\mathfrak a$, $m_1n_1l_1\equiv(-t_*)^3$, and at the other $v\mid C_\rho$, $m_1n_1l_1\equiv(-1)^3$ modulo $C_\rho\cO_v$; so $m_1n_1l_1$ is a cube at every $v\mid C_\rho$, and \cref{lem:compare} applies to $A=\rho$ and $Q=m_1n_1l_1$, with $V=\{(m_1),(n_1),(l_1)\}$. We show $\mathrm{ev}_{(m_1)}([\rho])\ne1$. Consider $(\rho,m_1)_w$. At $\mathfrak a$ it is $(m_1/\mathfrak a)_3^{\pm1}\ne1$, as $m_1\equiv t_*$ is not a cube modulo $\mathfrak a$; at the other $w\mid C_\rho$ it is $1$, as $m_1$ is a local cube; and outside $C_\rho(m_1)$ it is $1$, as both entries are units at a place not above $3$. By the product formula $(\rho,m_1)_{(m_1)}=(\rho/(m_1))_3\ne1$. So $r_0=1$ in \cref{lem:compare}, which gives $\dim\mathcal S(B)\le1+3-2=2$. At $(m_1),(n_1),(l_1)$ the valuations of $B=\delta_B(0,-B)$ and of $y(P_*)=\delta_B(P_*)$ are $(1,1,1)$ and $(1,2,0)$, independent modulo $3$. So $E_B(F)/\phi E_B(F)$ has dimension $2$.

The group $M=E_B(F)/E_B(F)_{\mathrm{tors}}$ is a finitely generated $R$-module without $R$-torsion, as $\lambda P$ torsion implies $\Nm(\lambda)P$ torsion, so $M\cong R^t$, $R$ being a principal ideal domain. The snake lemma for $\phi$ on $0\to E_B(F)_{\mathrm{tors}}\to E_B(F)\to M\to0$, with $M[\phi]=0$ and $\#\bigl(E_B(F)_{\mathrm{tors}}/\phi E_B(F)_{\mathrm{tors}}\bigr)=\#E_B[\phi]=3$, gives $\dim M/\phi M=1$, and $M/\phi M\cong(R/\phi R)^t=\FF_3^t$; so $t=1$.

It remains to see that $E_B(F)_{\mathrm{tors}}=E_B[\phi]$. Embed $F$ in $F_{\mathfrak a}=\Q_{p_*}$, and let $L_{\mathfrak a}=\Q_{p_*}(B^{1/3})$, a cyclic totally ramified extension of degree $3$, as $v_{\mathfrak a}(B)=1$ and $\mu_3\subset\Q_{p_*}$. Over $L_{\mathfrak a}$ the map $\psi(x,y)=(B^{-2/3}x,B^{-1}y)$ is an isomorphism from $E_B$ to $E_1\colon y(y+1)=x^3$, which has good reduction at $p_*$. The ramification index $3$ is less than $p_*-1$, so the formal group of $E_1$ over the integers of $L_{\mathfrak a}$ has no torsion \cite[Proposition~IV.3.2(b) and Theorem~IV.6.1]{Silverman}, and reduction is injective on $E_1(L_{\mathfrak a})_{\mathrm{tors}}$. A generator $\gamma$ of $\Gal(L_{\mathfrak a}/\Q_{p_*})$ acts trivially on the residue field and maps $B^{1/3}$ to $\zeta^{\pm1}B^{1/3}$, so $\gamma(\psi(P))=[\zeta^{\pm1}]\psi(P)$ for $P\in E_B(\Q_{p_*})$. Reducing, the reduction of $\psi(P)$ is fixed by $[\zeta]$, so it lies in $\{O,(0,0),(0,-1)\}$. Hence $E_B(F)_{\mathrm{tors}}$ has at most three elements, and equals $E_B[\phi]$. This proves \labelcref{car:rank}, and \labelcref{car:lambda} follows, as $P\in\Lambda$ exactly when $P=[3]Q$ for some $Q\in E_B(F)$.
\end{proof}

Fix $B$ and $P_0$ as in \cref{thm:carrier}, and write $E=E_B$. As $\Lambda$ has no torsion, no $P\in\Lambda\setminus\{O\}$ has $x(P)=0$ or $2y(P)+B=0$. Let $E^\sigma=E_{\sigma(B)}$. As $\sigma(\zeta)=\zeta$, $P\mapsto\sigma(P)$ maps $E(F)$ onto $E^\sigma(F)$ and commutes with $R$.

\needspace{4\baselineskip}
\subsection{Primes at which the conjugate twists differ}\label{ssec:primes}

\begin{proposition}\label{prop:primes}
Let $r_B=\sigma(B)/B$. There is a set $\mathcal P$ of rational primes of positive natural density such that every $\ell\in\mathcal P$ splits completely in $\Omega$, and $r_B$ is not a cube in $F_{\mathfrak P}$ for every prime $\mathfrak P$ of $F$ above $\ell$.
\end{proposition}

\begin{proof}
For an embedding $\eta\colon F\to\Omega$ and a prime $\mathfrak Q$ of $\Omega$ above $p_*$, $\eta^{-1}(\mathfrak Q)$ is a prime of $F$ above $p_*$, and $v_{\mathfrak Q}(\eta(b))=v_{\eta^{-1}(\mathfrak Q)}(b)$ for $b\in F$, since $p_*$ splits completely in $\Omega$. For fixed $\mathfrak Q$, $\eta\mapsto\eta^{-1}(\mathfrak Q)$ is a bijection from the $m$ embeddings onto the $m$ primes of $F$ above $p_*$. For each $\tau$ choose $\mathfrak Q_\tau$ with $\tau^{-1}(\mathfrak Q_\tau)=\mathfrak a$; by \cref{thm:carrier}\labelcref{car:mark}, $v_{\mathfrak Q_\tau}(\eta(B))$ is $1$ if $\eta=\tau$ and $0$ otherwise. The involution $\tau\mapsto\tau\sigma$ has no fixed point; let $\Psi$ contain one embedding from each of its $m/2$ orbits. For $\tau,\tau'\in\Psi$, $v_{\mathfrak Q_{\tau'}}(\tau(r_B))=-1$ if $\tau=\tau'$ and $0$ otherwise. So the classes of the $\tau(r_B)$, $\tau\in\Psi$, are independent in $\Omega^\times/\Omega^{\times3}$, and $\tau\sigma(r_B)=\tau(r_B)^{-1}$. Let $\Omega'$ be the field generated over $\Omega$ by the cube roots of all $\tau(r_B)$. It is Galois over $\Q$, and $\Gal(\Omega'/\Omega)\cong\FF_3^{m/2}$ by Kummer theory. Let $\mathcal C$ be the set of $g\in\Gal(\Omega'/\Omega)$ that move the cube root of every $\tau(r_B)$. It has $2^{m/2}$ elements and is stable under conjugation by $\Gal(\Omega'/\Q)$, which permutes the $\tau(r_B)$. By Chebotarev's theorem, the primes $\ell$ unramified in $\Omega'$ whose Frobenius class lies in $\mathcal C$ have natural density $2^{m/2}/[\Omega':\Q]$. Such an $\ell$ splits completely in $\Omega$. Take a prime $\mathfrak Q$ of $\Omega$ above $\ell$ whose Frobenius in $\Omega'$ lies in $\mathcal C$. Then no $\tau(r_B)$ is a cube in $\Omega_{\mathfrak Q}=\Q_\ell$, and as $\tau$ runs over the embeddings, $\tau^{-1}(\mathfrak Q)$ runs over the primes of $F$ above $\ell$.
\end{proof}

At a prime of $\mathcal P$ not dividing $\Nm_{F/\Q}(B)$ the reductions of $E$ and $E^\sigma$ are cubic twists of each other with different Frobenius endomorphisms, and the next lemma turns this into one splitting $3=a+b$ for all points at once. This is the cubic form of OpenAI's comparison of a curve with its conjugate \cite[Lemma~2.3 and Corollary~6.2]{OpenAI}, where the two curves are quadratic twists over $\Q(\sqrt2)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:twist}
Let $\ell\in\mathcal P$, for the set $\mathcal P$ of \cref{prop:primes}, not divide $\Nm_{F/\Q}(B)$, and let $\mathfrak P$ be a prime of $F$ above $\ell$. There are nonzero $a,b\in R$ with $a+b=3$ such that, for every $P\in E(F)$, the point $[a]P$ reduces to the origin of $E$ modulo $\mathfrak P$ and $\sigma([b]P)$ reduces to the origin of $E^\sigma$ modulo $\mathfrak P$.
\end{lemma}

\begin{proof}
Here $F_{\mathfrak P}=\Q_\ell$, and $\ell\equiv1\pmod3$. The reductions $\tilde E$ and $\tilde E^\sigma$ over $\FF_\ell$ are smooth, as $B$ and $\sigma(B)$ are units at $\mathfrak P$ and $\ell\ne3$, and $R$ acts on both through $(x,y)\mapsto(\tilde\zeta x,y)$, with $\tilde\zeta\in\FF_\ell$ the reduction of $\zeta$, by endomorphisms defined over $\FF_\ell$. The Frobenius endomorphism of $\tilde E$ commutes with $R$, so it is an element $\pi\in R$, $R$ being its own centralizer in $\operatorname{End}(\tilde E)$, and $|\pi|^2=\ell$. Let $\tilde r$ be the reduction of $r_B$, which is not a cube in $\FF_\ell$ by \cref{prop:primes}, and $\eta\in\overline\FF_\ell$ with $\eta^3=\tilde r$. Then $\psi(x,y)=(\eta^2x,\tilde ry)$ is an isomorphism from $\tilde E$ to $\tilde E^\sigma$ that commutes with $R$, and its conjugate by Frobenius is $(\eta^{2\ell}x,\tilde ry)=[\mu]\circ\psi$, where $\mu\in R$ is the cube root of unity reducing to $\tilde r^{2(\ell-1)/3}\ne1$. So the Frobenius endomorphism of $\tilde E^\sigma$ is $\mu\pi$, with $\mu\ne1$. Put
\[
a=-\mu(1-\bar\mu)(1-\pi),\qquad b=(1-\bar\mu)(1-\mu\pi).
\]
Then $a+b=(1-\bar\mu)(1-\mu)=3$, and $a,b\ne0$ as $|\pi|>1$. For $P\in E(F)$ the reduction of $P$ is a point of $\tilde E(\FF_\ell)$, which $1-\pi$ kills, and that of $\sigma(P)$ is a point of $\tilde E^\sigma(\FF_\ell)$, which $1-\mu\pi$ kills; and $\sigma([b]P)=[b]\sigma(P)$.
\end{proof}

\subsection{The test}\label{ssec:test}
This subsection defines a test that detects, at a point $\xi$ of $T$, the primes counted in $M_S(\xi)$. The test, and the predicate of \cref{ssec:squaring} built on it, follow those of Bhargava and Burungale over $\Q$ \cite[\S5]{BBQ}, carried to cubic twists and to $K\otimes_\Q F$. Let $\mathcal A=K\otimes_\Q F$, an \'etale $K$-algebra of dimension $m$, with $K$ acting on the left factor, and let $\mathrm{pr}\colon\mathcal A\to F$ be the multiplication map $a\otimes b\mapsto ab$. For $Y\in\mathcal A$ let $\Nm_{\mathcal A/K}(Y)$ and $\det(U-\mathrm{mult}_Y)$ be the determinant and the characteristic polynomial of multiplication by $Y$ over $K$. A \emph{lift} of $y\in F$ is any $Y\in\mathcal A$ with $\mathrm{pr}(Y)=y$; $1\otimes y$ is one. In coordinates over $K$ the norm and the characteristic polynomial are polynomial, so a condition on lifts is existential over $K$ when it is existential over $\mathcal A$. The next lemma serves the proof of \cref{thm:square}, where the test is also run at shifts by the characteristic coefficients of lifts of $x([r]P_1)$ and $x([r]P_2)$.

\begin{lemma}\label{lem:lift}
Let $Y\in\mathcal A$, $y=\mathrm{pr}(Y)$ and $\det(U-\mathrm{mult}_Y)=U^m+c_1U^{m-1}+\dots+c_m$. Then
\[
[F:K]\,h(y)\le h(1:c_1:\dots:c_m)+\tfrac12\log(m+1)\le\sum_{\iota=1}^mh(c_\iota)+\tfrac12\log(m+1).
\]
\end{lemma}

\begin{proof}
As $\mathrm{pr}$ is a surjection of \'etale $K$-algebras, $\mathcal A\cong F\times\mathcal A'$ with $\mathrm{pr}$ the projection, and the characteristic polynomial of $y$ over $K$ divides that of $Y$. So at a place $w$ of $K$, with $|\cdot|_w$ extending the usual absolute value on $\Q$, the roots $\beta_1,\dots,\beta_m$ of $\det(U-\mathrm{mult}_Y)$ include, for each $v\mid w$, $[F_v:K_w]$ roots of absolute value $|y|_v$, and $\prod_{v\mid w}\max(1,|y|_v)^{[F_v:K_w]}$ is at most $\prod_\iota\max(1,|\beta_\iota|_w)$. This is $\max(1,|c_1|_w,\dots,|c_m|_w)$ at a finite $w$, by Gauss's lemma, and at most $(m+1)^{1/2}$ times it at an infinite $w$, by Landau's inequality. Taking logarithms and summing over $w$ with the weights $[K_w:\Q_w]/d$ gives the first inequality; the second holds place by place.
\end{proof}

For a field $k\supseteq\Q$ and $b\in k$, let $\Phi_k(b)$ be the predicate of \cite[(3.2)]{OpenAI} in the form of \cite[\S5]{JaswalTR}: it says that $b=0$, or that for some $\varepsilon\in\{\varepsilon_0,17\varepsilon_0:\varepsilon_0\in\{1,2,3,5,6,7,10,14\}\}$, with $b_\varepsilon=\varepsilon b$ and $H_b=b_\varepsilon(b_\varepsilon-b^2)$, there are $r,\omega\in k$ with $b_\varepsilon\,r\,H_b\,\omega\ne0$ such that $b_\varepsilon(b_\varepsilon-r)(b_\varepsilon+r)$ and $b_\varepsilon(b_\varepsilon\omega^2-rH_b)(b_\varepsilon\omega^2+rH_b)$ are squares in $k$. It is existential over $k$, with rational coefficients.

\needspace{4\baselineskip}
\begin{lemma}[{\cite[Lemmas~5.1 and~5.3]{JaswalTR}}]\label{lem:pole}
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{pole:sound} If $k$ is a number field, $b\in k^\times$ satisfies $\Phi_k(b)$, and $\mathfrak P$ is a prime of $k$ not above $2$, $3$, $5$, $7$ or $17$ with $v_{\mathfrak P}(b)<0$, then $v_{\mathfrak P}(b)$ is even.
\item\label{pole:complete} If $b\in\Q$ has square reduced denominator, $0<b<1$, $v_2(b)\ge4$ and $v_p(b)\ge2$ for $p\in\{3,5,7,17\}$, then $\Phi_\Q(b)$ holds, and so $\Phi_k(b)$ holds for every field $k\supseteq\Q$.
\end{enumerate}
\end{lemma}

The two conditions say that $b_\varepsilon$ and $b_\varepsilon\omega^2$ are abscissae of points on the congruent-number twists $\mathcal E_r$ and $\mathcal E_{rH_b}$, where $\mathcal E_N$ is the curve $y^2=x^3-N^2x$. Soundness \labelcref{pole:sound} is a parity count: at $\mathfrak P$, where $\varepsilon$ is a unit and $v_{\mathfrak P}(b)<0$ is odd, $v_{\mathfrak P}(H_b)=3v_{\mathfrak P}(b)$ is odd, so one of $r$, $rH_b$ has even valuation, and scaling by a power of a uniformizer gives a point on $Y^2=X(X-L)(X+L)$ with $L$ a unit and $v_{\mathfrak P}(X)$ odd, which is impossible. Completeness \labelcref{pole:complete} rests on \cref{thm:twists}, proved in \cref{app:twists}.

\begin{proof}[Proof of \cref{lem:pole}\labelcref{pole:complete}]
This is the proof of \cite[Lemma~5.3]{JaswalTR}, with \cref{thm:twists} in place of \cite[Theorem~1.2]{Companion}. Of the multipliers $1,3,5,7,2,6,10,14$, which represent the classes of $\Q_2^\times/\Q_2^{\times2}$, exactly one, $\varepsilon_0$, puts $\varepsilon_0b$ in $\Q_2^{\times2}$. Let $\varepsilon=\varepsilon_0$ if $\varepsilon_0b$ is not a square in $\Q$, and $\varepsilon=17\varepsilon_0$ otherwise; as $17\equiv1\pmod8$ is not a square, $b_\varepsilon=\varepsilon b$ is a square in $\Q_2$ but not in $\Q$. Let $\beta$ and $\gamma$ be the squarefree integers with $b_\varepsilon\in\beta\Q^{\times2}$ and $\varepsilon(\varepsilon-b)\in\gamma\Q^{\times2}$. Then $\beta>1$ and $\beta\equiv1\pmod8$, as $b_\varepsilon$ is also positive. As $0<b<1\le\varepsilon$ and $v_2(\varepsilon)\le1$, $\varepsilon(\varepsilon-b)=\varepsilon^2(1-b/\varepsilon)$ is positive and $v_2(b/\varepsilon)\ge3$, so $\gamma\ge1$ and $\gamma\equiv1\pmod8$. For an odd prime $p$ with $v_p(b/\varepsilon)\ge1$, $1-b/\varepsilon\equiv1\pmod p$, so $p\nmid\gamma$ and $\gamma$ is a square modulo $p$. This applies to $p\in\{3,5,7,17\}$, as $v_p(b)\ge2>v_p(\varepsilon)$, and to every other prime $p\mid\beta$, as $v_p(b)=v_p(b_\varepsilon)$ is then odd, hence positive since the reduced denominator of $b$ is a square. Let $p$ be a prime dividing $\gamma$. Then $p\nmid2\varepsilon$, so $v_p(\varepsilon-b)$ is odd; as $v_p(b)<0$ would make it equal to $v_p(b)$, which is even, and $v_p(b)>0$ would make it $0$, we have $v_p(b)=0$ and $b\equiv\varepsilon\pmod p$. So $b_\varepsilon\equiv\varepsilon^2\not\equiv0\pmod p$, and $p\nmid\beta$ and $\beta$ is a square modulo $p$. Hence $(\beta,\gamma)$ is admissible.

By \cref{thm:twists} there are a squarefree $n>0$ and points $(x_1,y_1)$ of $\mathcal E_n(\Q)$ and $(x_2,y_2)$ of $\mathcal E_{n\gamma}(\Q)$, of infinite order, with $x_1,x_2\in\beta\Q^{\times2}$. Choose $\lambda,t,\omega\in\Q^\times$ with
\[
\lambda^2=b_\varepsilon/x_1,\qquad\varepsilon(\varepsilon-b)=\gamma t^2,\qquad\omega^2=(bt)^2x_2/x_1,
\]
and put $r=n\lambda^2$ and $\mu=\lambda bt$. Then \mbox{$H_b=b^2\varepsilon(\varepsilon-b)=\gamma(bt)^2$}, so $rH_b=n\gamma\mu^2$, and $\mu^2x_2=b_\varepsilon\omega^2$. The isomorphisms \mbox{$(x,y)\mapsto(\lambda^2x,\lambda^3y)$} from $\mathcal E_n$ to $\mathcal E_r$ and \mbox{$(x,y)\mapsto(\mu^2x,\mu^3y)$} from $\mathcal E_{n\gamma}$ to $\mathcal E_{rH_b}$ give the points $(b_\varepsilon,\lambda^3y_1)$ and $(b_\varepsilon\omega^2,\mu^3y_2)$, so
\[
b_\varepsilon(b_\varepsilon-r)(b_\varepsilon+r)=(\lambda^3y_1)^2,\qquad b_\varepsilon(b_\varepsilon\omega^2-rH_b)(b_\varepsilon\omega^2+rH_b)=(\mu^3y_2/\omega)^2,
\]
with $b_\varepsilon\,r\,H_b\,\omega\ne0$. So $\Phi_\Q(b)$ holds, and the same $\varepsilon$, $r$ and $\omega$ give $\Phi_k(b)$ for every field $k\supseteq\Q$.
\end{proof}

Pasten and Vidaux prove that every number field has a Diophantine predicate that holds at each rational number whose reduced denominator is a square and, outside a finite set of primes, excludes poles of odd order \cite[Theorem~3.1]{PastenVidaux}; over $\Q$, predicates excluding poles of odd order were introduced by Pheidas \cite{Pheidas}.

A \emph{block} is a finite nonempty tuple $(y_{ij})_j$ of elements of $F$. For $\xi\in K$ and finitely many blocks $(y_{ij})_j$, $1\le i\le k$, let $\mathrm{Test}(\xi;(y_{ij}))$ be the statement that $\xi\in T$, $G(\xi)\ne0$, and there are lifts $Y_{ij}$ of the $y_{ij}$ such that, with $D=3570\,G(\xi)$ acting on $\mathcal A$ through $K$, the elements $D+Y_{ij}^2$ of $\mathcal A$ and $D+u^2$ of $K$ are invertible and $\Phi_K(c)$ holds, where
\begin{equation}\label{eq:test}
\Gamma_i=\prod_j\frac{D}{D+Y_{ij}^2},\qquad Z=\prod_i(1-\Gamma_i),\qquad u=\Nm_{\mathcal A/K}(1-Z),\qquad c=\frac{2D}{(D+u^2)^2}.
\end{equation}
Here $3570=2\cdot3\cdot5\cdot7\cdot17$, the product of the primes named in \cref{lem:pole}. Let $w$ be a prime of $K$ counted in $M_S(\xi)$, outside a finite set, and $a=v_w(D)$, which is odd and positive. If at some prime of $\mathcal A$ above $w$ every block has an entry outside the maximal ideal, then each $\Gamma_i$ lies in the $a$-th power of that ideal, $v_w(u)\ge a$, and $c$ has a pole of odd order $a$ at $w$, which $\Phi_K$ excludes. If instead $a=1$ and at each prime above $w$ some block has all its entries in the maximal ideal, then $Z\equiv0$ there and $c$ has no pole at $w$. So $\mathrm{Test}$, an existential condition, forces, at each prime of $\mathcal A$ above each such $w$, some block of the lifts $Y_{ij}$ to have all its entries in the maximal ideal (\cref{prop:sound}); \cref{prop:complete} gives conditions under which $\mathrm{Test}$ holds, at the shifts $\xi_0+\alpha$ of \cref{lem:shifts} and with the lifts $1\otimes y_{ij}$. By \cref{lem:exist}, $\mathrm{Test}$ is existential in $\xi$ and the coordinates of the $y_{ij}$. It asks for lifts because $\Phi_K$ is complete only at rational arguments (\cref{lem:pole}\labelcref{pole:complete}): with the lifts $1\otimes y_{ij}$, which have the characteristic polynomials of the $y_{ij}$ over $\Q$, the elements $u$ and $c$ are rational at rational $\xi$ (\cref{prop:complete}). The test uses the norm of $1-Z$, rather than $1$ minus the norm of $Z$, so that its soundness holds for every choice of lifts (\cref{prop:sound}).

\needspace{4\baselineskip}
\begin{proposition}\label{prop:sound}
Let $S'$ be a finite set of primes of $K$ containing the primes above $2$, $3$, $5$, $7$, $17$ and above the primes ramified in $\Omega$. If $\mathrm{Test}(\xi;(y_{ij}))$ holds, then for every prime $w\notin S'$ of $K$ counted in $M_{S'}(\xi)$ and every prime $\mathfrak P$ of $F$ above $w$, some block $i$ has $v_{\mathfrak P}(y_{ij})\ge1$ for every $j$.
\end{proposition}

\begin{proof}
Let $w$ lie above $p$. Then $a_w=v_w(D)=v_w(G(\xi))$ is positive and odd. As $p$ is unramified in $K$ and in $F$, $\mathcal A\otimes_KK_w=K_w\otimes_\Q F$ is a product of fields $J$ unramified over $K_w$, and $v_J(D)=a_w$ for each. In a component $J$, $D/(D+Y^2)$ is $1$ if $Y_J=0$, and otherwise has valuation $\max(0,a_w-2v_J(Y))$, as $2v_J(Y)$ is even and $a_w$ odd. So $\Gamma_i$, $Z$ and $1-Z$ are integral at every $J$. Suppose that at some $J_0$ every block contains an entry with $v_{J_0}(Y_{ij})\le0$. Then $v_{J_0}(\Gamma_i)\ge a_w$ for every $i$, so $1-Z\in\mathfrak p_{J_0}^{a_w}$, and as $u$ is the product of the norms of the components of $1-Z$, $v_w(u)\ge a_w$. Hence $v_w(D+u^2)=a_w$ and $v_w(c)=-a_w$, which is negative and odd, while $c\ne0$; by \cref{lem:pole}\labelcref{pole:sound} this contradicts $\Phi_K(c)$. So at every component some block has all its entries in the maximal ideal. The primes $\mathfrak P$ of $F$ above $w$ give components $F_{\mathfrak P}$ of $\mathcal A\otimes_KK_w$, on which $Y_{ij}$ is $y_{ij}$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:shifts}
Let $H\subset\Q$ be finite with $0\in H$, $\mathcal P'$ a set of rational primes of positive relative upper density in the primes, and $N_0\ge1$ an integer. There are $\xi_0\in\Q$ and an integer $L_0\ge1$ divisible by $N_0$ such that for every $\alpha\in H$, $\xi_0+\alpha\in T$, and for every $\theta\in\Theta$, $L_0(\xi_0+\alpha-\theta)$ is a prime $\ell_{\alpha,\theta}\in\mathcal P'$ greater than $L_0$; these primes are distinct for distinct $\theta$.
\end{lemma}

\begin{proof}
Let $\Theta_0=\Theta\cup\{0\}$, let $q\ge1$ be divisible by $N_0Q_0$ and by the denominators of the elements of $H\cup\Theta$, let $c_2$ be an integer with $c_2\ge1$ and $c_2>c_0$, and put $N_1=\max|q(\alpha-\theta)|$ over $\alpha\in H$ and $\theta\in\Theta_0$, and $J_0=N_1+qc_2$. The primes of $\mathcal P'$ greater than $q$ still have positive relative upper density, so by the Green--Tao theorem \cite[Theorem~1.2]{GreenTao} they contain $b+\delta j$ for $0\le j\le J_0+N_1$, with integers $b$ and $\delta\ge1$. Put $L_0=q\delta$ and $\xi_0=(b+\delta J_0)/L_0$. For $\alpha\in H$ and $\theta\in\Theta_0$, $j=J_0+q(\alpha-\theta)$ is an integer in $[qc_2,J_0+N_1]$, and $L_0(\xi_0+\alpha-\theta)=b+\delta j$ is a prime of $\mathcal P'$ greater than $\delta qc_2\ge L_0$, distinct for distinct $\theta$. Then $\xi_0+\alpha=\ell_{\alpha,0}/L_0$ with $\ell_{\alpha,0}>q\ge Q_0$ prime, so $v_p(\xi_0+\alpha)=-v_p(L_0)<0$ for every $p\mid Q_0$, and $\xi_0+\alpha>j/q\ge c_2>c_0$. By \labelcref{C:shifts}, $\xi_0+\alpha\in T$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:complete}
Suppose that $\nu$ is even and $\nu\ge4$. Let $\xi_0$ and $L_0$ be as in \cref{lem:shifts}, for a set $\mathcal P'\subseteq\mathcal P$ and with $3570\mid L_0$, let $\alpha\in H$, and let $(y_{ij})$ be blocks such that for every $\theta\in\Theta$ and every prime $\mathfrak P$ of $F$ above $\ell_{\alpha,\theta}$, some block $i$ has $v_{\mathfrak P}(y_{ij})\ge1$ for all $j$. Then $\mathrm{Test}(\xi_0+\alpha;(y_{ij}))$ holds with the lifts $Y_{ij}=1\otimes y_{ij}$.
\end{proposition}

\begin{proof}
Let $\xi=\xi_0+\alpha$, which lies in $T$, and $\ell_\theta=\ell_{\alpha,\theta}$. Then $D=3570\prod_\theta\ell_\theta/L_0^\nu$ is a rational number greater than $3570$. At a prime $\mathfrak P$ above some $\ell_\theta$, $v_{\mathfrak P}(D)=1$ while $v_{\mathfrak P}(y_{ij}^2)$ is even, so $D+y_{ij}^2\ne0$, and with $Y_{ij}=1\otimes y_{ij}$ we get $\Gamma_i=1\otimes\Gamma_{i,F}$ and $Z=1\otimes Z_F$, where $\Gamma_{i,F}$ and $Z_F$ are given by \eqref{eq:test} in $F$. At such a $\mathfrak P$, a block with all entries in $\mathfrak P$ has $\Gamma_{i,F}\equiv1$, and every other factor $1-\Gamma_{i',F}$ is integral, by the parity argument of \cref{prop:sound}; so $Z_F\in\mathfrak P$. As $\ell_\theta$ splits completely in $F$, $Z_F\in\ell_\theta(\cO_F\otimes\Z_{(\ell_\theta)})$, and $u=\Nm_{F/\Q}(1-Z_F)\equiv1\pmod{\ell_\theta}$. So $c\in\Q$, $0<c\le2/D<1$, and $v_{\ell_\theta}(c)=1$.

Let $p\mid3570$ and $a=v_p(L_0)\ge1$. Then $v_p(D)=1-\nu a$ is odd, so it differs from $2v_p(u)$. If $2v_p(u)>v_p(D)$, then $v_p(c)=v_p(2)+\nu a-1$. Otherwise $2v_p(u)\le-\nu a$ and $v_p(c)=v_p(2)+v_p(D)-4v_p(u)\ge v_p(2)+\nu a+1$. As $\nu\ge4$, in both cases $v_p(c)\ge v_p(2)+3$. At every prime $p\nmid3570$ other than the $\ell_\theta$, $v_p(D)=-\nu v_p(L_0)$ is even, and so is $v_p(c)=v_p(D)-2v_p(D+u^2)$. Hence $c$ has square reduced denominator, and $\Phi_K(c)$ holds by \cref{lem:pole}\labelcref{pole:complete}.
\end{proof}

\subsection{Squaring}\label{ssec:squaring}
This subsection defines a predicate $\mathrm{Sq}$ on pairs of points of $\Lambda$ such that $\mathrm{Sq}([n_1]P_0,[n_2]P_0)$ holds exactly when $n_2=n_1^2$ (\cref{thm:square}). It compares the indices of points through their formal logarithms at the primes that the test detects.

\begin{lemma}\label{lem:valG}
Let $\Theta\subset\Q$ be finite and nonempty, $\mathfrak p$ a prime of a number field $L$ at which the elements of $\Theta$ are integral, and $\xi\in L\setminus\Theta$. If $v_{\mathfrak p}(G_\Theta(\xi))>0$, then $v_{\mathfrak p}(\xi)\ge0$ and $v_{\mathfrak p}(\xi-\theta)>0$ for some $\theta\in\Theta$. If the elements of $\Theta$ are pairwise incongruent modulo $\mathfrak p$, at most one $\theta\in\Theta$ has $v_{\mathfrak p}(\xi-\theta)>0$, and for it $v_{\mathfrak p}(G_\Theta(\xi))=v_{\mathfrak p}(\xi-\theta)$.
\end{lemma}

\begin{proof}
If $v_{\mathfrak p}(\xi)<0$, every factor $\xi-\theta$ of $G_\Theta(\xi)$ has valuation $v_{\mathfrak p}(\xi)$, and $v_{\mathfrak p}(G_\Theta(\xi))<0$. Otherwise the factors are integral, so one of them lies in $\mathfrak p$ when $v_{\mathfrak p}(G_\Theta(\xi))>0$. If $v_{\mathfrak p}(\xi-\theta)>0$ and $\theta'\in\Theta$ is not congruent to $\theta$ modulo $\mathfrak p$, then $\xi-\theta'=(\xi-\theta)+(\theta-\theta')$ is a unit.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:enlarge}
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{enl:S} For every finite set $S'\supseteq S$ of primes of $K$, \cref{thm:crit}\labelcref{C:height} holds with $S'$ in place of $S$ and with $C$ multiplied by $\bigl(\prod_{\mathfrak p\in S'\setminus S}\Nm\mathfrak p\bigr)^\kappa$.
\item\label{enl:Theta} Let $\theta'\in\Q\setminus\Theta$, and let $S'\supseteq S$ be a finite set of primes of $K$ containing the primes above the primes that divide a denominator of an element of $\Theta\cup\{\theta'\}$ or the numerator of some $\theta'-\theta$ with $\theta\in\Theta$. Then \cref{thm:crit}\labelcref{C:height} holds with $\Theta\cup\{\theta'\}$ and $S'$ in place of $\Theta$ and $S$, and with $C$ multiplied by the same factor as in \labelcref{enl:S}.
\end{enumerate}
\end{lemma}

\begin{proof}
\labelcref{enl:S} Each prime of $S'\setminus S$ occurs in $M_S(\xi)$ at most once, so $M_S(\xi)\le M_{S'}(\xi)\prod_{\mathfrak p\in S'\setminus S}\Nm\mathfrak p$. \labelcref{enl:Theta} Let $G'=G\cdot(X-\theta')$ and $\xi\in T$ with $G'(\xi)\ne0$. Then $G(\xi)\ne0$, and by \labelcref{enl:S} it suffices that $v_{\mathfrak p}(G'(\xi))=v_{\mathfrak p}(G(\xi))$ at every prime $\mathfrak p\notin S'$ at which $v_{\mathfrak p}(G(\xi))$ is positive and odd. The elements of $\Theta\cup\{\theta'\}$ are $\mathfrak p$-integral, so $v_{\mathfrak p}(\xi-\theta)>0$ for some $\theta\in\Theta$ by \cref{lem:valG}, and $\xi-\theta'=(\xi-\theta)+(\theta-\theta')$ is a $\mathfrak p$-adic unit.
\end{proof}

We now fix the remaining choices, in this order. By \cref{lem:enlarge}\labelcref{enl:Theta}, adjoining at most three rational numbers to $\Theta$ and enlarging $S$ and $C$, we may assume that $\nu$ is even and $\nu\ge4$; \cref{thm:crit}\labelcref{C:shifts} does not involve $\Theta$. Put $e=\max(1,\lceil d\kappa\rceil)$, the order of the congruences in $\mathrm{Sq}$, chosen so that, when $n_2\ne n_1^2$, \labelcref{C:height} will bound $h(\xi)$ linearly in $|n_2-n_1^2|$. Let $S_1$ be the set of primes of $K$ above the primes below $S$, above $2$, $3$, $5$, $7$ and $17$, above the primes at most $e+1$, above the primes ramified in $\Omega$, and above the primes dividing $\Nm_{F/\Q}(B)$. By \cref{lem:enlarge}\labelcref{enl:S} there is $C_H$ with
\[
h(\xi)\le C_H\,M_{S_1}(\xi)^\kappa\qquad\text{for every }\xi\in T\text{ with }G(\xi)\ne0.
\]
Let $\mathcal P'$ be the set of primes of the set $\mathcal P$ of \cref{prop:primes} below no prime of $S_1$; it has the density of $\mathcal P$. Every prime of $K$ outside $S_1$ lies above a prime greater than $e+1$, unramified in $\Omega$ and prime to $6\Nm_{F/\Q}(B)$.

We use the functions $1/x$ and $t=-x/y$ on $E$ and on $E^\sigma$, both zero at $O$, and write $1/x(P)$ and $t(P)$ for their values at a point $P$ over $F$ or over a completion of $F$. The two points with $x=0$ are the nonzero points of $\ker\phi$, so $1/x$ and $t$ are defined on $\Lambda$, which has no torsion, and on $\sigma(\Lambda)$. Every point at which $\mathrm{Sq}$ and $\mathrm{Int}_K$ below evaluate them lies in $\Lambda$ or in $\sigma(\Lambda)$. We use the formal group of $E$ in the parameter $t$ \cite[\S\S IV.1--IV.6 and~VII.2]{Silverman}. Multiplication by $n\in\Z$ is a power series $nt+t^2g_n(t)$ with $g_n\in\Z[B][[t]]$, and the invariant differential $dx/(2y+B)$ is $(1+\sum_{j\ge1}\omega_jt^j)\,dt$ with $\omega_j\in\Z[B]$, so the formal logarithm of $E$ is $\log_E(t)=t+\sum_{j\ge2}\omega_{j-1}t^j/j$, and that of $E^\sigma$ has the coefficients $\sigma(\omega_{j-1})/j$. Let $f_e$ and $f_e^\sigma$ be their truncations in degree $e$. Let $\mathfrak P$ be a prime of $F$ at which $B$ is a unit, with residue characteristic $p\ge5$ unramified in $F$. The points $(0,0)$ and $(0,-B)$ do not reduce to the origin, and any other point $P\in E(F_{\mathfrak P})$ does exactly when $v_{\mathfrak P}(1/x(P))>0$, and then $v_{\mathfrak P}(1/x(P))=2v_{\mathfrak P}(t(P))$ if $P\ne O$. For $k\ge1$ the points that reduce to the origin and have $v_{\mathfrak P}(t(P))\ge k$ form the group $E(F_{\mathfrak P})_k$ of points of the formal group with parameter in $\mathfrak P^k$, an open subgroup of finite index of $E(F_{\mathfrak P})$. On $E(F_{\mathfrak P})_1$, $\log_E(t(\cdot))$ converges and is a homomorphism, and $\log_E(t([\lambda]P))=\lambda\log_E(t(P))$ for $\lambda\in R$, because $[\zeta]$ multiplies $t$ by $\zeta$ and the invariant differential by $\zeta$. The same holds for $E^\sigma$.

\begin{lemma}\label{lem:trunc}
Let $\mathfrak P$ be a prime of $F$ above no prime of $S_1$, of residue characteristic $p$, and let $t\in\mathfrak P$ with $v_{\mathfrak P}(t)=k\ge1$. Then $f_e$ has $\mathfrak P$-integral coefficients, $v_{\mathfrak P}(f_e(t))=k$, and $\log_E(t)=f_e(t)(1+\eta)$ with $v_{\mathfrak P}(\eta)\ge e$. The same holds for $f_e^\sigma$ and $\log_{E^\sigma}$.
\end{lemma}

\begin{proof}
For $2\le j\le e$, $j<p$ is a unit and the term of degree $j$ has valuation at least $jk\ge k+1$; so $v_{\mathfrak P}(f_e(t))=k$. For $j\ge e+1$ let $a=v_p(j)$, so that the term of degree $j$ has valuation at least $k+(j-1)k-a$. If $a=0$ then $(j-1)k-a\ge e$; if $a\ge1$ then $j\ge p^a$ and $(j-1)k-a\ge p^a-1-a\ge p-2\ge e$. As $(j-1)k-v_p(j)\to\infty$, the series converges and $\log_E(t)-f_e(t)$ has valuation at least $k+e$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:descentheight}
Let $\mathfrak N$ be a nonzero ideal of $\cO_F$, $e'\ge1$ an integer, and $\xi\in T$ with $G(\xi)\ne0$, such that $v_{\mathfrak P}(\mathfrak N)\ge e'$ at every prime $\mathfrak P$ of $F$ above a prime $w\notin S_1$ counted in $M_{S_1}(\xi)$. Then
\[
M_{S_1}(\xi)^{e'[F:K]}\le\Nm\mathfrak N\qquad\text{and}\qquad h(\xi)\le C_H(\Nm\mathfrak N)^{\kappa/(e'[F:K])}.
\]
If this holds at $\xi$ and at $\xi+c$, with the same $\mathfrak N$ and $e'$, then $h(c)\le2C_H(\Nm\mathfrak N)^{\kappa/(e'[F:K])}+\log2$.
\end{lemma}

\begin{proof}
Each counted $w$ lies outside $S_1$, so it is unramified in $F$, and $w\cO_F$ is the product of the distinct primes above it, of total norm $(\Nm w)^{[F:K]}$. The primes above distinct $w$ are distinct, so $\prod_ww^{e'}\cO_F$ divides $\mathfrak N$, and $\Nm\mathfrak N\ge\prod_w(\Nm w)^{e'[F:K]}=M_{S_1}(\xi)^{e'[F:K]}$; the bound on $h(\xi)$ follows by the choice of $C_H$. The last assertion follows from $h(x-x')\le h(x)+h(x')+\log2$.
\end{proof}

For $\xi\in K$ and $P_1,P_2\in\Lambda\setminus\{O\}$ let $\mathrm{Sq}_\xi(P_1,P_2)$ be the statement that there are $U_{i,j}\in\Lambda$, for $1\le i\le\nu m$ and $j\in\{0,1,2\}$, such that, with $V_{i,j}=[3]P_j-U_{i,j}$, the points $U_{i,0}$ and $V_{i,0}$ differ from $O$, $f_e(t(U_{i,0}))$ and $f^\sigma_e(t(\sigma V_{i,0}))$ are nonzero, and $\mathrm{Test}(\xi;(y_{ij}))$ holds for the $\nu m$ blocks
\[
1/x(U_{i,j}),\ 1/x(\sigma V_{i,j})\ (j=0,1,2),\quad\frac{\beta_{i,1}-\beta^\sigma_{i,1}}{D^{e-1}},\quad\frac{\beta_{i,2}-\beta^\sigma_{i,2}}{D^{e-1}},\quad\frac{\beta_{i,1}^2-\beta_{i,2}}{D^{e-1}},
\]
where $D=3570\,G(\xi)$ and
\[
\beta_{i,j}=\frac{f_e(t(U_{i,j}))}{f_e(t(U_{i,0}))},\qquad\beta^\sigma_{i,j}=\frac{f^\sigma_e(t(\sigma V_{i,j}))}{f^\sigma_e(t(\sigma V_{i,0}))}.
\]
In each block the first six entries ask that $U_{i,j}$ and $\sigma V_{i,j}$ reduce to the origin, the next two compare the two readings $\beta_{i,j}$ and $\beta^\sigma_{i,j}$ of the index of $P_j$ for $j=1,2$, and the last compares the square of the reading for $P_1$ with the reading for $P_2$. The two readings pin the index: if $U_{i,j}=[a_j]P_0$ and $V_{i,j}=[b_j]P_0$, then $a_j+b_j=3n_j$ for $P_j=[n_j]P_0$, with $n_0=1$; at a prime $\mathfrak P$ of $F$ above no prime of $S_1$ and containing the first six entries, \cref{lem:trunc} gives $a_0\beta_{i,j}\equiv a_j$ and $b_0\beta^\sigma_{i,j}\equiv b_j$ modulo $\mathfrak P^e$, and if also $\beta_{i,j}\equiv\beta^\sigma_{i,j}$, then $3\beta_{i,j}\equiv a_j+b_j=3n_j$. Here $P_0$ is the generator of $\Lambda$ fixed above. Points of $E(F)$ are written as $O$ or as affine pairs, so that the group law, multiplication by fixed elements of $R$, $\sigma$, $1/x$ and $t$ are given by finitely many cases, and $\mathrm{Sq}_\xi$ is existential by \cref{lem:exist}.

Let $\hat h$ be the canonical height on $E$ over $F$, and $C_E\ge0$ such that $2\hat h(P)\le h(x(P))+C_E$ for $P\in E(F)\setminus\{O\}$ \cite[\S VIII.9]{Silverman}. As $[\lambda]$ has degree $|\lambda|^2$, $\hat h([\lambda]P)=|\lambda|^2\hat h(P)$ for $\lambda\in R$. Put $C_2=2C_H+\log2$ and
\[
C_1=[F:K]^{-1}\bigl(mC_2+\tfrac12\log(m+1)\bigr),
\]
and fix an integer $r\ge1$ with $r^2\hat h(P_0)>C_1+C_E$. Let $\mathrm{Sq}(P_1,P_2)$, for $P_1,P_2\in\Lambda$, be the statement that $P_1=P_2=O$, or that $P_1,P_2\ne O$ and there are lifts $X_1,X_2$ of $x([r]P_1),x([r]P_2)$ and $\xi_0\in K$ such that $\mathrm{Sq}_\xi(P_1,P_2)$ holds at $\xi=\xi_0$ and at the $2m$ points $\xi=\xi_0+c_{j,\iota}$, where $c_{j,1},\dots,c_{j,m}$ are the coefficients of the characteristic polynomial of multiplication by $X_j$ over $K$, numbered as in \cref{lem:lift}.

\begin{theorem}\label{thm:square}
For $n_1,n_2\in R$, $\mathrm{Sq}([n_1]P_0,[n_2]P_0)$ holds exactly when $n_2=n_1^2$.
\end{theorem}

\begin{proof}
If one of $n_1,n_2$ is zero, both sides hold exactly when both are zero.

Suppose that $n_1n_2\ne0$, that $\mathrm{Sq}$ holds, and that $\Delta=n_1^2-n_2\ne0$. Let $\xi$ be one of the $2m+1$ points, $w\notin S_1$ a prime counted in $M_{S_1}(\xi)$, and $\mathfrak P$ a prime of $F$ above $w$. By \cref{prop:sound} some block $i$ has all its entries in $\mathfrak P$; drop the index $i$. Write $U_j=[a_j]P_0$ and $V_j=[b_j]P_0$, so that $a_j+b_j=3n_j$ with $n_0=1$. The points $U_j$ and $\sigma V_j$ reduce to the origin. As $[a_0]U_j=[a_j]U_0$, $a_0\log_E(t(U_j))=a_j\log_E(t(U_0))$, and \cref{lem:trunc} gives $v_{\mathfrak P}(a_0\beta_j-a_j)\ge e$, also when $U_j=O$; in the same way $v_{\mathfrak P}(b_0\beta^\sigma_j-b_j)\ge e$. As $v_{\mathfrak P}(D)=v_w(D)\ge1$, the last three entries give $v_{\mathfrak P}(\beta_j-\beta^\sigma_j)\ge e$ and $v_{\mathfrak P}(\beta_1^2-\beta_2)\ge e$. Then
\[
3(\beta_j-n_j)=(a_0\beta_j-a_j)+(b_0\beta^\sigma_j-b_j)+b_0(\beta_j-\beta^\sigma_j)
\]
has valuation at least $e$, and as $w\nmid3$, $\beta_j\equiv n_j\pmod{\mathfrak P^e}$; hence $\Delta\in\mathfrak P^e$. By \cref{lem:descentheight} with $\mathfrak N=\Delta\cO_F$ and $e'=e$, and since $\Nm(\Delta\cO_F)=(|\Delta|^2)^{m/2}=|\Delta|^m$ and $m/[F:K]=d$,
\[
M_{S_1}(\xi)^e\le|\Delta|^d,\qquad h(\xi)\le C_H|\Delta|^{d\kappa/e}\le C_H|\Delta|,
\]
as $e\ge d\kappa$ and $|\Delta|\ge1$. So $h(c_{j,\iota})\le C_2|\Delta|$, and \cref{lem:lift} gives $h(x([r]P_j))\le C_1|\Delta|$, with $C_1$ independent of $r$. Put $L=|n_1|^2+|n_2|^2$, so that $1\le|\Delta|\le|n_1|^2+|n_2|\le L$. As $\hat h([r]P_j)=r^2|n_j|^2\hat h(P_0)$, summing $2\hat h([r]P_j)\le h(x([r]P_j))+C_E$ over $j$ gives $2r^2\hat h(P_0)L\le2C_1|\Delta|+2C_E\le2(C_1+C_E)L$, against the choice of $r$. So $\Delta=0$.

Conversely let $n_1\ne0$ and $n_2=n_1^2$. Take $X_j=1\otimes x([r]P_j)$, whose characteristic coefficients $c_{j,\iota}$ are rational, and apply \cref{lem:shifts} to $H=\{0\}\cup\{c_{j,\iota}\}$, $\mathcal P'$ and $N_0=3570$. Fix a shift $\xi=\xi_0+\alpha$. The primes $\ell_{\alpha,\theta}$ split completely in $F$, so there are $\nu m$ pairs of such a prime and a prime $\mathfrak P$ of $F$ above it; assign one block to each pair. For the pair $(\ell,\mathfrak P)$, take $a,b$ as in \cref{lem:twist} and $U_j=[a]P_j$, $V_j=[b]P_j$. Then $U_j$ and $\sigma V_j$ reduce to the origin, $U_0,V_0\ne O$, and $v_{\mathfrak P}(f_e(t(U_0)))=v_{\mathfrak P}(t(U_0))$ and $v_{\mathfrak P}(f^\sigma_e(t(\sigma V_0)))=v_{\mathfrak P}(t(\sigma V_0))$ are finite by \cref{lem:trunc} for $E$ and for $E^\sigma$; so $f_e(t(U_0))$ and $f^\sigma_e(t(\sigma V_0))$ are nonzero, as $\mathrm{Sq}_\xi$ requires. As $U_j=[n_j]U_0$ and $\sigma V_j=[n_j]\sigma V_0$, \cref{lem:trunc} gives $\beta_j\equiv\beta^\sigma_j\equiv n_j\pmod{\mathfrak P^e}$, so $\beta_1^2-\beta_2\in\mathfrak P^e$; and $v_{\mathfrak P}(D)=1$. So all nine entries lie in $\mathfrak P$, and \cref{prop:complete} gives $\mathrm{Sq}_\xi(P_1,P_2)$.
\end{proof}

\begin{corollary}\label{cor:ring}
Under $n\mapsto[n]P_0$, the ring $R$ with its addition and multiplication, and its subset $\Z$, correspond to existential subsets of $\Lambda$, $\Lambda^3$, $\Lambda^3$ and $\Lambda$, and so of powers of $K$.
\end{corollary}

\begin{proof}
Addition is the group law. By \cref{thm:square}, as $\Lambda$ has no torsion, $\lambda_3=\lambda_1\lambda_2$ exactly when there are $Q_1,Q_2,Q_3\in\Lambda$ with $\mathrm{Sq}(P_{\lambda_1}+P_{\lambda_2},Q_1)$, $\mathrm{Sq}(P_{\lambda_1},Q_2)$, $\mathrm{Sq}(P_{\lambda_2},Q_3)$ and $[2]P_{\lambda_3}=Q_1-Q_2-Q_3$, where $P_\lambda=[\lambda]P_0$. The ring $R$ is the ring of integers of $\Q(\sqrt{-3})$, in which $\Z$ is Diophantine by Denef's theorem \cite[Theorem~2]{DenefQuadratic}, since membership in $\Z$ is recursively enumerable and invariant under conjugation. Translating a Diophantine definition over $R$ through addition and multiplication on $\Lambda$ gives the last assertion, and \cref{lem:exist}\labelcref{ex:scalars} passes from $F$ to $K$.
\end{proof}

\subsection{Recognition}\label{ssec:recognition}
\Cref{cor:ring} defines $\Z$ inside $\Lambda$, through the indices of points, and not inside $K$. To recognize an element $z$ of $K$ as a rational integer $n$, we compare $z$ with the index $n$ of a point $Q'=[n]Q$ at the primes above $p_0$, through the formal group; when the two agree there to an order large against a bound on the height of $z$ that the test provides, the product formula forces $z=n$.

Fix a rational prime $p_0$ that splits completely in $\Omega$ and lies below no prime of $S_1$. For $P\in\Lambda\setminus\{O\}$ let $\mathfrak N$ be the numerator of the fractional ideal $(1/x(P))$ of $F$, and let $N_P=\Nm\mathfrak N$. Fix an integer $t_0>(C_2+2\log2)/\log p_0$. Let $\mathrm{Int}_K(z)$, for $z\in K$, be the statement that there are $P,Q\in\Lambda\setminus\{O\}$, $Q'\in\Lambda$, integers $n$ and $H_0$, and $\xi_0\in K$ such that
\begin{enumerate}[label=\textup{(\arabic*)},ref=\textup{(\arabic*)}]
\item\label{nat:index} $H_0=N_P^e$, $\max(1,|n|)\le2^{H_0}$, $Q'=[n]Q$, and $v_{\mathfrak l}(x(Q))<0$ and $v_{\mathfrak l}(t(Q))\ge t_0H_0$ at every prime $\mathfrak l$ of $F$ above $p_0$;
\item\label{nat:test} $\mathrm{Test}(\xi_0;(1/x(P)))$ and $\mathrm{Test}(\xi_0+z;(1/x(P)))$ hold, each with one block of one entry;
\item\label{nat:int} the coefficients of the characteristic polynomial over $K$ of $\alpha_Q=(t(Q')-z\,t(Q))/t(Q)^2$ lie in $\cO_{K,p_0}=\bigcap_{w\mid p_0}\cO_{K,w}$.
\end{enumerate}

This is existential over $K$. Write $P=[a+b\zeta]P_0$ and $Q=[a'+b'\zeta]P_0$ with integers $a,b,a',b'$. The relation on $(a,b,a',b',n,H_0)\in\Z^6$ that consists of the conditions in \labelcref{nat:index} other than $Q'=[n]Q$ is decidable by exact computation in $F$, so it is Diophantine over $\Z$ by the theorem of Davis, Putnam, Robinson and Matiyasevich \cite{DPR,Matiyasevich}; through \cref{cor:ring} it is existential over $K$, and so is $Q'=[n]Q$. Condition \labelcref{nat:test} is existential, and \labelcref{nat:int} is by \cref{lem:exist}\labelcref{ex:semilocal}.

\begin{theorem}\label{thm:nat}
For $z\in K$, $\mathrm{Int}_K(z)$ holds exactly when $z\in\Z$.
\end{theorem}

\begin{proof}
Suppose $\mathrm{Int}_K(z)$ holds. By \labelcref{nat:test} and \cref{prop:sound}, every prime of $F$ above a prime $w\notin S_1$ counted in $M_{S_1}(\xi_0)$ or $M_{S_1}(\xi_0+z)$ divides $1/x(P)$, hence $\mathfrak N$. \Cref{lem:descentheight} with $e'=1$ gives $h(\xi)\le C_HN_P^{\kappa/[F:K]}\le C_HH_0$ at both points, as $\kappa\le e$, and then $h(z)\le C_2H_0$. Suppose $z\ne n$. As $h(n)\le H_0\log2$, $h(z-n)\le(C_2+2\log2)H_0$. Let $\mathfrak l$ be a prime of $F$ above $p_0$. Then $Q$ reduces to the origin at $\mathfrak l$, and as $[n]$ is $nt+t^2g_n(t)$ in the parameter $t$, $t(Q')=n\,t(Q)+t(Q)^2g_n(t(Q))$ and
\[
\alpha_Q=\frac{n-z}{t(Q)}+g_n(t(Q)),\qquad g_n(t(Q))\in\cO_{F,\mathfrak l}.
\]
As $p_0$ splits completely in $F$, $F\otimes_KK_w\cong K_w^{[F:K]}$ for $w\mid p_0$, so \labelcref{nat:int} says that $\alpha_Q$ is integral at every $\mathfrak l$. Hence $v_{\mathfrak l}(z-n)\ge v_{\mathfrak l}(t(Q))\ge t_0H_0$, so $v_w(z-n)\ge t_0H_0$ at each of the $d$ primes $w$ of $K$ above $p_0$, which have degree one. By the product formula,
\[
t_0H_0\log p_0\le h\bigl(1/(z-n)\bigr)=h(z-n)\le(C_2+2\log2)H_0,
\]
against the choice of $t_0$. So $z=n\in\Z$.

Conversely let $z=n\in\Z$. Apply \cref{lem:shifts} to the set $\{0,n\}$, to $\mathcal P'$ and to $N_0=3570$. Take a positive integer $k_0$ with $p_0^{2mk_0}\ge\log_2\max(1,|n|)$. The points of $\Lambda$ that lie in $E(F_{\mathfrak P})_1$ at the primes $\mathfrak P$ of $F$ above the $\ell_{\alpha,\theta}$ and in $E(F_{\mathfrak l})_{k_0}$ at the primes $\mathfrak l$ above $p_0$ form a subgroup of finite index of $\Lambda$; take $P\ne O$ in it. Then $v_{\mathfrak l}(1/x(P))\ge2k_0$ at each of the $m$ primes $\mathfrak l$ above $p_0$, so $H_0=N_P^e\ge p_0^{2mk_0}$ and $\max(1,|n|)\le2^{H_0}$; and \labelcref{nat:test} holds by \cref{prop:complete}. In the same way there is $Q\ne O$ in $\Lambda$ that lies in $E(F_{\mathfrak l})_{t_0H_0}$ at every $\mathfrak l$; then $v_{\mathfrak l}(x(Q))=-2v_{\mathfrak l}(t(Q))<0$ and $v_{\mathfrak l}(t(Q))\ge t_0H_0$. With $Q'=[n]Q$, $\alpha_Q=g_n(t(Q))$ is integral at every $\mathfrak l$, which gives \labelcref{nat:int}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:crit}}{Theorem D}}\label{ssec:proofC}
The field $F$, the curve $E$, the point $P_0$ and the set $\mathcal P$ depend only on $K$. Make the choices of \cref{ssec:squaring} in the order given there, and then fix $C_E$, $r$, $p_0$ and $t_0$. By \cref{thm:nat}, $\Z$ is an existential subset of $K$, defined with coefficients in $K$, among them the coefficients defining $T$. Every automorphism of $K$ fixes $\Z$, so $\Z$ is Diophantine in $K$ by \cref{ex:galois}.
\qed

\needspace{4\baselineskip}
\begin{remark}\label{rem:BB}
Bhargava and Burungale's criterion \cite[Theorem~B]{BBTR} asks for the bound at every $\xi\in K\setminus\Theta$, for a finite set $\Theta\subset K$ containing $0$, that is positive at the real places, has poles of at least a prescribed depth at each of finitely many prescribed places, and has every prime counted in $M_S(\xi)$ split completely in a fixed finite Galois extension of $K$. When that extension is $K$ itself and $\Theta$ lies in $\Q$, the hypothesis of that theorem implies that of \cref{thm:crit}. For a positive integer $N$ with $v(N)$ at least the prescribed depth at each prescribed place $v$, let $T$ be the set of nonzero sums of four squares $\xi$ in $K$ with $1/\xi$ integral at these places, which is existential by \cref{lem:exist}\labelcref{ex:one,ex:semilocal}. For $\xi\in T$ outside $N\Theta$, $\xi/N$ satisfies the conditions of \cite[Definition~1.3]{BBTR}, $G_{N\Theta}(\xi)=N^{\#\Theta}G_\Theta(\xi/N)$ and $h(\xi)\le h(\xi/N)+\log N$, so the bound of that theorem gives \labelcref{C:height} with $N\Theta$ in place of $\Theta$ and with $S$ the exceptional set there together with the primes above $N$, and \labelcref{C:shifts} holds by Lagrange's theorem, with $c_0=0$ and $Q_0=N$.
\end{remark}

\section{Every number field}\label{sec:abc}

This section proves \cref{thm:B}, and with it \cref{thm:all}. We take $T=K$ in \cref{thm:crit} and derive \labelcref{C:height} from the inequality of \cref{thm:B} through one Belyi map. Throughout, $K$ is a number field of degree $d$. Let
\begin{equation}\label{eq:belyi}
t(x)=\frac{8x(x+21)^5}{7(x+7)^3(x+15)(x+42)^2},\qquad1-t(x)=-\frac{(x-21)^3(x+14)^2(x+35)}{7(x+7)^3(x+15)(x+42)^2}.
\end{equation}
As a map $\PP^1\to\PP^1$, $t$ has degree $6$, and its fibers over $0$, $\infty$ and $1$ are $\{0,-21\}$, $\{-7,-15,-42\}$ and $\{21,-14,-35\}$, with multiplicities $1,5$; $3,1,2$; and $3,2,1$. It comes from Langevin's identity $(X+5)(X-4)^2(X+1)^3-(X-5)(X+4)^2(X-1)^3=432X$ \cite[p.~92]{Langevin} (printed there with $2^23^3$ for $432=2^43^3$) at $X=2x/(x+21)$, and its label in the LMFDB \cite{LMFDB,MSSV} is \texttt{6T16-5.1\_3.2.1\_3.2.1-a}. Put
\[
\Theta=\{-42,-35,-21,-15,-14,-7,0,21\},
\]
$G=G_\Theta$, let $S$ be the set of primes of $K$ above $2$, $3$, $5$ and $7$, and let $M_S$ be as in \eqref{eq:MS}.

Here $h(t(x))$ is about $6h(x)$, while $R_K(t(x))$ is at most about $4h(x)$, half of $h(x)$ for each of the eight points of $\Theta$, plus a multiple of $\log M_S(x)$; so for $\lambda<3/2$ the inequality at $t(x)$ bounds $h(x)$ by a multiple of $1+\log M_S(x)$. The device is Elkies's \cite[(10), p.~102]{Elkies}, on the curve $y^2=G(x)$ of genus $3$, where $t$ has degree $12$ and eight points above $0$, $1$ and $\infty$, and $3/2=12/8$. A genus-zero Belyi map of degree $D$ over $\Q$ with all $D+2$ points of its three fibers rational gives in the same way, in a coordinate in which these points are finite, every $\lambda<2D/(D+2)$, a range that grows with $D$ and stays below $2$. The cubic $x^2(3-2x)$, with $1-x^2(3-2x)=(1-x)^2(1+2x)$, gives every $\lambda<6/5$ once $x\mapsto2+1/x$ moves its triple pole from $\infty$ to $0$, and as \eqref{eq:abc} holds for every $\eta>0$ it would also serve for \cref{thm:all}; degree six is what puts the hypothesis of \cref{thm:B} at $\lambda<3/2$.

\begin{lemma}\label{lem:belyi}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a real number $c_1$ with $h(t(x))\ge6h(x)-c_1$ for every $x\in\overline\Q\setminus\Theta$ \cite[Theorem~VIII.5.6]{Silverman}.
\item Let $\mathfrak p$ be a prime of $K$ not above $2$, $3$, $5$ or $7$, and $x\in K\setminus\Theta$. At most one $\theta\in\Theta$ has $v_{\mathfrak p}(x-\theta)>0$, and for it $v_{\mathfrak p}(G(x))=v_{\mathfrak p}(x-\theta)$. If there is none, $t(x)$ and $1-t(x)$ are $\mathfrak p$-adic units.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) The differences of the elements of $\Theta$ are divisible by no prime other than $2$, $3$, $5$ and $7$, so the elements of $\Theta$ are $\mathfrak p$-integral and pairwise incongruent modulo $\mathfrak p$, and the first two assertions are \cref{lem:valG}. If $v_{\mathfrak p}(x)<0$, then $t(x)\equiv8/7$ and $1-t(x)\equiv-1/7$ modulo $\mathfrak p$, both units. If $v_{\mathfrak p}(x)\ge0$ and no $\theta$ has $v_{\mathfrak p}(x-\theta)>0$, every factor in \eqref{eq:belyi} is a unit at $\mathfrak p$.
\end{proof}

\begin{proposition}\label{prop:belyi}
Let $\lambda$ and $C$ be real numbers with $\lambda<3/2$ such that $h(z)\le\lambda R_K(z)+C$ for every $z\in K\setminus\{0,1\}$. Then there is a real number $C'$ with
\[
h(x)\le\frac{\lambda}{2d(6-4\lambda)}\log M_S(x)+C'\qquad\text{for every }x\in K\text{ with }G(x)\ne0.
\]
\end{proposition}

\begin{proof}
As $R_K\ge0$ and $h$ is unbounded on $K$, the hypothesis forces $\lambda\ge0$. Let $x\in K\setminus\Theta$. We count the primes in $R_K(t(x))$ by parity, as Pasten and Vidaux do in the proof of \cite[Lemma~2.2]{PastenVidaux}:
\begin{equation}\label{eq:parity}
R_K(t(x))\le4h(x)+\frac{\log M_S(x)}{2d}+c_2,\qquad c_2=\log210+4\log2+\frac12\sum_{\theta\in\Theta}h(\theta).
\end{equation}
The primes of $S$ contribute at most $d^{-1}\log\Nm(210\cO_K)=\log210$. By \cref{lem:belyi}(b), a prime $\mathfrak p\notin S$ that contributes has exactly one $\theta$ with $a=v_{\mathfrak p}(x-\theta)>0$, and $a$ is odd exactly when $\mathfrak p$ is counted in $M_S(x)$. As $1\le a/2$ for even $a$ and $1\le(a+1)/2$ for odd $a$,
\[
d\,R_K(t(x))\le d\log210+\frac12\sum_{\theta\in\Theta}\ \sum_{v_{\mathfrak p}(x-\theta)>0}v_{\mathfrak p}(x-\theta)\log\Nm\mathfrak p+\frac12\log M_S(x).
\]
For $y\in K^\times$ the sum of $v_{\mathfrak p}(y)\log\Nm\mathfrak p$ over the primes with $v_{\mathfrak p}(y)>0$ is at most $d\,h(1/y)=d\,h(y)$, and $h(x-\theta)\le h(x)+h(\theta)+\log2$; with $|\Theta|=8$ this gives \eqref{eq:parity}. Now $t(x)\in K\setminus\{0,1\}$, so the hypothesis, \cref{lem:belyi}(a) and \eqref{eq:parity} give
\[
6h(x)-c_1\le h(t(x))\le4\lambda h(x)+\frac{\lambda\log M_S(x)}{2d}+\lambda c_2+C.
\]
As $6-4\lambda>0$, the proposition holds with $C'=(c_1+\lambda c_2+C)/(6-4\lambda)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:B}]
With $a=\lambda/(2d(6-4\lambda))\ge0$ and $C'$ from \cref{prop:belyi}, and as $\log y\le y$ for $y\ge1$, every $x\in K$ with $G(x)\ne0$ has $h(x)\le a\,M_S(x)+|C'|\le(a+|C'|+1)M_S(x)$. So $T=K$ satisfies \labelcref{C:shifts} and \labelcref{C:height} of \cref{thm:crit}, with $\Theta$ and $S$ as above and $\kappa=1$, and $\Z$ is Diophantine in $K$.
\end{proof}

\begin{proof}[Proof of \cref{thm:all}]
Let $K$ be a number field, and take $C$ as in \eqref{eq:abc} with $\eta=1/4$. Then $h(x)\le\frac43R_K(x)+\frac43C$ for every $x\in K\setminus\{0,1\}$, so \cref{thm:B} applies with $\lambda=4/3$.
\end{proof}

\begin{remark}\label{rem:degree4}
If $K$ has a real place and $\Z$ is Diophantine in $K$, then $\Z$ is defined in $K$ by a polynomial with integer coefficients of total degree at most four; by \cref{thm:all}, this applies to every number field with a real place. The first assertion is the case $R=K$ of \cite[Proposition~4.3]{BBTR}; the argument is Skolem's reduction of degree over $\Z$ (see \cite[Theorem~7.5]{Davis73}), with a real embedding of $K$ in place of the reals. Indeed, let $P(X,Y)$ define $\Z$. Introducing a variable for each product of two factors in the monomials of $P$ replaces $P(X,Y)=0$ by finitely many equations $f_i=0$ with integer coefficients and of total degree at most two, with the same solutions in $X$. Put $f=\sum_if_i^2$. A real embedding of $K$ shows that $f(x,y,u)=0$ forces every $f_i(x,y,u)=0$; this is where the argument uses a real place.
\end{remark}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:QK}
Let $p_1\equiv1\pmod8$ and $p_2\equiv1\pmod{p_1}$ be primes unramified in $K$, and put $Q_K(w)=(w^2-p_1)(w^2-p_2)(w^2-p_1p_2)$. Then $Q_K$ has no zero in $K$, and for every positive integer $n$ there is $w\in\Z$ with $n\mid Q_K(w)$.
\end{lemma}

\begin{proof}
The prime $p_1$ has valuation one at the primes of $K$ above $p_1$, and $p_2$ and $p_1p_2$ have valuation one at those above $p_2$, so none of the three is a square in $K$. For the second assertion it suffices, by the Chinese remainder theorem, that $Q_K$ has a zero in $\Z_q$ for every prime $q$. For $q=2$, $p_1$ is a square in $\Z_2$, as $p_1\equiv1\pmod8$. For odd $q$ it suffices, by Hensel's lemma, that one of $p_1$, $p_2$ and $p_1p_2$ is a nonzero square modulo $q$. For $q=p_1$, $p_2\equiv1$ is one. For $q=p_2$, $p_1$ is one, as $\bigl(\frac{p_1}{p_2}\bigr)=\bigl(\frac{p_2}{p_1}\bigr)=1$ by quadratic reciprocity, $p_1$ being $1$ modulo $4$. For any other $q$, if neither $p_1$ nor $p_2$ is a square modulo $q$, then $p_1p_2$ is.
\end{proof}

\begin{proof}[Proof of \cref{cor:subrings}]
By \cref{thm:all} there is $P\in\Z[X,Y_1,\dots,Y_m]$ such that $\Z$ is the set of $x\in K$ with $P(x,y)=0$ for some $y\in K^m$; let $D$ be its degree in $Y_1,\dots,Y_m$. Fix a basis $\omega_1,\dots,\omega_d$ of $K$ over $\Q$ and variables $A=(A_{ij})_{i\le m,\,j\le d}$. As $K[X,A]$ is free over $\Q[X,A]$ with basis $\omega_1,\dots,\omega_d$, there are $P_1,\dots,P_d\in\Q[X,A]$, of degree at most $D$ in $A$, with
\begin{equation}\label{eq:coord}
P\Bigl(X,\sum_jA_{1j}\omega_j,\dots,\sum_jA_{mj}\omega_j\Bigr)=\sum_{k=1}^dP_k(X,A)\,\omega_k,
\end{equation}
an identity that persists when $X$ and $A$ are given values in $K$. Take a positive integer $c$ with $cP_k\in\Z[X,A]$ for every $k$, primes $p_1$ and $p_2$ as in \cref{lem:QK}, which exist by Dirichlet's theorem, and new variables $W$ and $U=(U_{ij})$. As each monomial of $cP_k$ has degree at most $D$ in $A$,
\[
G_k(X,W,U)=Q_K(W)^D\,cP_k\bigl(X,Q_K(W)^{-1}U\bigr)
\]
lies in $\Z[X,W,U]$. Combining $G_1,\dots,G_d$ by $f^2-s_0g^2$, as in the proof of \cref{lem:exist}\labelcref{ex:one}, gives $f_K\in\Z[X,W,U]$ that vanishes at a point of $K^{2+md}$ exactly when every $G_k$ does.

Let $x\in K$ and $(w,u)\in K^{1+md}$ with $f_K(x,w,u)=0$. Then $G_k(x,w,u)=0$ for every $k$, and $Q_K(w)\ne0$ by \cref{lem:QK}, so $a=Q_K(w)^{-1}u$ has $P_k(x,a)=0$ for every $k$. By \eqref{eq:coord}, $P(x,y)=0$ for $y_i=\sum_ja_{ij}\omega_j\in K$, so $x\in\Z$. Conversely let $n\in\Z$, take $y\in K^m$ with $P(n,y)=0$, and write $y_i=\sum_ja_{ij}\omega_j$ with $a_{ij}\in\Q$. By \eqref{eq:coord}, $\sum_kP_k(n,a)\omega_k=0$ with $P_k(n,a)\in\Q$, so $P_k(n,a)=0$ for every $k$. By \cref{lem:QK} there is $w\in\Z$ such that $Q_K(w)$ is divisible by a common denominator of the $a_{ij}$. Then $u=Q_K(w)a\in\Z^{md}$ and $G_k(n,w,u)=Q_K(w)^DcP_k(n,a)=0$ for every $k$, so $f_K(n,w,u)=0$. This proves the first assertion of \cref{cor:subrings}, with $r=1+md$. The others follow, as $\Z\subseteq R\subseteq K$, and Hilbert's tenth problem over $R$ then has a negative answer, as in \cref{sec:intro}.
\end{proof}

\begin{proof}[Proof of \cref{cor:re}]
For totally real $K$ the first assertion is also \cite[Corollary~1.1(3)]{BBTR}. Let $\omega_1,\dots,\omega_d$ be the basis. The projection of the set of solutions of a system over $K$ is recursively enumerable, as the solutions can be listed. Conversely, let $X\subseteq K^m$ be recursively enumerable. Then so is the set of $(a,b)\in\Z^{md}\times\Z^{md}$ with every $b_{kj}\ne0$ and $\bigl(\sum_j(a_{kj}/b_{kj})\omega_j\bigr)_k\in X$, so it is Diophantine in $\Z$ by the theorem of Davis, Putnam, Robinson and Matiyasevich \cite{DPR,Matiyasevich}. Now $x\in X$ exactly when there is $(a,b)$ in that set with $\prod_{j'}b_{kj'}\,x_k=\sum_ja_{kj}\omega_j\prod_{j'\ne j}b_{kj'}$ for every $k$. As $\Z$ is Diophantine in $K$ by \cref{thm:all}, the conditions that $a$, $b$ and the witnesses of that set are integers are existential in $K$, so $X$ is the projection of the set of solutions of a system with coefficients in $K$. If $X$ is moreover stable under every automorphism of $K$, it is Diophantine in $K$ by \cref{ex:galois}; and a set Diophantine in $K$ is recursively enumerable and stable, as an automorphism maps solutions to solutions. Finally $K\setminus\Z$ is recursively enumerable, as membership in $\Z$ can be read off the coordinates, and stable, so there is $g\in\Z[X,Y_1,\dots,Y_r]$ with $x\notin\Z$ exactly when $g(x,y)=0$ for some $y\in K^r$; then $x\in\Z$ exactly when $g(x,y)\ne0$ for every $y\in K^r$.
\end{proof}

\begin{proof}[Proof of \cref{cor:mazur}]
A Diophantine definition of $\Z$ gives a coordinate $x$ on an affine variety $V$ over $K$ with $x(V(K))=\Z$; $x$ is not constant on some irreducible component $V_1$ of the Zariski closure of $V(K)$; $V_1$ is geometrically integral as $V_1(K)$ is dense in it, and $W(K)$ is Zariski dense in the smooth locus $W$ of $V_1$, with $x(W(K))$ infinite. As $\Z$ is closed and discrete in $K_v$, the continuous map $x$ is constant on each connected component of the closure of $W(K)$ in $W(K_v)$, so there are infinitely many.
\end{proof}

\section{A height bound on a tube over a totally real field}\label{sec:tube}

Throughout this section $K$ is a totally real number field of degree $d$. We prove a height bound on a tube, \cref{thm:tube}: for $z$ in a subset $\mathcal D'$ of $K$ cut out by congruences at two primes and a positivity condition, $h(z)$ is at most a constant times a power of the product of the primes at which $z$ meets seven fixed points of $\PP^1(\Q)$ to positive odd order. With \cref{thm:crit} it gives \cref{thm:TR} (\cref{ssec:thmA}). The argument is that of the first author's paper \cite[\S\S3 and~10]{JaswalTR}, which follows Sun's over $\Q(\sqrt2)$ \cite[\S\S5--8]{Sun}; this section and \cref{app:shimura,app:cochain} give it in full. The tube prime $\mathfrak q$ makes the residual representation dihedral and locally irreducible, and the second prime $\mathfrak q'$ keeps it irreducible over $K(\zeta_3)$ for every $K$. In \cite{JaswalTR} the second prime is added only when $\sqrt3\in K$, and $\mathfrak q$ alone serves otherwise; here one tube serves every $K$.

\subsection{The tube}\label{ssec:tubedata}
For a prime $q\ge7$ put
\begin{gather*}
D_q=q^2+3,\qquad a_q=\frac{(q-3)(q+1)}{D_q},\qquad b_q=\frac{(q-1)(q+3)}{D_q^2},\\
x_q(z)=\frac{a_qz+b_q}{qz^2},\qquad j(x)=\frac{16x^2}{(x-4)^3},
\end{gather*}
\begin{equation}\label{eq:gq}
g_q(z)=\frac{(a_qz+b_q-qz^2)(a_qz+b_q-4qz^2)}{4q^2}=\frac{z^4}{4}\bigl(x_q(z)-1\bigr)\bigl(x_q(z)-4\bigr),
\end{equation}
and let $\mathcal C_q\subset\PP^1(\Q)$ consist of $\infty$ and the six points
\begin{gather*}
\gamma_1=0,\quad \gamma_2=-\frac{(q-1)(q+3)}{(q-3)(q+1)D_q},\quad \gamma_3=\frac{q-1}{D_q},\\
\gamma_4=-\frac{q+3}{qD_q},\quad \gamma_5=\frac{(q-1)(q+3)}{4qD_q},\quad \gamma_6=-\frac1{D_q}.
\end{gather*}
These are Sun's formulas \cite[(1.3)--(1.7)]{Sun} with $q$ in place of $367$. The map $x_q$ has a double pole at $0$, $x_q(\gamma_2)=0$, $x_q(\gamma_3)=x_q(\gamma_4)=1$ and $x_q(\gamma_5)=x_q(\gamma_6)=4$; the zeros of $g_q$ are $\gamma_3,\dots,\gamma_6$; and $z\mapsto j(x_q(z))$ is a rational function of degree $6$. The set $\mathcal C_q$ consists of the points of the fiber of $j\circ x_q$ over $0$, $\infty$ and $-16/27$ other than the two with $x_q(z)=-8$. We use the identities
\begin{equation}\label{eq:tubeids}
\begin{gathered}
a_q+1=\frac{2q(q-1)}{D_q},\qquad b_q+\frac13=\frac{q(q^3+9q+6)}{3D_q^2},\\
-\bigl(27j(x_q(z))+16\bigr)=-g_q(z)\Bigl(\frac{8(x_q(z)+8)}{z^2(x_q(z)-4)^2}\Bigr)^2,
\end{gathered}
\end{equation}
the last of which is \cite[(5.3)]{Sun} for general $q$.

For a prime $\mathfrak P$ of $K$ and $z\in K\setminus\mathcal C_q$, we say that $z$ has \emph{positive odd contact} with $\gamma_i$ at $\mathfrak P$ if $v_{\mathfrak P}(z-\gamma_i)$ is positive and odd, and with $\infty$ if $v_{\mathfrak P}(1/z)$ is. For a finite set $\Sigma$ of primes of $K$ let $\mathfrak N_\Sigma(z)$ be the product of $\Nm\mathfrak P$ over the primes $\mathfrak P\notin\Sigma$ at which $z$ has positive odd contact with a point of $\mathcal C_q$. Enlarging $\Sigma$ can only decrease $\mathfrak N_\Sigma$.

\begin{definition}\label{def:tube}
A \emph{tube datum} for $K$ is a quadruple $(q,\mathfrak q,q',\mathfrak q')$ such that
\begin{enumerate}[label=\textup{(T\arabic*)},ref=\textup{(T\arabic*)}]
\item\label{T1} $q\ge7$ is a prime with $q\equiv3\pmod4$, and $\mathfrak q$ is a prime of $K$ above $q$, unramified over $q$, of residue degree one;
\item\label{T2} $q'$ is a prime not dividing $6qD_q$, and $\mathfrak q'$ is a prime of $K$ above $q'$ such that $g_q(1)$ is a $q'$-adic unit and $3g_q(1)$ is not a square modulo $\mathfrak q'$.
\end{enumerate}
Its \emph{tube} is
\[
\mathcal D'=\bigl\{z\in K:\ v_{\mathfrak q}(z-1)\ge1,\ v_{\mathfrak q'}(z-1)\ge1\ \text{and}\ g_q(z)\ \text{is totally positive}\bigr\}.
\]
\end{definition}

By \labelcref{T2}, $q'\ne q$. The polynomials $D_q^2(a_qz+b_q-qz^2)$ and $D_q^2(a_qz+b_q-4qz^2)$ have integer coefficients and product $4q^2D_q^4g_q$, so $g_q$ has $q'$-integral coefficients.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tubeexists}
For every finite set of rational primes, $K$ has a tube datum $(q,\mathfrak q,q',\mathfrak q')$ with $q$ outside that set.
\end{lemma}

\begin{proof}
Since $x_q(1)=(a_q+b_q)/q$, \eqref{eq:gq} gives $g_q(1)=G(q)/(4q^2D_q^4)$ with
\[
G(q)=(q^2+4)(q^2-q+4)(q^3+4q+3)(4q^3-q^2+10q+3),
\]
and $g_q(1)>0$, as $0<x_q(1)=(a_q+b_q)/q<1$. The resultants of $q^2+4$ with $q^2-q+4$, $q^3+4q+3$, $4q^3-q^2+10q+3$, $q^2+3$ and $q$ are $4$, $9$, $193$, $1$ and $4$ in absolute value. Choose a prime $\ell\equiv1\pmod4$, unramified in $K$, with $\ell\nmid2\cdot3\cdot193$, and $r\in\Z$ with $r^2\equiv-4\pmod\ell$ and $v_\ell(r^2+4)=1$ (replace $r$ by $r+\ell$ if needed, as $\ell\nmid2r$). Every integer $q\equiv r\pmod{\ell^2}$ then has $v_\ell(q^2+4)=1$, while the other three factors of $G(q)$, and $D_q$ and $q$, are prime to $\ell$; so $v_\ell(3g_q(1))=1$.

Let $\tilde K$ be the Galois closure of $K$ over $\Q$. The field $\tilde K\cap\Q(\zeta_{12\ell^2})$ is abelian, totally real and unramified at $\ell$, so it lies in $\Q(\zeta_{12})$, the fixed field in $\Q(\zeta_{12\ell^2})$ of the inertia group at $\ell$, and hence in $\Q(\sqrt3)$. The element of $\Gal(\Q(\zeta_{12\ell^2})/\Q)=(\Z/12\ell^2\Z)^\times$ that is $11$ modulo $12$ and $r$ modulo $\ell^2$ acts on $\Q(\zeta_{12})$ as complex conjugation, which fixes $\sqrt3=\zeta_{12}+\zeta_{12}^{-1}$, so together with the identity of $\Gal(\tilde K/\Q)$ it defines an element of $\Gal(\tilde K(\zeta_{12\ell^2})/\Q)$. By Chebotarev's theorem there are infinitely many primes $q$, unramified in $\tilde K(\zeta_{12\ell^2})$, with this Frobenius: they split completely in $\tilde K$, and $q\equiv11\pmod{12}$, $q\equiv r\pmod{\ell^2}$. Take one with $q\ge7$ outside the given set, and any prime $\mathfrak q$ of $K$ above it; then \labelcref{T1} holds.

As $\ell\ne3$ is unramified in $K$, $3g_q(1)$ has valuation $1$ at every prime of $K$ above $\ell$, so $K(\sqrt{3g_q(1)})$ is a quadratic extension of $K$. By Chebotarev's theorem the primes of $K$ inert in it have density $1/2$. Take such a prime $\mathfrak q'$, above a prime $q'$ that does not divide $6qD_qG(q)$. Then $g_q(1)$ is a $q'$-adic unit, and $3g_q(1)$ is a unit and not a square modulo $\mathfrak q'$, which is \labelcref{T2}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tubeprime}
Let $\mathfrak q$ be a prime of $K$ above $q$, unramified over $q$, and $z\in K$ with $v_{\mathfrak q}(z-1)\ge1$. Put $j_z=j(x_q(z))$. Then $v_{\mathfrak q}(x_q(z))=v_{\mathfrak q}(x_q(z)-4)=-1$ and $v_{\mathfrak q}(j_z)=1$.
\end{lemma}

\begin{proof}
By \eqref{eq:tubeids} and $D_q\equiv3\pmod q$, $a_q\equiv-1$ and $b_q\equiv-\frac13$ modulo $q$. Since $z\equiv1$ and $v_{\mathfrak q}(qz^2)=1$, both $a_qz+b_q$ and $a_qz+b_q-4qz^2$ are congruent to the unit $-\frac43$ modulo $\mathfrak q$. Hence $v_{\mathfrak q}(x_q(z))=v_{\mathfrak q}(x_q(z)-4)=-1$ and $v_{\mathfrak q}(j_z)=-2+3=1$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:contacts}
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{cont:q} $v_{\mathfrak q}(\gamma_i-1)\le0$ for $1\le i\le6$ and every prime $\mathfrak q$ of $K$ above $q$ unramified over $q$; hence $\mathcal D'\cap\mathcal C_q=\emptyset$ for every tube datum.
\item\label{cont:pos} If $z\in K$ and $z-1$ is totally positive, then $g_q(z)$ is totally positive.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $\gamma_1-1=-1$, let $2\le i\le6$ and suppose $v_{\mathfrak q}(\gamma_i-1)\ge1$. Then \cref{lem:tubeprime} with $z=\gamma_i$ gives $v_{\mathfrak q}(x_q(\gamma_i))=-1$, whereas $x_q(\gamma_i)\in\{0,1,4\}$, and $v_{\mathfrak q}(1)=v_{\mathfrak q}(4)=0$ as $q$ is odd. A point $z$ of $\mathcal D'$ has $v_{\mathfrak q}(z-1)\ge1$, so $z\ne\gamma_i$, and $z\ne\infty$. (b) As $0<a_q,b_q<1$, every real $y>1$ has $0<x_q(y)<(a_q+b_q)/q<1$, so $g_q(y)>0$ by \eqref{eq:gq}. Every real embedding of $z$ exceeds $1$.
\end{proof}

\subsection{The Shimura curve of discriminant six}\label{ssec:shimura}
Let $\mathbf B$ be the quaternion algebra over $\Q$ generated by $\mathbf i,\mathbf j$ with $\mathbf i^2=2$, $\mathbf j^2=-3$ and $\mathbf i\mathbf j=-\mathbf j\mathbf i$. It is ramified exactly at $2$ and $3$, $O=\Z[\mathbf i,(1+\mathbf j)/2]$ is a maximal order, and $\mu=2\mathbf j+\mathbf i\mathbf j$ has $\mu^2=-6$. Let $\mathcal X$ be the curve over $\Q$ that classifies quadruples $(A,\iota,\lambda,\alpha)$: an abelian surface $A$, an embedding $\iota\colon O\to\operatorname{End}(A)$, a principal polarization $\lambda$ whose Rosati involution induces $b\mapsto\mu^{-1}\bar b\mu$ on $O$, and an $O$-linear isomorphism $\alpha\colon O/3O\to A[3]$. Forgetting $\iota$ and $\alpha$ maps $\mathcal X$ to the quotient $V_W$ of the Shimura curve of $O$ by its Atkin--Lehner group $W\cong(\Z/2\Z)^2$. Let $\hat O=O\otimes\hat\Z$, let $\mathcal N$ be the normalizer of $\hat O$ in $(\mathbf B\otimes\mathbf A_f)^\times$, and let
\[
\mathcal G=\mathcal N/\mathbf A_f^\times\ker\bigl(\hat O^\times\to(O/3O)^\times\bigr),\qquad\mathbf u=1+\mathbf i+\mathbf j.
\]
The group $\mathcal G$ acts on $\mathcal X$ over $\Q$, through the level structure and the Atkin--Lehner operators. For $n\in\mathcal N$ with component $n_3$ at $3$, we call $v_3(\mathrm{Nrd}(n_3))$, with $\mathrm{Nrd}$ the reduced norm of $\mathbf B$, the \emph{$3$-adic valuation} of the class of $n$ in $\mathcal G$; it is well defined modulo $2$. For $j_0\in K$, we say that the fiber of $\mathcal X$ above $j_0$ has \emph{complex multiplication} if $\operatorname{End}^0(A\otimes\overline K)\ne \mathbf B$ for the surfaces $A$ in it, and we call $j_0$ \emph{admissible} if $j_0\notin\{0,-16/27\}$ and this fiber has no complex multiplication.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:shimura}
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{shim:curve} $V_W$ is $\PP^1_\Q$, with a coordinate $j$ whose elliptic points have orders $4$, $6$ and $2$ above $j=0$, $\infty$ and $-16/27$; the points of the Shimura curve above $j=0$ have complex multiplication by $\Z[\sqrt{-1}]$; and the quotient of the Shimura curve by the Atkin--Lehner involution $w_2$ has function field $\Q(j)\bigl(\sqrt{-(27j+16)}\bigr)$.
\item\label{shim:group} $\mathcal G$ has order $144$ and a normal subgroup $U\cong(\Z/3\Z)^2$ with $\mathcal G/U\cong D_8\times\Z/2\Z$, where the rotations of $D_8$ are the images of the elements of even $3$-adic valuation, and the image of $\mathbf u$ in $D_8$ is a rotation of order $4$; the component at $3$ of every element of $\mathcal N$ whose class lies in $U$ is a scalar times an element of $1+\mathbf j(O\otimes\Z_3)$. Let $j_0\in K$ be admissible, and let $K_{j_0}$ be the splitting field over $K$ of the fiber above $j_0$. Then the fiber is a $\mathcal G$-torsor, and for each point $x$ of it there is an injective homomorphism $g\mapsto c_g$ from $\Gal(K_{j_0}/K)$ to the opposite group of $\mathcal G$ such that $g(n\cdot x)=nc_g\cdot x$ for $n\in\mathcal G$; the elements $g$ with $c_g$ of even $3$-adic valuation fix exactly $K\bigl(\sqrt{-(27j_0+16)}\bigr)$.
\item\label{shim:ram} There is a finite set $\Sigma_q$ of primes of $K$ with the following property. Let $z\in K\setminus\mathcal C_q$ with $j(x_q(z))\notin\{0,\infty,-16/27\}$, and $\mathfrak P\notin\Sigma_q$. The fiber above $j(x_q(z))$ is unramified at $\mathfrak P$ unless $z$ has positive odd contact with a point of $\mathcal C_q$ at $\mathfrak P$, and then inertia at $\mathfrak P$ acts on it through a group of order $2$.
\item\label{shim:inertia} There is a finite set $S_K$ of rational primes with the following property. Let $\mathfrak P$ be a prime of $K$ above a prime not in $S_K$, and $j_0\in K$ admissible with $v_{\mathfrak P}(j_0)=1$. Then the image of an inertia group at $\mathfrak P$ under the homomorphism $g\mapsto c_g$ of \labelcref{shim:group} for the fiber above $j_0$ is a conjugate of the cyclic group of order $4$ generated by the class of $\mathbf u$.
\end{enumerate}
\end{proposition}

The surface $A_z$ below need not be defined over $K$. \cref{shim:rep} uses quasi-isogenies from its conjugates, corrected by a cochain $\vartheta$, to turn the Galois action into a representation $R_\ell$ of $G_K$; on an open subgroup it is the action on $V_\ell(A_z)$, and $\mbox{$R_\ell\cong r_\ell^{\oplus2}$}$ with $r_\ell$ of dimension two. The proof of \cref{thm:tube} works with $\bar r_3$ and its projective image. Let $z\in K\setminus\mathcal C_q$ be such that $j_z=j(x_q(z))$ is admissible, put $K_z=K_{j_z}$, and let $A_z$ be the abelian surface over $K_z$ given by a point of the fiber above $j_z$. A $2$-cochain $\varsigma$ on $G_K$ is \emph{normalized} if $\varsigma(1,g)=\varsigma(g,1)=1$. For $\mathbf B$-linear quasi-isogenies $\varphi_g\colon{}^gA_z\to A_z$, $g\in G_K$, put $\psi_g=(\deg\varphi_g)^{-1/4}\varphi_g$. For a continuous map $\vartheta\colon G_K\to\mu_\infty$ put $\delta\vartheta(g,h)=\vartheta(g)\vartheta(h)\vartheta(gh)^{-1}$ and $\chi=\vartheta^2$, let $E_\ell$ be a finite extension of $\Q_\ell$ that contains the values of $\vartheta$ and the numbers $(\deg\varphi_g)^{1/4}$ and splits $\mathbf B$, and put $R_\ell(g)=\vartheta(g)^{-1}\psi_g\circ g$ on $V_\ell(A_z)\otimes_{\Q_\ell}E_\ell$. Let $\chi_{\mathrm{cyc}}$ be the $\ell$-adic cyclotomic character.

\needspace{4\baselineskip}
\begin{proposition}\label{shim:rep}
All homomorphisms between Galois conjugates of $A_z$ over $\overline K$ are defined over $K_z$. There are $\mathbf B$-linear quasi-isogenies $\varphi_g\colon{}^gA_z\to A_z$, depending only on the image of $g$ in $\Gal(K_z/K)$, with $\varphi_1=\mathrm{id}$; for them $\psi_g\circ{}^g\psi_h=\varsigma(g,h)\,\psi_{gh}$ with $\varsigma(g,h)\in\{\pm1\}$, and $\varsigma$ is a normalized $2$-cocycle inflated from $\Gal(K_z/K)$. If $\delta\vartheta=\varsigma$, then $\vartheta|_{G_{K_z}}$ is a homomorphism and $\chi$ a character, the fixed field $K'_z$ of the kernel of $\vartheta|_{G_{K_z}}$ is a finite Galois extension of $K$ (\cref{lem:factor}), $R_\ell$ is a continuous representation of $G_K$ commuting with $\mathbf B$, $R_\ell\cong r_\ell^{\oplus2}$ with $r_\ell$ of dimension two and $\det r_\ell=\chi_{\mathrm{cyc}}\chi^{-1}$, and on $G_{K'_z}$, $R_\ell$ is the Galois action on $V_\ell(A_z)$. There is a map $\rho\colon G_K\to\mathcal N/\Q^\times$ with $\rho(gh)=\rho(h)\rho(g)$, lifting the homomorphism $g\mapsto c_g$ of \cref{prop:shimura}\labelcref{shim:group} for the point that gives $A_z$, such that, for every such $\vartheta$ and a suitable isomorphism $\mathbf B\otimes E_3\cong\mathrm M_2(E_3)$, the image of $r_3(g)$ in $\mathrm{PGL}_2(E_3)$ is that of $\rho(g)_3^{-1}$, where $\rho(g)_3$ is the $3$-component of $\rho(g)$.
\end{proposition}

\Cref{app:shimura} proves \cref{prop:shimura,shim:rep} from published sources. From now on $(q,\mathfrak q,q',\mathfrak q')$ is a tube datum for $K$ with $q\notin S_K$, which exists by \cref{lem:tubeexists}, and $\mathcal D'$ is its tube. We write $\bar r_3$ for the semisimplification of the reduction of $r_3$, and $\mathbb P\bar r_3$ for its image in $\mathrm{PGL}_2(\overline{\FF}_3)$, which does not depend on $\vartheta$, since another choice of $\vartheta$ twists $r_3$ by a character.

The proof of \cref{thm:tube} rests on two features of this setting. First, $j\circ x_q$ pulls back the elliptic points of $V_W$, of orders $e_b=4$, $6$ and $2$ above $b=0$, $\infty$ and $-16/27$, to the following points, with the local degrees of $j\circ x_q$ in parentheses:
\begin{center}
\begin{tabular}{lll}
$b=0$: & $z=0$, $\gamma_2$, $\infty$ (each $2$), & $e_b=4$;\\
$b=\infty$: & $z=\gamma_5$, $\gamma_6$ (each $3$), & $e_b=6$;\\
$b=-16/27$: & $z=\gamma_3$, $\gamma_4$ (each $1$) and the two roots of $x_q(z)=-8$ (each $2$), & $e_b=2$.
\end{tabular}
\end{center}
By Abhyankar's lemma the pulled-back cover is branched exactly at the seven points of $\mathcal C_q$, each with inertia of order $2$. This is why the fiber above $j(x_q(z))$ ramifies, outside $\Sigma_q$, only at the primes at which $z$ has positive odd contact with a point of $\mathcal C_q$ (\cref{prop:shimura}\labelcref{shim:ram}), and why $\mathfrak N_\Sigma$ counts only these primes. Second, as $3$ ramifies in $\mathbf B$, $\mathbb P\bar r_3$ factors through the classes of the $3$-components of $\rho$ in $(\mathbf B\otimes\Q_3)^\times/\Q_3^\times(1+\mathbf j(O\otimes\Z_3))$, a dihedral group of order $8$ (\cref{lem:fiber}\labelcref{fib:c}). The tube $\mathcal D'$ is a residue disc around $1$ at $\mathfrak q$ and at $\mathfrak q'$, cut down by a positivity condition. At $\mathfrak q$, where $j_z$ has valuation one, inertia has projective image of order $4$, which a Frobenius inverts as $q\equiv3\pmod4$, so $\bar r_3$ is irreducible there; the positivity of $g_q(z)$ makes the quadratic field cut out by this cyclic group totally imaginary; and at $\mathfrak q'$ the choice in \labelcref{T2} makes that field differ from $K(\zeta_3)$. So $\bar r_3$ is induced from a character of a CM field and stays irreducible over $K(\zeta_3)$, which is what Steps~4 and~5 of the proof of \cref{thm:tube} need.

\begin{lemma}\label{lem:goodred}
Let $z\in K\setminus\mathcal C_q$ with $j_z$ admissible. Then $A_z$ has potentially good reduction at every prime of $K_z$ and good reduction at every prime of $K_z$ not above $3$, and over $K_z(A_z[5])$ it has good reduction at every prime above $3$.
\end{lemma}

\begin{proof}
First, $A_z$ has potentially good reduction at every prime of $K_z$ \cite[Proposition~3.1]{Jordan}, since $\iota(O)\subseteq\operatorname{End}_{K_z}(A_z)$ by \cref{shim:rep}. Consequently $A_z$ has good reduction at every prime of $K_z$ not above $3$: inertia there acts on $T_3(A_z)$ through a finite group and trivially on $A_z[3]$, which is rational over $K_z$, and $1+3M_4(\Z_3)$ has no nontrivial element of finite order \cite[Theorems~1 and~2]{SerreTate}. With $5$ in place of $3$ the same argument gives good reduction over $K_z(A_z[5])$ at the primes above $3$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fiber}
Let $z\in\mathcal D'$ with $j_z$ admissible, and let $\vartheta$ and $r_3$ be as in \cref{shim:rep}. Let $G_{K_{\mathfrak q}}\supset I_{\mathfrak q}$ be decomposition and inertia groups at $\mathfrak q$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{fib:a} The images of $I_{\mathfrak q}$ in $\mathrm{PGL}_2(E_3)$ under $r_3$ and in $\mathrm{PGL}_2(\overline{\FF}_3)$ under $\mathbb P\bar r_3$ are cyclic of order $4$, and a Frobenius element at $\mathfrak q$ conjugates a generator $\tau$ of either to $\tau^{-1}$.
\item\label{fib:b} $\bar r_3|_{G_{K_{\mathfrak q}}}$ is absolutely irreducible, and the Weil--Deligne representation attached to $r_3|_{G_{K_{\mathfrak q}}}$ has irreducible Weil part and zero monodromy.
\item\label{fib:c} $\mathbb P\bar r_3(G_K)$ is dihedral of order $8$, and the fixed field of its cyclic subgroup of order $4$ is $M_z=K\bigl(\sqrt{-g_q(z)}\bigr)$, a totally imaginary quadratic extension of $K$.
\item\label{fib:d} $\bar r_3|_{G_{K(\zeta_3)}}$ is absolutely irreducible.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:tubeprime}, $v_{\mathfrak q}(j_z)=1$, so by \cref{prop:shimura}\labelcref{shim:inertia} the inertia group of $K_z/K$ at a prime above $\mathfrak q$ is generated by a conjugate of $[\mathbf u]$, of order $4$. By \cref{lem:goodred}, $\mathbb Pr_3$ is trivial on $I_{\mathfrak q}\cap G_{K_z}$, so $\mathbb Pr_3(I_{\mathfrak q})$ is cyclic of order dividing $4$, generated by the image of $\rho(g)_3^{-1}$ for an element $g\in I_{\mathfrak q}$ that maps to that generator. Modulo scalars and $1+3(O\otimes\Z_3)$, $\rho(g)_3^{-1}$ is a conjugate of $\mathbf u$ or of $\mathbf u^{-1}$, and multiplying a unit of $O\otimes\Z_3$ by an element of $1+3(O\otimes\Z_3)$ changes neither its reduced trace nor its reduced norm modulo $3$. The reduced characteristic polynomial of $\mathbf u$ is $X^2-2X+2$, and modulo $3$ its roots in $\FF_9$ have ratio of order $4$, as have those of $\mathbf u^{-1}$; so $\mathbb P\bar r_3(I_{\mathfrak q})$ is cyclic of order $4$, and so is $\mathbb Pr_3(I_{\mathfrak q})$, which maps onto it. They have order prime to $q$, so they factor through tame inertia, on which a Frobenius acts by raising to the power $\Nm\mathfrak q=q$, and $\tau^q=\tau^{-1}$ as $q\equiv3\pmod4$.

(b) The element $\tau$ has two fixed points $P_1,P_2$ on $\PP^1(\overline{\FF}_3)$, with multipliers $\nu$ and $\nu^{-1}$ of order $4$. A Frobenius element $\mathrm{Fr}$ maps the fixed points of $\tau$ to those of $\mathrm{Fr}\,\tau\,\mathrm{Fr}^{-1}=\tau^{-1}$, which are again $P_1,P_2$, and the multiplier of $\tau^{-1}$ at $\mathrm{Fr}(P_1)$ is $\nu$, while at $P_1$ it is $\nu^{-1}\ne\nu$; so $\mathrm{Fr}(P_1)=P_2$. Hence the image of $G_{K_{\mathfrak q}}$ fixes no point of $\PP^1$, and $\bar r_3|_{G_{K_{\mathfrak q}}}$ is absolutely irreducible; the same argument over $E_3$ shows that the Weil part is irreducible. An open subgroup of $I_{\mathfrak q}$ acts on $r_3$ through a character of finite order, so the monodromy is zero.

(c) For $g\in G_K$ let $\rho(g)_3\in(\mathbf B\otimes\Q_3)^\times$ be the component at $3$ of $\rho(g)$, defined up to $\Q^\times$, and let $\mathfrak P_3=\mathbf j(O\otimes\Z_3)$. The group $(\mathbf B\otimes\Q_3)^\times/\Q_3^\times(1+\mathfrak P_3)$ is dihedral of order $8$, and its rotations are the classes of even $3$-adic valuation (\cref{app:shimura}, proof of \cref{prop:shimura}\labelcref{shim:group}). As $\rho(gh)=\rho(h)\rho(g)$, the classes of the $\rho(g)_3$ in this group define an antihomomorphism from $G_K$; its kernel $H_3$ is a normal subgroup of $G_K$, and $G_K/H_3$ is isomorphic to a subgroup of the dihedral group of order $8$. For $g\in H_3$, $\rho(g)_3$ is a scalar times an element of $1+\mathfrak P_3$, whose reduced characteristic polynomial is congruent to $(X-1)^2$ modulo $3$; so by the last assertion of \cref{shim:rep} all eigenvalues of $\bar r_3(g)$ coincide, and $\mathbb P\bar r_3(g)$ has order $1$ or $3$. Hence $\mathbb P\bar r_3(H_3)$ is a normal $3$-subgroup of $\mathbb P\bar r_3(G_K)$. A nontrivial $3$-subgroup of $\mathrm{PGL}_2(\overline{\FF}_3)$ has exactly one fixed point on $\PP^1$, which the whole image would then fix, against (b); so $\mathbb P\bar r_3(H_3)=1$, and $\mathbb P\bar r_3(G_K)$ is a quotient of $G_K/H_3$, of order at most $8$. By (a) it contains a cyclic group of order $4$ and an element inverting it. Hence it is dihedral of order $8$.

Let $d_z=-(27j_z+16)$. By \eqref{eq:tubeids}, $d_z=-g_q(z)s^2$ with $s=8(x_q(z)+8)/(z^2(x_q(z)-4)^2)$, and $s\ne0$, as $x_q(z)=-8$ would give $j_z=-16/27$, against $v_{\mathfrak q}(j_z)=1$ (\cref{lem:tubeprime}). As $g_q(z)$ is totally positive, $d_z$ is totally negative, so $K(\sqrt{d_z})=M_z$ is a totally imaginary quadratic extension of $K$. Let $\mathcal G_0\subset\mathcal G$ be the subgroup of index $2$ of classes of even $3$-adic valuation. By \cref{prop:shimura}\labelcref{shim:group}, the $g\in G_K$ with $c_g\in\mathcal G_0$ form $G_{M_z}$, of index $2$ in $G_K$. For these, $\rho(g)$ lifts $c_g$, so $\rho(g)_3$ has even $3$-adic valuation and its class is a rotation; as the rotations form a cyclic group and $\mathbb P\bar r_3$ factors through $G_K/H_3$, $\mathbb P\bar r_3(G_{M_z})$ is abelian. As $\mathrm{Nrd}\,\mathbf u=2$ is prime to $3$, $[\mathbf u]\in\mathcal G_0$, and $\mathcal G_0$ is normal, so $I_{\mathfrak q}\subseteq G_{M_z}$ by \cref{prop:shimura}\labelcref{shim:inertia}, and $\mathbb P\bar r_3(G_{M_z})$ contains the cyclic group $\langle\tau\rangle$ of order $4$ of (a). In the dihedral group of order $8$ the centralizer of $\tau$ is $\langle\tau\rangle$; so $\mathbb P\bar r_3(G_{M_z})=\langle\tau\rangle$, the cyclic subgroup of order $4$. Its preimage in $G_K$ has index $2$ and contains $G_{M_z}$, so its fixed field is $M_z$.

(d) The group $H=\mathbb P\bar r_3(G_{K(\zeta_3)})$ has index at most $2$ in the dihedral group of order $8$, and order prime to $3$, so $\bar r_3|_{G_{K(\zeta_3)}}$ is absolutely reducible exactly when $H$ fixes a point of $\PP^1$. The dihedral group of order $8$ and its two Klein four-subgroups fix no point, since commuting involutions of $\mathrm{PGL}_2$ have disjoint pairs of fixed points. So reducibility forces $H$ to be the cyclic subgroup of order $4$, that is $K(\zeta_3)=M_z$, that is $3g_q(z)\in K^{\times2}$. But $g_q$ has $q'$-integral coefficients and $z\equiv1\pmod{\mathfrak q'}$, so $3g_q(z)\equiv3g_q(1)\pmod{\mathfrak q'}$, a unit that is not a square modulo $\mathfrak q'$ by \labelcref{T2}.
\end{proof}

\subsection{Splitting a \texorpdfstring{$2$}{2}-cocycle}\label{ssec:cochain}
Characters are continuous of finite order and are identified by class field theory with characters of $K_v^\times$ or of $\mathbf A_K^\times/K^\times$. For a finite prime $v$ of $K$ let $U_v^{(0)}=\cO_v^\times$, $U_v^{(i)}=1+\mathfrak p_v^i$, and $e_v$ the absolute ramification index, and let $S_2$ be the set of dyadic primes of $K$. The following proposition, proved in \cref{app:cochain}, supplies the cochain $\vartheta$ of \cref{shim:rep} with control of its ramification; it needs $\varsigma$ normalized, which $\varphi_1=\mathrm{id}$ ensures. For $K=\Q$ compare \cite[Lemma~4.5]{OpenAI}, and for $K=\Q(\sqrt2)$ a statement of this kind is \cite[Theorem~1.7]{Sun}.

\begin{proposition}\label{prop:cochain}
Let $Z$ be a finite set of primes of $K$. There is a constant $C\ge1$, depending only on $K$ and $Z$, with the following property. Let $T_0$ be a finite set of finite primes of $K$ containing $S_2$, let $K_0/K$ be a finite Galois extension unramified at every finite prime outside $T_0$, and let $\varsigma$ be a normalized $2$-cocycle on $G_K$ with values in $\{\pm1\}$, inflated from $\Gal(K_0/K)$. Let $T_-$ be the set of odd primes $v\in T_0$ at which the class of $\varsigma$ in $\operatorname{Br}(K_v)$ has invariant $\frac12$, and let $2^N=\max_{v\in T_-}2^{v_2(\Nm v-1)}$, with $2^N=2$ if $T_-=\emptyset$. Then there are
\begin{itemize}
\item a set $Q$ of $d-1$ odd primes of $K$, disjoint from $Z$, with $\Nm\mathfrak Q\le C\cdot2^{c'dN}$ for $\mathfrak Q\in Q$, where $c'$ is an absolute constant;
\item a character $\chi$ of $G_K$ of order $m\le C\cdot2^N$ and a continuous map $\vartheta\colon G_K\to\mu_{2m}$ with $\vartheta^2=\chi$ and $\delta\vartheta=\varsigma$,
\end{itemize}
such that $\chi$ and the homomorphism $\vartheta|_{G_{K_0}}$ are unramified at every finite prime outside $T_0\cup Q$ and tamely ramified at every odd prime, the conductor exponent of $\chi$ at each $v\in S_2$ is at most $C$, and the fixed field $K'$ of the kernel of $\vartheta|_{G_{K_0}}$ has $[K':K]\le2m[K_0:K]$.
\end{proposition}

\subsection{The bound}\label{ssec:bound}

\needspace{4\baselineskip}
\begin{theorem}\label{thm:tube}
Let $\Sigma$ be a finite set of primes of $K$. Then $\mathcal D'\cap\mathcal C_q=\emptyset$, and there are real numbers $H,\kappa>0$ such that
\[
h(z)\le H\,\mathfrak N_\Sigma(z)^\kappa\qquad\text{for every }z\in\mathcal D'.
\]
\end{theorem}

For $K=\Q(\sqrt2)$ and $q=367$, the bound on the set defined by the conditions at $\mathfrak q$ and at the real places alone is Sun's \cite[Theorem~8.10]{Sun}.

The exponent $\kappa$ depends only on $d$. The factor $H$ is not effective: it depends on the finite sets $S_K$ and $\Sigma_q$ of \cref{prop:shimura}, on Belyi maps on the components of a Shimura curve when $d>1$, on the constant in a comparison of heights, and on the finitely many imaginary quadratic orders of class number at most $16d$.

\begin{proof}
The first assertion is \cref{lem:contacts}\labelcref{cont:q}. Enlarging $\Sigma$ decreases $\mathfrak N_\Sigma$, so we may assume that $\Sigma$ contains the primes above $2$, $3$, $q$ and $q'$ and the set $\Sigma_q$ of \cref{prop:shimura}\labelcref{shim:ram}. Below, $C,C',\dots$ are positive constants that depend on $K$, the tube datum, $\Sigma$ and the fixed choices made along the way, never on $z$; for $z\in\mathcal D'$ write $\mathfrak N=\mathfrak N_\Sigma(z)\ge1$, and call a quantity that depends on $z$ \emph{polynomially bounded} if it is at most $C\mathfrak N^{C'}$. In outline, Steps 1--5 attach to $z$ a $3$-adic Galois representation and prove it modular, and Step 6 shows that the norm of its conductor is polynomially bounded. Steps 7 and 8(i)--(ii) find $A_z$, up to isogeny over $K'_z$, in the Jacobian of Carayol's Shimura curve over $K$ (a modular curve when $K=\Q$), at a level that the conductor bounds; Steps 8(iii)--(iv) bound the Faltings height of $A_z$; and Step~8(v) returns to the curve of discriminant six, whose points give the surfaces $A_z$, and bounds $h(z)$ by that height. Step 9 treats the fibers with complex multiplication.

\emph{Step 0.} For $z\in\mathcal D'$, $v_{\mathfrak q}(j_z)=1$ by \cref{lem:tubeprime}, so $j_z\notin\{0,-16/27\}$, and $j_z$ is admissible unless its fiber has complex multiplication. The surfaces $A$ in that fiber have $O\subseteq\operatorname{End}(A\otimes\overline K)$, and $\operatorname{End}^0(A\otimes\overline K)$ is $\mathbf B$ or $M_2(k)$ for an imaginary quadratic field $k$.

\emph{Step 1 (the cochain and $r_3$).} Let $z\in\mathcal D'$ with $j_z$ admissible, let $K_z$, $A_z$ and $\varsigma$ be as in \cref{shim:rep}, and let $T_0$ be the union of $\Sigma$ and the primes outside $\Sigma$ at which $z$ has positive odd contact with a point of $\mathcal C_q$. By \cref{prop:shimura}\labelcref{shim:ram}, $K_z/K$ is unramified outside $T_0$. \Cref{prop:cochain} with $Z=\Sigma$ and $K_0=K_z$ gives $Q$, $\chi$ of order $m$, $\vartheta$ and the field $K'_z$. The primes of $T_-$ outside $\Sigma$ divide $\mathfrak N$, so $2^N\le C\mathfrak N$ and
\[
m\le C\mathfrak N,\qquad[K'_z:\Q]\le2\cdot144\,dm\le C\mathfrak N,\qquad\Nm\mathfrak Q\le C\mathfrak N^{c'd}\ \ (\mathfrak Q\in Q).
\]
Let $r_3$ be the representation of \cref{shim:rep} for this $\vartheta$. It is unramified at every finite $v\notin T_0\cup Q$: such a $v$ does not divide $3$, $I_v\subset G_{K_z}$, $\vartheta|_{I_v}=1$, and $A_z$ has good reduction above $v$ (\cref{lem:goodred}).

\emph{Step 2 (the prime $\mathfrak q$).} This step gives the essentially square-integrable component at $\mathfrak q$ that Step~7 needs when $d$ is even: there the quaternion algebra ramifies at $\mathfrak q$, and the transfer to it needs such a component. \Cref{lem:fiber} applies. Consequently, if $\Pi$ is a cuspidal automorphic representation of $\mathrm{GL}_2(\mathbf A_K)$ of parallel weight $2$, with central character of finite order, whose $3$-adic Galois representation is $r_3$ up to duals and twists by characters, then $\Pi_{\mathfrak q}$ is supercuspidal. Indeed, if $\Pi_{\mathfrak q}$ were a principal series, then by Jarvis's theorem \cite[Theorem~7.2]{Jarvis}, valid over every totally real field, the Weil part of the Frobenius-semisimplified Weil--Deligne representation at $\mathfrak q$ of that Galois representation would be a sum of two characters; if $\Pi_{\mathfrak q}$ were special, $\Pi$ would satisfy the hypothesis of \cite[\S0.3]{Carayol}, and Carayol's theorem \cite[Th\'eor\`eme~(A)]{Carayol} would give the same. Either way the Weil part of the Weil--Deligne representation of $r_3$ at $\mathfrak q$ would be reducible, as duals and twists preserve reducibility, against \cref{lem:fiber}\labelcref{fib:b}.

\emph{Step 3 (the primes above $3$).} Let $v$ be a prime of $K$ above $3$. Then $r_3|_{G_{K_v}}$ is potentially Barsotti--Tate and not potentially ordinary. Indeed, over a finite extension $F'$ of $K_v$ containing a completion of $K'_z$ and over which $A_z$ has good reduction (\cref{lem:goodred}), $V_3(A_z)\otimes E_3\cong r_3^{\oplus2}$, so $r_3$ is crystalline with Hodge--Tate weights $0$ and $1$ there. The $3$-divisible group $\mathcal G_3=A_z[3^\infty]$ over the integers of $F'$ has no \'etale part, after any finite extension: $V_3$ of its \'etale part is a module over the division algebra $\mathbf B\otimes\Q_3$ of dimension $4$, while the principal polarization, which exchanges the \'etale and multiplicative parts, bounds the height of the \'etale part by half the height $4$ of $\mathcal G_3$. If $r_3$ had a stable line with unramified quotient $W$ over some finite extension $F''$ of $F'$, the projection of $V_3(A_z)\otimes E_3\cong r_3^{\oplus2}$ onto one summand, followed by $r_3\to W$, would be nonzero on $V_3(A_z)=V_3(\mathcal G_3)$. The image of $T_3(\mathcal G_3)$ would then be a nonzero $\Z_3$-lattice on which $G_{F''}$ acts through its unramified quotient, that is, the Tate module of an \'etale $3$-divisible group $\mathcal H$ over the integers of $F''$. By Tate's theorem \cite[\S4, Theorem~4]{Tate} the equivariant map $T_3(\mathcal G_3)\to T_3(\mathcal H)$ comes from a nonzero morphism $\mathcal G_3\to\mathcal H$; it kills the connected part of $\mathcal G_3$, so it factors through the \'etale part, which is zero.

\emph{Normalizations.} We fix embeddings $\overline\Q\subset\mathbb C$ and $\overline\Q\subset\overline\Q_3$ and use the normalizations of \cite[(3.1.3), (3.1.14), (3.2.1) and (3.4.1)]{Kisin}. For a number field $L$, characters of $G_L$ and of $\mathbf A_L^\times/L^\times$ are matched by sending an arithmetic Frobenius $\mathrm{Frob}_w$ at a prime $w$ to a uniformizer $\varpi_w$. In this matching the $3$-adic character of an algebraic Hecke character $\psi$ of a CM field $M$, of infinity type a CM type $\Phi$, sends $\mathrm{Frob}_w$ to $\psi(w)$ for $w\nmid3$ prime to the conductor of $\psi$, where $\psi(\alpha\cO_M)=\prod_{\phi\in\Phi}\phi(\alpha)$ for $\alpha\equiv1$ modulo that conductor. For a cuspidal automorphic representation $\Pi$ of $\mathrm{GL}_2(\mathbf A_K)$ and a finite prime $v$ at which $\Pi$ is unramified, $T_v$ and $S_v$ are the eigenvalues on the spherical vector of $\Pi_v$ of the double cosets of $\operatorname{diag}(\varpi_v,1)$ and $\operatorname{diag}(\varpi_v,\varpi_v)$, and a $3$-adic representation of $G_K$ is attached to $\Pi$ if at almost every finite prime $v$ an arithmetic Frobenius has characteristic polynomial $X^2-T_vX+\Nm v\,S_v$. For a cuspidal Hilbert eigenform $f$ we write $\rho_f$ for the representation so attached; Gee's hypothesis~(2) in Step~5 is read with it. We write $\operatorname{Ind}(\varepsilon_1,\varepsilon_2)$ for unitary induction.

{\looseness=-1 \emph{Step 4 (residual modularity).} By \cref{lem:fiber}\labelcref{fib:c}, $\bar r_3|_{G_{M_z}}$ has cyclic projective image of order $4$, prime to $3$, so it is the sum of two distinct characters, which $G_K\setminus G_{M_z}$ exchanges; hence $\bar r_3\cong\operatorname{Ind}_{G_{M_z}}^{G_K}\bar\theta$ for a character $\bar\theta$ of $G_{M_z}$ with $\bar\theta\ne\bar\theta^c$, $c$ the nontrivial automorphism of $M_z/K$.

Choose a CM type $\Phi$ of the CM field $M_z$. On units of $K$ the infinity type $u\mapsto\prod_{\phi\in\Phi}\phi(u)$ equals $\Nm_{K/\Q}(u)\in\{\pm1\}$, and the units of $K$ and the roots of unity together have finite index in the units of $M_z$, so there is an algebraic Hecke character $\psi_0$ of $M_z$ of infinity type $\Phi$. Let $\theta$ be the $3$-adic character of $\psi_0$ times the Teichm\"uller lift of the finite-order character $\bar\theta\bar\psi_0^{-1}$, of order prime to $3$. Let $f$ be the automorphic induction from $M_z$ to $K$ of the unitary character $\theta_{\mathbf A}$ of $\mathbf A_{M_z}^\times/M_z^\times$ with $\theta_{\mathbf A}(\varpi_w)=\Nm w^{-1/2}\,\theta(\mathrm{Frob}_w)$ at almost all $w$. Then $\theta\ne\theta^c$, $f$ is cuspidal of parallel weight $2$ \cite[Chapter~3, \S6, Theorem~6.2]{ArthurClozel}, and $\bar\rho_f\cong\bar r_3$.

Indeed $\rho_f\cong\operatorname{Ind}_{G_{M_z}}^{G_K}\theta$, whose reduction is $\operatorname{Ind}\bar\theta\cong\bar r_3$, irreducible as $\bar\theta\ne\bar\theta^c$; by Chebotarev's theorem and the Brauer--Nesbitt theorem it is enough to compare characteristic polynomials of Frobenius at the primes $v\nmid3$ of $K$ at which $M_z/K$ and $\theta$ are unramified. At such a prime $v$, $f_v$ is $\operatorname{Ind}(\theta_{\mathbf A,w},\theta_{\mathbf A,w^c})$ if $v=ww^c$ splits in $M_z$, and $\operatorname{Ind}(\varepsilon,\varepsilon\eta_v)$, with \mbox{$\varepsilon(\varpi_v)^2=\theta_{\mathbf A}(\varpi_w)$} for $w=v\cO_{M_z}$ and $\eta_v$ unramified of order~$2$, if $v$ is inert \cite[Chapter~3, Definition~6.1]{ArthurClozel}, \cite[Theorem~4.6(iv) and Proposition~12.1]{JacquetLanglands}. On the spherical vector of $\operatorname{Ind}(\varepsilon_1,\varepsilon_2)$, summing over the $\Nm v+1$ right cosets in the double coset of $\operatorname{diag}(\varpi_v,1)$ gives $T_v=\Nm v^{1/2}(\varepsilon_1+\varepsilon_2)(\varpi_v)$, and $S_v=\varepsilon_1\varepsilon_2(\varpi_v)$. So $X^2-T_vX+\Nm v\,S_v$ is $(X-\theta(\mathrm{Frob}_w))(X-\theta(\mathrm{Frob}_{w^c}))$, respectively \mbox{$X^2-\theta(\mathrm{Frob}_v^2)$}, which is the characteristic polynomial of $\operatorname{Ind}\theta$ at an arithmetic Frobenius $\mathrm{Frob}_v$.\par}

\emph{Step 5 (modularity).} Gee's modularity lifting theorem for potentially Barsotti--Tate representations \cite{Gee}, which generalizes results of Kisin \cite{Kisin}, in the form of his erratum \cite[Theorem~1.1]{GeeErratum}, whose condition~(2) below asks for only one direction of the equivalence required in \cite[Theorem~3.1]{Gee}, says in the case $p=3$ that a continuous representation $r\colon G_K\to\mathrm{GL}_2(\mathcal O)$, with $\mathcal O$ the ring of integers of a finite extension of $\Q_3$, unramified outside finitely many primes and with determinant a finite-order character times the $3$-adic cyclotomic character, is modular if (1) $r$ is potentially Barsotti--Tate at each $v\mid3$; (2) there is a Hilbert modular form $f$ of parallel weight $2$ over $K$ with $\bar\rho_f\cong\bar r$ such that $\rho_f$ is potentially ordinary at each $v\mid3$ at which $r$ is; and (3) $\bar r|_{G_{K(\zeta_3)}}$ is absolutely irreducible. We apply it to $r_3$ on a stable lattice. It is unramified outside $T_0\cup Q$ (Step~1) with determinant $\chi_{\mathrm{cyc}}\chi^{-1}$; (1) holds by Step~3; (2) holds with the form of Step~4, the ordinarity condition being empty by Step~3; and (3) is \cref{lem:fiber}\labelcref{fib:d}. So there is a cuspidal automorphic representation $\Pi$ of $\mathrm{GL}_2(\mathbf A_K)$ of parallel weight $2$, with central character of finite order, to which $r_3$ is attached in the normalization fixed above.

\emph{Step 6 (the conductor).} We show that $\Nm_{K/\Q}(\mathfrak n(\Pi))$ is polynomially bounded. By Skinner's local--global compatibility, \cite[p.~242, (1)]{Skinner} at $v\nmid3$ and \cite[Theorem~1]{Skinner} at $v\mid3$ (in his notation $k_i=2$ and $w=0$), the conductor exponent of $\Pi$ at a finite prime $v$ is that of the Weil--Deligne representation of $r_3|_{G_{K_v}}$, defined through $D_{\mathrm{pst}}$ at $v\mid3$; $r_3$ is the dual of Skinner's $\rho_\Pi$, and duals have the same conductor. We bound the exponents.

At a dyadic $v$, let $F$ be the completion of $K_z$ at a place above $v$, with absolute ramification index $e_F$ and $e'=e_F/e_v$. By \cref{prop:cochain}, $\chi$ is trivial on $U_v^{(a)}$ for some $a\le C$. The conjugates of an element of $U_F^{(e'a)}$ are $1$ modulo $\mathfrak p_v^a$, so the norm maps $U_F^{(e'a)}$ into $U_v^{(a)}$ and $\chi|_{G_F}$ is trivial on $U_F^{(e'a)}$; as squaring maps $U_F^{(i)}$ onto $U_F^{(i+e_F)}$ for $i>e_F$ (\cref{lem:squaring}), the character $\vartheta|_{G_F}$, whose square is $\chi|_{G_F}$, is trivial on $U_F^{(e'a+2e_F+1)}$. On $G_F$ we have $R_3(g)=\vartheta(g)^{-1}g$, and $A_z$ has good reduction over $F$ (\cref{lem:goodred}), so inertia acts on $r_3|_{G_F}$ through two copies of $\vartheta^{-1}$, and the conductor exponent of $r_3|_{G_F}$ is at most $C$. So inertia acts on $r_3|_{G_{K_v}}$ through a finite quotient, as it does on $r_3|_{G_F}$, and the Weil--Deligne representation of $r_3|_{G_{K_v}}$ has trivial monodromy. As $[K_z:K]\le144$, $F$ runs through finitely many extensions of $K_v$, so the exponent of $r_3$ at $v$ is at most $C$ by \cref{lem:conductor}.

At an odd $v\in\Sigma$, let $F$ be the completion, at a place above $v$, of $K_z$ if $v\nmid3$ and of $K_z(A_z[5])$ if $v\mid3$. Then $A_z$ has good reduction over $F$ by \cref{lem:goodred}; on $G_F\subset G_{K_z}$ we have $R_3(g)=\vartheta(g)^{-1}g$, and $\vartheta|_{G_F}$ is a character, tame by \cref{prop:cochain}. So the wild inertia group of $F$ acts trivially on the Weil--Deligne representation of $r_3|_{G_F}$, and that of $K_v$ acts on the Weil--Deligne representation of $r_3|_{G_{K_v}}$ through the Galois group of the Galois closure of $F$ over $K_v$. As $[K_z:K]\le144$ and $[K_z(A_z[5]):K_z]\le\#\mathrm{GL}_4(\FF_5)$, $F$ runs through finitely many extensions of $K_v$, so the exponent is at most $C$.

At $v\in T_0\setminus\Sigma$, inertia of $K_z/K$ has order at most $2$ by \cref{prop:shimura}\labelcref{shim:ram}, so wild inertia at $v$ lies in $G_{K_z}$, on which $\vartheta$ is a tame character and $A_z$ has good reduction; so the exponent is at most $2$; the same bound holds at $\mathfrak Q\in Q\setminus T_0$, and elsewhere $r_3$ is unramified. Multiplying, the primes of $\Sigma$ contribute at most $C$, those of $T_0\setminus\Sigma$ at most $\mathfrak N^2$, and those of $Q$ at most $(C\mathfrak N^{c'd})^{2(d-1)}$.

\emph{Step 7 (a Shimura curve over $K$).} Suppose first $d\ge2$, and let $\tau_1,\dots,\tau_d$ be the real places of $K$. Let $\mathbf B_K$ be the quaternion algebra over $K$ ramified exactly at $\tau_2,\dots,\tau_d$ and, when $d$ is even, at $\mathfrak q$; the number of these places is even, so $\mathbf B_K$ exists \cite{Voight}, and it is the algebra of \cite[\S0.10]{Carayol} with $v=\mathfrak q$. We make the comparison for the contragredient $\Pi^\vee$. It is cuspidal of parallel weight $2$ with $w=0$ in Carayol's notation \cite[\S0.2]{Carayol}, and when $d$ is even $\Pi^\vee_{\mathfrak q}$ is supercuspidal (Step~2); so $\Pi^\vee$ satisfies the hypotheses of \cite[\S0.3]{Carayol}, of which only the existence of an essentially square-integrable local component, needed when $d$ is even, depends on the degree.

By the Jacquet--Langlands correspondence as used in \cite[\S0.10]{Carayol} (\cite[\S16]{JacquetLanglands}) there is an automorphic representation $\pi'$ of $(\mathbf B_K\otimes\mathbf A_K)^\times$ with $\pi'_{\tau_1}\cong D_{2,0}$, $\pi'_{\tau_i}\cong D'_{2,0}$ for $i\ge2$, and $\pi'_w\cong\Pi^\vee_w$ at every finite $w$ at which $\mathbf B_K$ splits. For a sufficiently small compact open subgroup $U$ with $(\pi'_f)^U\ne0$, Carayol's representation $\sigma_\lambda(\pi')$ \cite[\S\S2.2.3--2.2.4]{Carayol} is a two-dimensional constituent of $H^1_{\mathrm{et}}(M_U\otimes\overline K,E_\lambda)$, where $M_U$ is Carayol's Shimura curve over $K$, proper because $\mathbf B_K$ is a division algebra, and the coefficient sheaf is constant because the weights are $k_i=2$, $w=0$ \cite[\S2.1.1]{Carayol}.

At a finite $w\notin T_0\cup Q$ at which $\Pi$ is unramified write $\Pi_w=\operatorname{Ind}(\xi_1,\xi_2)$, $\alpha_w=\xi_1(\varpi_w)$ and $\beta_w=\xi_2(\varpi_w)$. As in Step~4, $T_w=\Nm w^{1/2}(\alpha_w+\beta_w)$ and $S_w=\alpha_w\beta_w$, so in the normalization fixed above $r_3$ has eigenvalues $\Nm w^{1/2}\alpha_w$ and $\Nm w^{1/2}\beta_w$ at an arithmetic Frobenius, and so does $r_3^\vee$ at a geometric Frobenius. On the other side \cite[\S0.5]{Carayol} gives, for $\pi_{\mathfrak p}=\operatorname{Ind}(\xi_1,\xi_2)$,
\[
\sigma(\pi_{\mathfrak p})=\xi_1^{-1}\cdot\omega_{\mathfrak p}^{-1/2}\oplus\xi_2^{-1}\cdot\omega_{\mathfrak p}^{-1/2},\qquad\omega_{\mathfrak p}=|\cdot|_{\mathfrak p},
\]
with geometric Frobenius corresponding to uniformizers \cite[\S0.4]{Carayol}. For $\Pi^\vee_w=\operatorname{Ind}(\xi_1^{-1},\xi_2^{-1})$ this is $\xi_1\omega_w^{-1/2}\oplus\xi_2\omega_w^{-1/2}$, with eigenvalues $\Nm w^{1/2}\alpha_w$ and $\Nm w^{1/2}\beta_w$ at a geometric Frobenius. By \cite[Th\'eor\`eme~(B$'$)]{Carayol} the restriction of $\sigma_\lambda(\pi')$ to a decomposition group at $w$ is $\mbox{$\sigma(\pi'_w)=\sigma(\Pi^\vee_w)$}$, so these are its eigenvalues at a geometric Frobenius. Both representations are semisimple, and $r_3$ is irreducible because $\bar r_3$ is; by Chebotarev's theorem and the Brauer--Nesbitt theorem, $\sigma_\lambda(\pi')\cong r_3^\vee$. Dualizing, with $V_\lambda(J_U)\cong H^1_{\mathrm{et}}(M_U\otimes\overline K,E_\lambda)^\vee$ for the Jacobian $J_U=\operatorname{Pic}^0_{M_U/K}$, the product of the Jacobians of the geometric components when $M_U$ is not geometrically connected \cite{MilneAV}, $r_3$ is isomorphic to a two-dimensional $G_K$-constituent of $V_3(J_U)\otimes E_3$.

If $d=1$, take for $M_U$ a modular curve and for $H^1$ the parabolic cohomology \cite[\S2.2.1]{Carayol}, which for the constant sheaf is $H^1$ of the smooth compactification $X_U$, and $J_U=\operatorname{Pic}^0(X_U)$; in Step~8(ii)--(iii), $M_U$, $M_{U_0}$, their geometric components and the $M_{U,i}$ then stand for $X_U$, $X_{U_0}$ and their components. The rest is unchanged.

\emph{Step 8 (heights).} We follow von K\"anel's strategy \cite[\S5.2]{vonKanel}, in the form Alp\"oge gives it over totally real fields of odd degree with Jacobians of Shimura curves \cite[Lemmas~3.2 and~4.1]{AlpogeMordell}. (i) By Step~1, $V_3(A_z)\otimes E_3\cong r_3^{\oplus2}$ on $G_{K'_z}$, and by Step~7 and Faltings's semisimplicity theorem for $V_3(J_U)$, $r_3$ is a direct summand of $V_3(J_U)\otimes E_3$. So there is a nonzero $G_{K'_z}$-equivariant map $V_3(A_z)\to V_3(J_U)$, and Faltings's theorem \cite{Faltings} gives $\operatorname{Hom}_{K'_z}(A_z,J_U)\ne0$. As $A_z$ is geometrically simple, the image $A'_z$ of a nonzero homomorphism is an abelian surface in $J_U\otimes K'_z$ isogenous to $A_z$ over $K'_z$.

(ii) Fix a neat compact open subgroup $U_0$ of $(\mathbf B_K\otimes\mathbf A_{K,f})^\times$ and a Belyi map on each geometric component of $M_{U_0}$; when $d=1$, take $U_0=\ker\bigl(\mathrm{GL}_2(\hat\Z)\to\mathrm{GL}_2(\Z/3\Z)\bigr)$ and on each component of $X_{U_0}$ the Belyi map $j/1728$, under which the cusps lie above $\infty$. Choose $U\subseteq U_0$ with $(\pi'_f)^U\ne0$: at a split finite $w$ the principal congruence subgroup of level $w^{a_w(\Pi)}$ fixes the newvector and has index at most $\Nm w^{4a_w(\Pi)}$; at $\mathfrak q$, when $d$ is even, $\pi'_{\mathfrak q}$ is trivial on $1+\mathfrak P_{\mathfrak q}^{a_{\mathfrak q}(\Pi)-1}$, where $\mathfrak P_{\mathfrak q}$ is the maximal ideal of the maximal order of $\mathbf B_K\otimes K_{\mathfrak q}$, as the Jacquet--Langlands transfer $\Pi^\vee_{\mathfrak q}$ of $\pi'_{\mathfrak q}$ has conductor exponent $a_{\mathfrak q}(\Pi)$ \cite[\S2.2]{Martin}, and $a_{\mathfrak q}(\Pi)$ is bounded (Step~6). So $d_U=[U_0:U]\le C\,\Nm_{K/\Q}(\mathfrak n(\Pi))^4$ is polynomially bounded.

(iii) The map $M_U\to M_{U_0}$ is finite \'etale on geometric components (for $d=1$, $X_U\to X_{U_0}$ is \'etale outside the cusps, which lie above $\{0,1,\infty\}$), and a geometric point of $M_{U_0}$, off the cusps when $d=1$, has at most $d_U$ preimages in $M_U$; so over each geometric component $Y$ of $M_{U_0}$ the degrees of the components of $M_U$ above $Y$ add up to at most $d_U$. Composed with the fixed Belyi map on $Y$, of degree $b_Y$, this gives each component $M_{U,i}$ above $Y$ a Belyi map of degree $d_i$, and $\sum_id_i\le d_U\sum_Yb_Y=Cd_U$. The genus $g_i$ of $M_{U,i}$ is at most $(d_i-1)/2$ by the Riemann--Hurwitz formula, and Javanpeykar's bound \cite[Theorem~1.1.1]{Javanpeykar}, $h_F(\operatorname{Pic}^0M_{U,i})\le13\cdot10^6g_id_i^5+g_i$ when $g_i\ge1$ (his height is $h_F-\frac{g_i}2\log\pi$), with additivity of the stable Faltings height $h_F$ on products, gives $h_F(J_U)\le13\cdot10^6\sum_id_i^6\le13\cdot10^6\bigl(\sum_id_i\bigr)^6\le Cd_U^6$, components of genus $0$ contributing nothing; and $g=\dim J_U=\sum_ig_i\le Cd_U$. So $h_F(J_U)$ and $g$ are polynomially bounded.

(iv) Over $K'_z$, with $[K'_z:\Q]\le C\mathfrak N$, Gaudron and R\'emond's bounds \cite[Corollary~1.5 and Theorem~1.4]{GaudronRemond} give $h_F(A'_z)\le h_F(J_U)+\frac12\log\kappa_{\rm GR}(J_U)$ and an isogeny between $A'_z$ and $A_z$ of degree at most $\kappa_{\rm GR}(A'_z)$, and an isogeny of degree $\delta$ changes $h_F$ by at most $\frac12\log\delta$ \cite[(3.1)]{vonKanel}. Their constant satisfies
\[
\log\kappa_{\rm GR}(J_U)\le C\,g^5\bigl(1+\log g+\log[K'_z:\Q]+\log\max(h_F(J_U),1)\bigr),
\]
so $\log\kappa_{\rm GR}(J_U)$ and $h_F(A'_z)$ are polynomially bounded; for the surface $A'_z$ the same formula gives $\log\kappa_{\rm GR}(A'_z)\le C(1+\log\mathfrak N)$, so $h_F(A_z)$ is polynomially bounded.

(v) As $\mathbf B$ is a division algebra, $\mathcal X$ is a projective curve, and as a fine moduli scheme (\cref{app:shimura}) it carries a universal surface. Let $Y_0$ be a geometric component of $\mathcal X$. After a finite extension of its function field, the surface over it acquires a trivialization of its $16$-torsion, a symmetric line bundle $L$ inducing $\lambda$ and a theta structure on $L^{\otimes16}$ \cite[\S2.3]{Pazuki}; let $Y$ be the normalization of $Y_0$ in that extension, a normal projective curve. These data extend over a dense open subset $Y^\circ$ of $Y$, on which the theta null point $\Theta(0)$ \cite[(3) and Definition~2.6]{Pazuki} gives a morphism $Y^\circ\to\PP^{255}$, as the theta coordinates do not vanish together at the origin, $L^{\otimes16}$ being globally generated. As $Y$ is a normal curve, it extends to a morphism $\theta\colon Y\to\PP^{255}$, which is not constant: $\Theta(0)$ determines the pair $(A,\lambda)$ up to finitely many isomorphism classes \cite[p.~29]{Pazuki}, $V_W$ is the coarse moduli space of these pairs \cite[Theorem~2.1]{BabaGranath}, and $j$, a coordinate on $V_W$, is not constant on $Y$. So $\theta^*\mathcal O(1)$ and $j^*\mathcal O(1)$ are ample on $Y$, and their heights bound each other linearly on $Y$, with $h(\theta(y))\le h_\Theta(A_y,L_y)$ for $y\in Y^\circ$ and Pazuki's theta height $h_\Theta$, which uses $\ell^2$ norms at the infinite places \cite[\S2.3.4]{Pazuki}. Pazuki's comparison \cite[Corollary~1.3(2)]{Pazuki}, for abelian surfaces, the theta structure on $L^{\otimes16}$ and the principal polarization defined by $L$, gives $h_\Theta(A_y,L_y)\le C(1+\max(0,h_F(A_z)))$ at the points $y\in Y^\circ$ above the point of $\mathcal X$ that gives $A_z$; so $h(j_z)\le C(1+\max(0,h_F(A_z)))$; and $z\mapsto j(x_q(z))$ has degree $6$, so $h(z)\le\frac16h(j_z)+C$. A point of $\mathcal X$ with no point of $Y^\circ$ above it lies below the finitely many points of $Y\setminus Y^\circ$, over the finitely many components, so these give finitely many $j_z$, hence finitely many $z$. Hence there are $H_1,\kappa>0$ with $h(z)\le H_1\mathfrak N^{\kappa}$ for every $z\in\mathcal D'$ with $j_z$ admissible.

\emph{Step 9 (complex multiplication).} Let the fiber above $j_z$ have complex multiplication. Since $j_z\in K$, the moduli point $P_z$ on the Shimura curve $V$ of $O$ over $\Q$ lies above a point of $V_W$ of degree at most $d$ over $\Q$, so $[\Q(P_z):\Q]\le4d$. The point $P_z$ is a CM point for an optimal embedding of an order $\mathcal R$ of an imaginary quadratic field $k$ into $O$; by Shimura's reciprocity law \cite[\S43.8.2]{Voight} it is defined over the ring class field $H_{\mathcal R}$ of $\mathcal R$, and $\Gal(H_{\mathcal R}/k)\cong\operatorname{Pic}(\mathcal R)$ acts on such points with orbits of size at least $\#\operatorname{Pic}(\mathcal R)/4$ \cite[(43.8.3)--(43.8.4) and Corollary~30.4.23]{Voight}, as the reduced norm maps $O^\times$ onto $\{\pm1\}$ and an embedding and its conjugate fix the same point. So $\#\operatorname{Pic}(\mathcal R)\le4[k(P_z):k]\le16d$. There are finitely many imaginary quadratic orders of class number at most $16d$ (\cite{Heilbronn}, with the class number formula for orders \cite[Theorem~7.24]{Cox}), finitely many CM points for each, and $z\mapsto j_z$ has degree $6$; so these $z$ are finitely many. Put $H=\max\bigl(\{H_1\}\cup\{h(z)\}\bigr)$, with $z$ running over these finitely many points, and $\kappa$ from Step~8. As $\mathfrak N\ge1$, $h(z)\le H\mathfrak N^\kappa$ for every $z\in\mathcal D'$.
\end{proof}

\needspace{4\baselineskip}
\subsection{Proof of \texorpdfstring{\cref{thm:TR}}{Theorem C}}\label{ssec:thmA}

\begin{lemma}\label{lem:tubepred}
Let $T$ be the set of $\xi\in K$ such that $\xi$ is a nonzero sum of four squares in $K$ and $1/\xi$ is integral at $\mathfrak q$ and at $\mathfrak q'$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\textup{(\alph*)}]
\item\label{pred:ex} $T$ is existential.
\item\label{pred:tube} For $\xi\in T$, $z=1+qq'/\xi$ lies in $\mathcal D'$.
\item\label{pred:rat} $T$ contains every rational number $\xi>0$ with $v_q(\xi)<0$ and $v_{q'}(\xi)<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We follow \cite[\S4]{Ryan}, with integrality at $\mathfrak q$ and $\mathfrak q'$ only. (a) The ring $\cO_{K,\mathfrak q}\cap\cO_{K,\mathfrak q'}$ is existential in $K$ by \cref{lem:exist}\labelcref{ex:semilocal}, and $T$ is the set of $\xi$ for which there are $y_1,\dots,y_4,u\in K$ with $\xi=\sum_iy_i^2$, $\xi u=1$ and $u\in\cO_{K,\mathfrak q}\cap\cO_{K,\mathfrak q'}$; so $T$ is existential by \cref{lem:exist}\labelcref{ex:one}. (b) A nonzero sum of squares in $K$ is totally positive, so $z-1=qq'/\xi$ is totally positive; by \cref{lem:contacts}\labelcref{cont:pos}, $g_q(z)$ is totally positive. As $\mathfrak q$ is unramified and $q'\ne q$, $v_{\mathfrak q}(z-1)=1-v_{\mathfrak q}(\xi)\ge1$, and $v_{\mathfrak q'}(z-1)=v_{\mathfrak q'}(q')-v_{\mathfrak q'}(\xi)\ge1$. (c) A positive rational number $a/b$ equals $ab/b^2$, and $ab$ is a sum of four squares by Lagrange's theorem; and $1/\xi$ has positive valuation at $\mathfrak q$ and at $\mathfrak q'$, as $v_q(\xi)<0$ and $v_{q'}(\xi)<0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:TR}]
Let $T$ be as in \cref{lem:tubepred}, and put
\[
\Theta=\{0\}\cup\{\theta_i:1\le i\le6\},\qquad\theta_i=\frac{qq'}{\gamma_i-1},
\]
seven distinct rational numbers. Let $S$ be the set of primes of $K$ at which $qq'$, some $\gamma_i-1$ or some difference of two elements of $\Theta$ has nonzero valuation, and apply \cref{thm:tube} with $\Sigma=S$. Let $\xi\in T$. Then $z=1+qq'/\xi\in\mathcal D'$, so $z\notin\mathcal C_q$ and $\xi\notin\Theta$, as $\xi=\theta_i$ would give $z=\gamma_i$. Let $\mathfrak P\notin S$ be a prime at which $z$ has positive odd contact with a point of $\mathcal C_q$. From
\[
\frac1z=\frac{\xi}{\xi+qq'},\qquad z-\gamma_i=\frac{(1-\gamma_i)(\xi-\theta_i)}{\xi},
\]
and since the elements of $\Theta$ are $\mathfrak P$-adic units or $0$ and pairwise incongruent modulo $\mathfrak P$, we get $v_{\mathfrak P}(\xi)\ge0$; if $v_{\mathfrak P}(\xi)>0$ the contact is with $\infty$ and has order $v_{\mathfrak P}(\xi-0)$, and if $v_{\mathfrak P}(\xi)=0$ it is with some $\gamma_i$ and has order $v_{\mathfrak P}(\xi-\theta_i)$. By \cref{lem:valG} this order is $v_{\mathfrak P}(G_\Theta(\xi))$, so $\mathfrak P$ is counted in $M_S(\xi)$, and $\mathfrak N_S(z)\le M_S(\xi)$. Since $h(\xi)=h(qq'/(z-1))\le h(z)+\log(2qq')$,
\[
h(\xi)\le H\,M_S(\xi)^\kappa+\log(2qq')\le\bigl(H+\log(2qq')\bigr)M_S(\xi)^\kappa .
\]
With \cref{lem:tubepred}\labelcref{pred:ex,pred:rat}, $T$ satisfies the hypotheses of \cref{thm:crit} with $c_0=0$ and $Q_0=qq'$, so $\Z$ is Diophantine in $K$, and Hilbert's tenth problem over $K$ has a negative answer, as in \cref{sec:intro}.
\end{proof}

\needspace{4\baselineskip}
\begin{remark}\label{rem:converse}
Let $K$ be any number field in which $\Z$ is Diophantine. Then $\Q$ is existential in $K$, and the set $T$ of \cref{lem:tubepred} for $\Q$, defined in $K$ through this copy of $\Q$, satisfies the hypothesis of \cref{thm:crit}, so that \cref{thm:crit} is an equivalence. Indeed, for $\xi\in\Q$ and a rational prime $p$ unramified in $K$, every prime $\mathfrak p$ of $K$ above $p$ has $v_{\mathfrak p}(G_\Theta(\xi))=v_p(G_\Theta(\xi))$, and the norms of these primes have product $p^{[K:\Q]}$; so once the primes ramified in $K$ are added to $S$ (\cref{lem:enlarge}\labelcref{enl:S}), the bound over $\Q$ in the proof of \cref{thm:TR} gives condition \labelcref{C:height} of \cref{thm:crit} over $K$ with $\kappa/[K:\Q]$ in place of $\kappa$, the height being absolute.
\end{remark}

\appendix
\section{The Shimura curve of discriminant six}\label{app:shimura}

This appendix proves \cref{prop:shimura,shim:rep}, in the notation of \cref{ssec:shimura}. Its sources are Boutot and Carayol's moduli problem \cite{BoutotCarayol} for the curve $\mathcal X$, Baba and Granath's description of the Shimura curve and its quotients \cite{BabaGranath} for \labelcref{shim:curve}, Molina's description of the Galois action on isogeny classes of these surfaces \cite{Molina} for \labelcref{shim:group} and the last assertion of \cref{shim:rep}, the specialization inertia theorem \cite{Beckmann,KLN} for \labelcref{shim:ram} and \labelcref{shim:inertia}, and Ribet's construction \cite{RibetAV} as the model for \cref{shim:rep}. Let $\mathrm{Nrd}$ and $\mathrm{Trd}$ be the reduced norm and trace of $\mathbf B$, so that $\mathrm{Nrd}(a_0+a_1\mathbf i+a_2\mathbf j+a_3\mathbf i\mathbf j)=a_0^2-2a_1^2+3a_2^2-6a_3^2$, let $\Gamma_3=\ker\bigl(\hat O^\times\to(O/3O)^\times\bigr)$, so that $\mathcal G=\mathcal N/\mathbf A_f^\times\Gamma_3$, and let $O_p=O\otimes\Z_p$. For $p\in\{2,3\}$, $D_p=\mathbf B\otimes\Q_p$ is a division algebra, $O_p$ is its unique maximal order, which $D_p^\times$ normalizes, and the maximal ideal $\mathfrak P_p$ of $O_p$ has $\mathfrak P_p^2=pO_p$. The elements $\mathbf u$ and $\mathbf j$ of $O$ have reduced norms $2$ and $3$; so $\mathbf u$ is a unit of $O_p$ for $p\ne2$ and generates $\mathfrak P_2$, and $\mathbf j$ is a unit of $O_p$ for $p\ne3$ and generates $\mathfrak P_3$.

\subsection*{The curve and the group}
Over a base on which $6$ is invertible, an abelian surface $A$ with an action $\iota$ of $O$ has exactly one principal polarization whose Rosati involution induces $b\mapsto b'=\mu^{-1}\bar b\mu$ on $O$ \cite[\S1]{Buzzard}. So $\lambda$ is determined by $(A,\iota)$.

As $\Gamma_3$ is the group $U(3)$ of \cite[III, \S1.2]{BoutotCarayol}, the triples $(A,\iota,\alpha)$, with $\alpha$ an $O$-linear isomorphism $O/3O\to A[3]$, have a fine moduli scheme $\mathcal X$ over $\Q$ \cite[III, Th\'eor\`eme~1.1 and \S\S1.3--1.4]{BoutotCarayol}, and so $\mathcal X$ represents the quadruples $(A,\iota,\lambda,\alpha)$. The surface of a point of $\mathcal X$ is defined over the residue field of that point, and the points of $\mathcal X$ are those of Molina's curve of level $\Gamma_3$, which classifies the triples $(A,\iota,\alpha)$ \cite[\S3]{Molina}.

At a prime $p\nmid6$ the normalizer of $O_p\cong\mathrm M_2(\Z_p)$ is $\Q_p^\times O_p^\times$. Hence
\[
\mathcal N=\mathbf A_f^\times\hat O^\times\{1,\mathbf u,\mathbf j,\mathbf u\mathbf j\},\qquad\mathcal G\cong D_2^\times/\Q_2^\times O_2^\times\times D_3^\times/\Q_3^\times(1+3O_3).
\]
The first factor has order $2$ and is generated by $\mathbf u$. In the second, $O_3^\times/(1+3O_3)=(O/3O)^\times$ has order $81-9=72$, as the nonunits of $O/3O$ form $\mathfrak P_3/3O_3$; the image of $\Z_3^\times$ in it is $\{\pm1\}$, and $\mathbf j^2=-3$ is a scalar; so the second factor has order $72$, and $\#\mathcal G=144$. The image $U$ of $1+\mathfrak P_3$ is normal, as $\mathfrak P_3$ is a two-sided ideal, and as a scalar in $1+\mathfrak P_3$ lies in $1+3\Z_3$, $U\cong(1+\mathfrak P_3)/(1+\mathfrak P_3^2)\cong\mathfrak P_3/\mathfrak P_3^2\cong\FF_9$; and as $1+3O_3\subseteq1+\mathfrak P_3$ and $\mathfrak P_3=\mathbf jO_3$, the component at $3$ of every element of $\mathcal N$ whose class lies in $U$ is a scalar times an element of $1+\mathbf jO_3$. Modulo $U$ and the scalars, the units of $O_3$ give $\FF_9^\times/\FF_3^\times$, which is cyclic of order $4$, and $\mathbf j$ has order $2$ and acts on $O_3/\mathfrak P_3=\FF_9$ by $a\mapsto a^3$, which inverts $\FF_9^\times/\FF_3^\times$. So $\mathcal G/U\cong D_8\times\Z/2\Z$, and the rotations are the classes of the elements of even $3$-adic valuation. As $\mathrm{Trd}\,\mathbf u=\mathrm{Nrd}\,\mathbf u=2$, $\mathbf u$ is a $3$-adic unit whose residue in $\FF_9=\FF_3(s)$, $s^2=-1$, is a root $1\pm s$ of $X^2+X+2$; since $(1\pm s)^2=\pm2s\notin\FF_3$, the image of $\mathbf u$ in $D_8$ is a rotation of order $4$. This proves the first assertion of \labelcref{shim:group}.

\subsection*{The quotients of the Shimura curve}
Baba and Granath work with the same $\mathbf B$, $O$ and $\mu$ \cite[\S3]{BabaGranath}. Let $V$ be the Shimura curve of $O$, with complex points $O^1\backslash\mathfrak H$ for the group $O^1$ of units of reduced norm one, and $w_2$, $w_3$, $w_6$ its Atkin--Lehner involutions, induced by elements of $O$ of reduced norm $2$, $3$, $6$ that normalize $O$. By \cite[Theorem~2.1]{BabaGranath}, $V_W$ is the coarse moduli space of principally polarized abelian surfaces $(A,\lambda)$ that admit an embedding $\iota$ as above. The curve $V$ has genus $0$ and two elliptic points of order $2$ and two of order $3$, which are the fixed points of $w_2$ and of $w_3$ \cite[p.~739]{BabaGranath}. A fixed point of $w_6$ is therefore not elliptic, as it would be fixed by all of $W$ and be elliptic of orders $2$ and $3$. The curve $V_W$ is $\PP^1_\Q$, and the images $z_2$, $z_3$, $z_6$ of the fixed points of $w_2$, $w_3$, $w_6$ are rational \cite[Lemma~3.1]{BabaGranath}. Let $j$ be the coordinate on $V_W$ with $j(z_2)=0$, $j(z_3)=\infty$ and $j(z_6)=-16/27$, the normalization in the proof of \cite[Proposition~3.9]{BabaGranath}. The points above them have stabilizers of order $2$ in $W$, so $z_2$, $z_3$, $z_6$ have orders $2\cdot2$, $3\cdot2$ and $1\cdot2$, as in \cite[table on p.~740]{BabaGranath}. The elliptic points of order $2$ are the fixed points of the $b\in O^1$ with $b^2=-1$, so the points above $j=0$ have complex multiplication by $\Z[\sqrt{-1}]$. The double cover $V/\langle w_2\rangle\to V_W$ is the quotient by the image of $w_3$, so it is branched exactly at the images of the fixed points of $w_3$ and of $w_6$, that is, at $j=\infty$ and $j=-16/27$, and $V/\langle w_2\rangle$ has function field $\Q(j)\bigl(\sqrt{c(27j+16)}\bigr)$ for some $c\in\Q^\times$. Above $j=0$ it has two points, the images of the two fixed points of $w_2$, with residue field $\Q(\sqrt c)$. A fixed point of $w_2$ is a CM point for $\Z[\sqrt{-1}]$, whose ring class field is $\Q(\sqrt{-1})$, so it is defined over $\Q(\sqrt{-1})$ \cite[\S43.8.2]{Voight}; it is not defined over $\Q$, as $V(\mathbb R)=\emptyset$ \cite[Proposition~43.7.2]{Voight}, and so neither is its image in $V/\langle w_2\rangle$, as it is the only point of $V$ above that image. Hence $\Q(\sqrt c)=\Q(\sqrt{-1})$, and $V/\langle w_2\rangle$ has function field $\Q(j)\bigl(\sqrt{-(27j+16)}\bigr)$, as in \cite[Theorem~3.10 and Corollary~3.11]{BabaGranath}.

\subsection*{The fiber above a point}
Let $j_0$ be as in \labelcref{shim:group}. As $j_0$ is not a branch value, four points of $V$ lie above it. Above each lie at most $36$ points of $\mathcal X$: the $O$-linear $\alpha$ form a torsor under $(O/3O)^\times$, of order $72$, and the only automorphisms of $(A,\iota,\lambda)$ are $\pm1$. So the fiber has at most $144$ points.

Fix a point $x=(A,\iota,\lambda,\alpha)$ of the fiber. For $\sigma\in G_K$, $\sigma(x)$ lies above $j_0$, so $(A^\sigma,\lambda^\sigma)\cong(A,\lambda)$. An isomorphism $\varphi\colon A^\sigma\to A$ carries $\iota^\sigma$ to an embedding of $O$ in $\operatorname{End}(A)=\iota(O)$, which by the Skolem--Noether theorem is $\iota\circ\operatorname{Ad}(n)$ for some $n\in \mathbf B^\times$ normalizing $O$, and for an integer $k$ with $kn\in O$, $\iota(k\bar n)\circ\varphi$ is an isogeny $A^\sigma\to A$ that commutes with the actions of $O$. So $(A,\iota)$ is an abelian $K$-surface with quaternionic multiplication in Molina's sense. In Molina's description of $\mathcal X(\mathbb C)$ by double cosets \cite[\S3]{Molina}, $x=[h_\infty,h]$ with $h\in(\mathbf B\otimes\mathbf A_f)^\times$, and the frame $\phi_x\colon A_{\mathrm{tors}}\to\mathbf B/O$, $b\mapsto bh^{-1}$, of that description induces on $A[3]$ the level structure $\alpha^{-1}\colon A[3]\to O/3O$ \cite[Remark~3.2]{Molina}. By \cite[Proposition~3.3 and Remark~3.4]{Molina}, $g\mapsto x_g=[h_\infty,gh]$ maps $\Gamma_3\backslash(\mathbf B\otimes\mathbf A_f)^\times/\Q^\times$ bijectively onto the set of points of $\mathcal X$ whose surface is isogenous to $A$ compatibly with $O$, and $x_1=x$. The surface of $[h_\infty,1]$ is an abelian $K$-surface with quaternionic multiplication \cite[Lemma~4.1]{Molina}; applying \cite[Theorem~4.2]{Molina} to it and conjugating by $h$ by means of \cite[(4.1)]{Molina}, Molina's map $\rho\colon G_K\to(\mathbf B\otimes\mathbf A_f)^\times/\Q^\times$ for $(A,\iota)$ and $\phi_x$ \cite[\S2]{Molina} satisfies $\sigma(x_g)=x_{g\rho(\sigma)}$. For $n\in\mathcal N$, which normalizes $\Gamma_3$, put $n\cdot x_g=x_{ng}$; as $\mathbf A_f^\times\subseteq\Q^\times_{>0}\hat\Z^\times$ and $\hat\Z^\times\subseteq\pm\Gamma_3$, this is an action of $\mathcal G$. Write $n\in\mathbf A_f^\times\hat O^\times n_0$ with $n_0\in\{1,\mathbf u,\mathbf j,\mathbf u\mathbf j\}$: a factor in $\hat O^\times$ changes only the level structure, and $n_0$ acts on $V$ by the Atkin--Lehner involution $w_{\mathrm{Nrd}(n_0)}$. So the $144$ points $n\cdot x$, $n\in\mathcal G$, lie above $j_0$, and they are distinct by \cite[Proposition~3.3]{Molina}, as $\operatorname{End}^0(A,\iota)=\Q$. Hence the fiber is $\{n\cdot x:n\in\mathcal G\}$, a $\mathcal G$-torsor. As $\sigma(x)$ is in the fiber, $\rho(\sigma)\in\mathcal N/\Q^\times$; let $c_\sigma$ be its class in $\mathcal G$. Then
\[
\sigma(n\cdot x)=nc_\sigma\cdot x\qquad(n\in\mathcal G,\ \sigma\in G_K),
\]
so the action of $G_K$ commutes with that of $\mathcal G$, and $c_{\sigma\tau}=c_\tau c_\sigma$: $\sigma\mapsto c_\sigma$ is a homomorphism to the opposite group of $\mathcal G$. An element $\sigma$ fixes the fiber exactly when $c_\sigma=1$, that is, when $\sigma$ fixes $K_{j_0}$. Let $\mathcal G_0\subset\mathcal G$ be the subgroup of index $2$ of classes of even $3$-adic valuation, the image of $\mathbf A_f^\times\hat O^\times\{1,\mathbf u\}$. The map from $\mathcal X$ to $V/\langle w_2\rangle$ sends $n\cdot x$ and $n'\cdot x$ to the same point exactly when $n\mathcal G_0=n'\mathcal G_0$, and the two points of $V/\langle w_2\rangle$ above $j_0$ have residue field $K\bigl(\sqrt{-(27j_0+16)}\bigr)$ by \labelcref{shim:curve}. So $\sigma$ fixes the image of $x$, and this field, exactly when $c_\sigma\in\mathcal G_0$. This proves \labelcref{shim:group}, with the homomorphism $\sigma\mapsto c_\sigma$ into the opposite group of $\mathcal G$, normalized by the point $x$.

\subsection*{Inertia}
In Molina's description of $\mathcal X(\mathbb C)$ \cite[\S3]{Molina}, $\mathcal G$ acts by holomorphic automorphisms over $V_W(\mathbb C)$. An element $b\ne1$ of $O^1$ of finite order has $\mathrm{Nrd}(b-1)=2-\mathrm{Trd}\,b\in\{1,2,3,4\}$, which is not divisible by $9$, so $b\not\equiv1\pmod{3O}$. Hence each component of $\mathcal X\otimes\mathbb C$ is the quotient of $\mathfrak H$ by a group that acts freely, and its ramification index over $V_W$ at a point above $0$, $\infty$, $-16/27$ is the order $e_b=4$, $6$, $2$ of that point in \labelcref{shim:curve}. By the Riemann--Hurwitz formula a component of degree $\delta$ over $V_W$ has genus $1+\delta/24$, which is an integer and so at least $2$; hence the automorphisms of $\mathcal X\otimes\mathbb C$ are defined over $\overline\Q$. Each $n\in\mathcal G$ is defined over $\Q$. Indeed, if $\sigma\in G_\Q$ and $y=n'\cdot x$ lies above an admissible $j_0\in\Q$, then \labelcref{shim:group} over $\Q$ gives $\sigma(n\cdot y)=nn'c_\sigma\cdot x=n\cdot\sigma(y)$, and such $y$ are Zariski dense, as only finitely many rational points of $V_W$ have complex multiplication. The stabilizer of a geometric component acts simply transitively on its generic fiber over $V_W$, and that of a point $y$ is the inertia group at $y$. As $\mathcal G$ acts transitively on each fiber, it suffices above $j=0$ to take the point $y$ given by the fixed point of $\mathbf i+\mathbf j$ in $\mathfrak H$, which lies above $j=0$ by \labelcref{shim:curve}, and the trivial level structure. By \cite[Proposition~3.3]{Molina} its stabilizer is the image of $\mathcal N\cap L^\times$, where $L=\Q(\mathbf i+\mathbf j)=\operatorname{End}^0(A_y,\iota_y)$, a copy of $\Q(\sqrt{-1})$. An element $c\in L^\times$ lies in $\mathcal N$ exactly when, at each prime $p\nmid6$, it is a power of $p$ times a unit of $\Z[\mathbf i+\mathbf j]\otimes\Z_p$. As $2$ ramifies in $L$ and $3$ is inert, $\mathcal N\cap L^\times$ is generated modulo $\Q^\times$ by $\mathbf u=1+(\mathbf i+\mathbf j)$, whose square is $2(\mathbf i+\mathbf j)$. Hence the inertia groups above $j=0$ are the conjugates of $\langle[\mathbf u]\rangle$, of order $4$.

We use the specialization inertia theorem of Beckmann, in the form stated by König, Legrand and Neftin, which allows a finite exceptional set and makes no assumption on the center of the Galois group.

\needspace{4\baselineskip}
\begin{theorem}[{\cite[Theorem~1.2 and Proposition~4.2]{Beckmann}, \cite[\S3]{KLN}}]\label{thm:specinertia}
Let $k$ be a number field and $E/k(t)$ a finite Galois extension with group $G$ and $E\cap\overline k=k$, with branch points $t_1,\dots,t_r$ and inertia groups $I_{t_i}\subseteq G$. There is a finite set of primes of $k$ such that for every other prime $\mathfrak p$ and every $t_0\in\PP^1(k)\setminus\{t_1,\dots,t_r\}$: if $\mathfrak p$ ramifies in the specialization $E_{t_0}$, then $t_0$ meets some $t_i$ modulo $\mathfrak p$; and if $t_0$ meets $t_i$ modulo $\mathfrak p$ with multiplicity $m$, then the inertia group of $E_{t_0}$ at $\mathfrak p$ is conjugate in $G$ to $I_{t_i}^m$.
\end{theorem}

When the $t_i$ are rational, the finite nonzero ones are $\mathfrak p$-units and they are distinct modulo $\mathfrak p$, $t_0$ meets at most one of them (\cref{lem:valG}): a finite $t_i$ with multiplicity $v_{\mathfrak p}(t_0-t_i)$ if this is positive, and $\infty$ with multiplicity $v_{\mathfrak p}(1/t_0)$ if this is positive.

Let $Y$ be a geometric component of $\mathcal X$, $k'$ its field of definition over $K$, and $E=k'(Y)$, a regular extension of $k'$. As $\mathcal G$ acts over $\Q$, the stabilizer $G$ of $Y$ acts on $Y$ over $k'$, so $E/k'(j)$ is Galois with group $G$, and we apply \cref{thm:specinertia} to it. Its specializations at $j_0$ are the residue fields of the points of $Y$ above $j_0$. For $j_0$ as in \labelcref{shim:group}, let $x\in Y(\overline K)$ lie above $j_0$, normalize $g\mapsto c_g$ by $x$, and embed the residue field $k'(x)$ in $\overline K$ by $x$. As $G$ acts simply transitively on the points of $Y(\overline K)$ above $j_0$, for $\sigma\in G_{k'}$ the element $c_\sigma$ is the element of $G$ with $c_\sigma\cdot x=\sigma(x)$; so $\sigma\mapsto c_\sigma$ maps $G_{k'}$ onto the decomposition group of $x$ in $G$, with kernel $G_{k'(x)}$, and identifies $\Gal(k'(x)/k')$ with it up to $g\mapsto g^{-1}$, which preserves every subgroup. Let $\mathfrak P$ be a prime of $K$ unramified in $k'$; an inertia group at $\mathfrak P$ in $G_K$ lies in $G_{k'}$, and its image under $g\mapsto c_g$ is an inertia group of the specialization. Part \labelcref{shim:inertia} follows with $t_0=j_0$, which meets $0$ with multiplicity $v_{\mathfrak P}(j_0)=1$ and no other branch value when $\mathfrak P\nmid6$, so that this image is a conjugate of $\langle[\mathbf u]\rangle$; $S_K$ consists of $2$, $3$ and the primes below the exceptional primes of the theorem and the primes ramified in $k'/K$, for the finitely many $Y$.

For \labelcref{shim:ram} let $\mathcal Y_q$ be the normalization of the fiber product of $\mathcal X$ and the $z$-line over $V_W$, the latter mapping by $z\mapsto j(x_q(z))$. For $z\in K\setminus\mathcal C_q$ with $j(x_q(z))\notin\{0,\infty,-16/27\}$, the fiber of $\mathcal X$ above $j(x_q(z))$ is that of $\mathcal Y_q$ above $z$. From $j(x)=16x^2/(x-4)^3$ and $j(x)+16/27=16(x-1)(x+8)^2/(27(x-4)^3)$, and as $x_q$ has a double pole at $0$, simple zeros at $\gamma_2$ and $\infty$, and takes the values $1$ at $\gamma_3,\gamma_4$ and $4$ at $\gamma_5,\gamma_6$ simply, the points of the $z$-line above a branch value $b$, and their local degrees, are those of the table in \cref{ssec:shimura}. By Abhyankar's lemma the inertia group of $\mathcal Y_q$ at a point of local degree $e$ above $b$ is the group of $e$-th powers of an inertia group above $b$, of order $e_b/\gcd(e_b,e)$. So the branch points of $\mathcal Y_q\to\PP^1$ are the seven points of $\mathcal C_q$, and each has inertia groups of order $2$. The group $\mathcal G$ acts on $\mathcal Y_q$ over $\Q$, and we apply \cref{thm:specinertia}, as above, to each geometric component of $\mathcal Y_q$ over its field of definition over $K$. Let $\Sigma_q$ consist of the primes below the exceptional primes of the theorem, the primes ramified in these fields, and the primes at which a nonzero $\gamma_i$ is not a unit or two of the $\gamma_i$ are congruent. For $\mathfrak P\notin\Sigma_q$, $z$ meets a point of $\mathcal C_q$ modulo $\mathfrak P$ exactly when it has positive contact with it, with multiplicity the order of contact $m$, and the inertia group is conjugate to the $m$-th powers of a group of order $2$. This proves \labelcref{shim:ram}.

\subsection*{The representation}
We follow Ribet's construction \cite[\S6]{RibetAV} for elliptic curves over $\overline\Q$ without complex multiplication that are isogenous to all their conjugates; Pyle \cite[Proposition~4.5]{Pyle} carries it out over $\Q$ for abelian varieties over $\overline\Q$ that admit, from each conjugate, an isogeny compatible with all their endomorphisms, and whose endomorphism algebra is a central division algebra of Schur index at most $2$ over a totally real field. Let $x=(A_z,\iota,\lambda,\alpha)$ be the point of the fiber, defined over $K_z$, and $g\mapsto c_g$ the homomorphism of \labelcref{shim:group} normalized by $x$. For $g\in G_K$ the proof of \labelcref{shim:group} gives an isogeny $\varphi_g\colon{}^gA_z\to A_z$ with $\varphi_g\circ{}^g\iota(b)=\iota(b)\circ\varphi_g$; as ${}^gA_z$ and ${}^g\iota$ depend only on the image of $g$ in $\Gal(K_z/K)$, so can $\varphi_g$, and we take $\varphi_1=\mathrm{id}$.

Every conjugate ${}^gx$ is a $K_z$-point of the fiber, so ${}^gA_z[3]\cong O/3O$ is constant over $K_z$. For conjugates $A_1,A_2$ of $A_z$, $G_{K_z}$ acts on the lattice $H=\operatorname{Hom}_{\overline K}(A_1,A_2)$ through a finite quotient, and trivially on $H/3H$, which embeds in $\operatorname{Hom}(A_1[3],A_2[3])$. An element of finite order of $\ker(\mathrm{GL}_r(\Z)\to\mathrm{GL}_r(\Z/3\Z))$ is $1$, so $G_{K_z}$ fixes $H$, which is the first assertion of \cref{shim:rep}.

Both $\varphi_g\circ{}^g\varphi_h$ and $\varphi_{gh}$ commute with $O$, so $\varphi_g\circ{}^g\varphi_h=c(g,h)\varphi_{gh}$ with $c(g,h)$ in the centralizer $\Q$ of $\iota(\mathbf B)$ in $\operatorname{End}^0(A_z\otimes\overline K)=\mathbf B$. As multiplication by $c\in\Q^\times$ has degree $c^4$ on a surface, $c(g,h)^4=\deg\varphi_g\deg\varphi_h/\deg\varphi_{gh}$, so $\psi_g\circ{}^g\psi_h=\varsigma(g,h)\psi_{gh}$ with $\varsigma=c/|c|$; by associativity and as $\varphi_1=\mathrm{id}$, $\varsigma$ is a normalized $2$-cocycle, inflated from $\Gal(K_z/K)$. If $\delta\vartheta=\varsigma$, then, as the Galois maps $g\colon V_\ell(A_z)\to V_\ell({}^gA_z)$ satisfy $g\circ f={}^gf\circ g$ for morphisms $f$ over $\overline K$, $R_\ell(g)R_\ell(h)=\vartheta(g)^{-1}\vartheta(h)^{-1}\psi_g\circ{}^g\psi_h\circ gh=R_\ell(gh)$, and $R_\ell$ commutes with $\iota(\mathbf B)$. On $G_{K'_z}$, $\psi_g=\mathrm{id}$ and $\vartheta(g)=1$, so $R_\ell$ is the Galois action there, and it is continuous.

The module $V_\ell(A_z)$ is free of rank one over $\mathbf B\otimes\Q_\ell$. With $\mathbf B\otimes E_\ell\cong\mathrm M_2(E_\ell)$, $V_\ell(A_z)\otimes E_\ell$ is $\mathrm{St}\otimes W$ with $\mathrm{St}=E_\ell^2$ and $W$ of dimension two, and $R_\ell$, commuting with $\mathrm M_2(E_\ell)\otimes1$, is $1\otimes r_\ell$; so $R_\ell\cong r_\ell^{\oplus2}$. For the determinant, $({}^g\lambda)^{-1}\varphi_g^\vee\lambda\varphi_g$ commutes with ${}^g\iota(\mathbf B)$, because both Rosati involutions induce $b\mapsto b'$ on $O$; so it is a positive rational number, $\varphi_g^*\lambda=t_g\,{}^g\lambda$ with $t_g^4=(\deg\varphi_g)^2$, and $\psi_g^*\lambda={}^g\lambda$. As $e_{{}^g\lambda}(gP,gQ)=\chi_{\mathrm{cyc}}(g)e_\lambda(P,Q)$ for the Weil pairings,
\[
e_\lambda(R_\ell(g)P,R_\ell(g)Q)=\vartheta(g)^{-2}e_{{}^g\lambda}(gP,gQ)=(\chi_{\mathrm{cyc}}\chi^{-1})(g)\,e_\lambda(P,Q).
\]
As $\bar\mu=-\mu$, the involution $b\mapsto b'$ of $\mathrm M_2(E_\ell)$ is orthogonal, so a bilinear form on $\mathrm{St}\otimes W$ for which $b$ and $b'$ are adjoint is $\beta_{\mathrm{St}}\otimes\beta_W$ with $\beta_{\mathrm{St}}$ symmetric; as $e_\lambda$ is alternating and nondegenerate, $\beta_W$ is alternating and nonzero, and $r_\ell(g)$ multiplies it by $\det r_\ell(g)$. So $\det r_\ell=\chi_{\mathrm{cyc}}\chi^{-1}$.

Finally let $\rho$ be Molina's map for $(A_z,\iota)$ and the frame $\phi_x$ of the proof of \labelcref{shim:group}, which induces $\alpha^{-1}$ on $A_z[3]$; by that proof it takes values in $\mathcal N/\Q^\times$ and lifts $g\mapsto c_g$. In the absence of complex multiplication, Molina's $\rho$ is a homomorphism into $(\mathbf B^{\mathrm{op}}\otimes\mathbf A_f)^\times/\Q^\times$, the units of the opposite algebra at the finite adeles modulo rational scalars \cite[\S2]{Molina}. With ordinary quaternion multiplication and the left Galois action, $\rho(gh)=\rho(h)\rho(g)$, as $\varphi_g\circ{}^g\varphi_h=c(g,h)\varphi_{gh}$, and $\varphi_g\circ g$ acts on $(A_z)_{\mathrm{tors}}$, through the frame, as right multiplication by a representative of $\rho(g)$, so $R_3(g)$ acts on $V_3(A_z)\otimes E_3=\mathbf B\otimes E_3$ as a scalar times right multiplication by $\rho(g)_3$. On $W$, the row space of $\mathrm M_2(E_3)$, right multiplication by $b$ has matrix the transpose of $b$, which is $w\bar bw^{-1}$ for $w=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$, and $\bar b=\mathrm{Nrd}(b)b^{-1}$. So after conjugating the isomorphism $\mathbf B\otimes E_3\cong\mathrm M_2(E_3)$ by $w$, the image of $r_3(g)$ in $\mathrm{PGL}_2(E_3)$ is that of $\rho(g)_3^{-1}$. This proves \cref{shim:rep}.

\section{Splitting a \texorpdfstring{$2$}{2}-cocycle with controlled ramification}\label{app:cochain}

This appendix proves \cref{prop:cochain}. \Cref{lem:localsq,lem:globalsq,lem:factor,lem:inertia,lem:fourth} are those of \cite[Appendix~A]{JaswalTR}, and the proof below follows the one there except at the dyadic primes and in the number of auxiliary primes. We keep the notation of \cref{ssec:cochain}. As coefficients of cochains and of cohomology, groups of roots of unity carry the trivial action of Galois groups, so that $H^1(G,\mu_\infty)=\operatorname{Hom}(G,\mu_\infty)$, and $\mu_2=\{\pm1\}$; roots of unity in fields, as in \cref{lem:fourth} and in the Kummer theory of Step~2 below, carry their natural action. The proof prescribes local characters at the odd primes of $T_-$, at the real places and at the dyadic primes, and makes the character they define on the global units trivial with characters at $d-1$ auxiliary primes. Next it takes a square root with the given coboundary, and finally removes the ramification that the square root acquires outside $T_0$ and the auxiliary primes.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:localsq}
Let $F_v$ be a finite extension of $\Q_p$, or $F_v=\R$, and let $\lambda$ be a character of $F_v^\times$. Then $\lambda$ is the square of a character if and only if $\lambda(-1)=1$. Equivalently, the image of $\lambda$ under the boundary map $\operatorname{Hom}(G_{F_v},\mu_\infty)\to H^2(G_{F_v},\mu_2)=\operatorname{Br}(F_v)[2]$ of the sequence $1\to\mu_2\to\mu_\infty\xrightarrow{2}\mu_\infty\to1$ has invariant $\frac12$ if $\lambda(-1)=-1$ and is zero otherwise.
\end{lemma}

\begin{proof}
If $\lambda=\psi^2$, then $\lambda(-1)=\psi(1)=1$. Conversely, $F_v^\times$ is the product of the group $\mu(F_v)$ of roots of unity in $F_v$, cyclic of even order, and a group whose finite-order characters form a divisible group ($\R_{>0}$, or $\Z\times\Z_p^{[F_v:\Q_p]}$), and a character of $\mu(F_v)$ is a square exactly when it is trivial on its element $-1$ of order $2$. The kernel of the boundary map consists of the squares, and $\operatorname{Br}(F_v)[2]$ has order $2$.
\end{proof}

\begin{lemma}\label{lem:globalsq}
Let $\varsigma$ be a normalized $2$-cocycle on $G_K$ with values in $\mu_2$, put $s_v=(-1)^{2\operatorname{inv}_v[\varsigma]}$ for every place $v$, and let $\lambda$ be a character of $G_K$ of order $m$ with $\lambda_v(-1)=s_v$ at every place $v$. Then there is a continuous map $\vartheta\colon G_K\to\mu_{2m}$ with $\vartheta^2=\lambda$, $\delta\vartheta=\varsigma$ and $\vartheta(1)=1$.
\end{lemma}

\begin{proof}
By \cref{lem:localsq}, the boundary of $\lambda$ in $H^2(G_K,\mu_2)=\operatorname{Br}(K)[2]$ has the same invariant as $[\varsigma]$ at every place, so the two classes are equal, as $\operatorname{Br}(K)\to\bigoplus_v\operatorname{Br}(K_v)$ is injective \cite[(8.1.17)]{NSW}. Choose for each $c\in\mu_m$ a square root $r(c)\in\mu_{2m}$, with $r(1)=1$, and put $b=r\circ\lambda$. Then $b^2=\lambda$, and $\delta b$ takes values in $\mu_2$ and represents the boundary of $\lambda$, so $\delta b=\varsigma\cdot\delta c$ for a continuous $c\colon G_K\to\mu_2$. The map $\vartheta=bc^{-1}$ has $\vartheta^2=\lambda$ and $\delta\vartheta=\varsigma$, and $\vartheta(1)=\delta\vartheta(1,1)=\varsigma(1,1)=1$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:factor}
Let $\varsigma$ be normalized and inflated from $\Gal(K_0/K)$ for a finite Galois extension $K_0/K$, and let $\delta\vartheta=\varsigma$. Then $\vartheta(gh)=\vartheta(g)\vartheta(h)=\vartheta(hg)$ for $g\in G_K$ and $h\in G_{K_0}$. So $\vartheta|_{G_{K_0}}$ is a homomorphism, invariant under conjugation by $G_K$, and the fixed field of its kernel is Galois over $K$.
\end{lemma}

\begin{proof}
As $h$ has trivial image in $\Gal(K_0/K)$, $\varsigma(g,h)=\varsigma(g,1)=1$ and $\varsigma(h,g)=\varsigma(1,g)=1$, which are the two equalities. Applied to $gh=(ghg^{-1})g$ they give $\vartheta(ghg^{-1})=\vartheta(h)$.
\end{proof}

\begin{lemma}\label{lem:inertia}
In \cref{lem:factor}, let $v$ be a finite prime at which $K_0/K$ and $\lambda=\vartheta^2$ are unramified, and let $I_v\subset D_v$ be inertia and decomposition groups at $v$. Then $I_v\subset G_{K_0}$, and $\vartheta|_{I_v}$ is a homomorphism of order at most $2$ that is the restriction of a character of $D_v$. If $v$ is odd and $\vartheta|_{I_v}\ne1$, this character is the Legendre symbol on $\cO_v^\times$.
\end{lemma}

\begin{proof}
$I_v\subset G_{K_0}$ because $K_0$ is unramified at $v$, so by \cref{lem:factor} $\vartheta|_{I_v}$ is a homomorphism, and its square is $\lambda|_{I_v}=1$. The restriction of $\varsigma$ to $D_v$ is inflated from $D_v/I_v\cong\hat\Z$, and $H^2(\hat\Z,\mu_2)=0$, so $\varsigma|_{D_v}=\delta c_v$ for a normalized $c_v$ inflated from $D_v/I_v$. Then $\vartheta c_v^{-1}$ is a character of $D_v$ that agrees with $\vartheta$ on $I_v$. If $v$ is odd, $U_v^{(1)}$ is a pro-$p$ group with $p$ odd, so the only nontrivial quadratic character of $\cO_v^\times$ is the Legendre symbol.
\end{proof}

\begin{lemma}\label{lem:squaring}
Let $F$ be a finite extension of $\Q_2$, $e=v_F(2)$ and $i>e$. Then squaring maps $U_F^{(i)}$ onto $U_F^{(i+e)}$. In particular $(U_F^{(e+1)})^4=U_F^{(3e+1)}$.
\end{lemma}

\begin{proof}
If $v_F(x)\ge i$, then $(1+x)^2=1+2x(1+x/2)$ with $v_F(x/2)>0$, so $(1+x)^2\in U_F^{(i+e)}$. Conversely let $v_F(y)\ge i+e$. As $v_F(y)>2e=2v_F(2)$, Hensel's lemma gives a root $X$ of $X^2-(1+y)$ with $v_F(X-1)\ge v_F(y)-e\ge i$. The last assertion is the case $i=e+1$ followed by the case $i=2e+1$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fourth}
Let $k$ be a field of characteristic $0$ with $i\notin k$, let $k_\infty=k(\mu_{2^\infty})$, and let $u\in k^\times$. If $u$ is a fourth power in $k_\infty$, then $u\in\pm k^{\times2}$.
\end{lemma}

\begin{proof}
The group $\Gal(k_\infty/k)$ is abelian; let $\omega(\sigma)\in\{\pm1\}$ describe the action of $\sigma$ on $\mu_4$, and fix $c$ with $\omega(c)=-1$. Write $u=y^4$ with $y\in k_\infty$ and $\sigma(y)=\zeta(\sigma)y$ with $\zeta(\sigma)\in\mu_4$, so that $\zeta(\sigma\tau)=\zeta(\sigma)\sigma(\zeta(\tau))$. Comparing $\zeta(\sigma c)$ with $\zeta(c\sigma)$ gives $\zeta(\sigma)\sigma(\zeta(c))=\zeta(c)\zeta(\sigma)^{-1}$, that is $\zeta(\sigma)^2=\zeta(c)^{1-\omega(\sigma)}$. Put $s=y^2$. Then $\sigma(s)=\zeta(\sigma)^2s$, so $s$ is fixed by every $\sigma$ with $\omega(\sigma)=1$, that is $s\in k(i)$, and $c(s)=\pm s$. If $c(s)=s$, then $s\in k$ and $u=s^2$. Otherwise $s=it$ with $t\in k$, and $u=-t^2$.
\end{proof}

\begin{lemma}\label{lem:conductor}
Let $F/F_0$ be a finite extension of nonarchimedean local fields, with residue degree $f$ and discriminant $\mathfrak d_{F/F_0}$, and let $r$ be a representation of dimension $n$ of the Weil group $W_{F_0}$ on which inertia acts through a finite quotient. Then the conductor exponents satisfy $a(r)\le f\,a(r|_{W_F})+n\,v_{F_0}(\mathfrak d_{F/F_0})$.
\end{lemma}

\begin{proof}
For every representation $w$ of $W_F$ on which inertia acts through a finite quotient,
\[
a\bigl(\operatorname{Ind}_{W_F}^{W_{F_0}}w\bigr)=f\,a(w)+v_{F_0}(\mathfrak d_{F/F_0})\dim w.
\]
For $w$ with finite image this is Serre's formula \cite[Chapter~VI, \S2, Proposition~4 and its Corollary]{SerreLocal}. It extends to every such $w$, as the conductor depends only on the restriction to inertia, every irreducible such $w$ is an unramified twist of one with finite image, and induction commutes with unramified twists. By the projection formula $\operatorname{Ind}_{W_F}^{W_{F_0}}(r|_{W_F})\cong r\otimes\operatorname{Ind}_{W_F}^{W_{F_0}}\mathbf 1$, and $\operatorname{Ind}_{W_F}^{W_{F_0}}\mathbf 1$, a permutation representation of a finite quotient, contains $\mathbf 1$ as a direct summand. So $r$ is a direct summand of $\operatorname{Ind}_{W_F}^{W_{F_0}}(r|_{W_F})$, and as conductor exponents are additive and nonnegative, the lemma follows.
\end{proof}

\begin{proof}[Proof of \cref{prop:cochain}]
Write $s_v=(-1)^{2\operatorname{inv}_v[\varsigma]}$ for every place $v$. Then $s_v=1$ at every finite $v\notin T_-\cup S_2$. In $T_0$ this is the definition of $T_-$. At a finite $v\notin T_0$, with inertia and decomposition groups $I_v\subset D_v$, $K_0/K$ is unramified, so $I_v\subset G_{K_0}$ and the restriction of $\varsigma$ to $D_v$ is inflated from $D_v/I_v\cong\hat\Z$; as $H^2(\hat\Z,\mu_2)=0$, the class of $\varsigma$ in $\operatorname{Br}(K_v)$ is trivial. Finally $\prod_vs_v=1$ \cite[(8.1.17)]{NSW}.

\emph{Data that depend only on $K$ and $Z$.} As $K$ is totally real, $\cO_K^\times=\{\pm1\}\times\langle u_1,\dots,u_{d-1}\rangle$ for some units $u_i$. For $v\in S_2$ the roots of unity of $2$-power order in $K_v$ form a direct factor of $\cO_v^\times$ that contains $-1$; fix a character $\epsilon_v$ of $\cO_v^\times$ that is faithful on this factor and trivial on a complement, so that $\epsilon_v(-1)=-1$. Let $2^{n_0}$ be the largest order and $a_0$ the largest conductor exponent of the $\epsilon_v$. Fix $v_0\in S_2$, and $M_Z\ge0$ with $2^{M_Z}>\Nm\mathfrak Q$ for every $\mathfrak Q\in Z$.

\emph{Step 1 (local data).} For $v\in T_-$ let $\chi_v$ be a character of $\cO_v^\times$ that factors through the residue field and has exact order $2^{v_2(\Nm v-1)}$; then $\chi_v(-1)=-1=s_v$. Let $S_\infty$ be the set of real places of $K$; at $v\in S_\infty$ let $\chi_v$ be the sign if $s_v=-1$ and trivial otherwise. At $v\in S_2$ let $\chi_v=\epsilon_v$ if $s_v=-1$ and $\chi_v=1$ otherwise. Put $N_1=\max(N,n_0)$. The character $\Phi_0(u)=\prod_{v\in T_-\cup S_2\cup S_\infty}\chi_v(u)$ of $\cO_K^\times$ takes values in $\mu_{2^{N_1}}$, and $\Phi_0(-1)=\prod_vs_v=1$.

\emph{Step 2 (auxiliary primes; only if $d>1$).} Put $M=N_1+d+2+M_Z+\lceil\log_2d\rceil$, $k=K(\mu_{2^M})$ and $\Gamma=\cO_K^\times$. The primes are found by Thorner and Zaman's bound for the abelian group $\Gal(k(\Gamma^{1/4})/K(i))$, over the base field $K(i)$, which does not depend on $M$; so $M$ enters only through the conductors of its characters. Let $W\subseteq\Gamma/\pm\Gamma^2$ consist of the classes of the elements of $\Gamma$ that are squares in $k$, and change the basis $u_1,\dots,u_{d-1}$ of $\Gamma/\{\pm1\}$ by a matrix in $\mathrm{GL}_{d-1}(\Z)$ to $u'_1,\dots,u'_a,w_1,\dots,w_b$, with the classes of the $w_l$ a basis of $W$. Then
\[
\Gamma\cap k^{\times4}=\langle-1,w_1^2,\dots,w_b^2,\Gamma^4\rangle.
\]
The right side lies in the left, as $-1=\zeta_{16}^8$ and each $w_l$ is a square in $k$. Conversely, if $x\in\Gamma\cap k^{\times4}$, \cref{lem:fourth} with $i\notin K$ gives $x\in\pm K^{\times2}\cap\Gamma=\pm\Gamma^2$, as $\cO_K$ is integrally closed, say $x=\pm g^2$; then $g^2\in k^{\times4}$, so $g\in\pm k^{\times2}=k^{\times2}$, and the class of $g$ lies in $W$. By Kummer theory over $k$, $\Gal(k(\Gamma^{1/4})/k)\cong\operatorname{Hom}\bigl(\Gamma/(\Gamma\cap k^{\times4}),\mu_4\bigr)$, where $\Gamma/(\Gamma\cap k^{\times4})\cong(\Z/4)^a\times(\Z/2)^b$ on the basis $u',w$. For $j\le a$ let $h_j$ be the Kummer character with $h_j(u'_{j'})=i^{[j'=j]}$ and $h_j(w_l)=1$; for $a<j\le d-1$ let $h_j(u'_{j'})=1$ and $h_j(w_l)=(-1)^{[l=j-a]}$. Let $\sigma_j\in\Gal(k(\Gamma^{1/4})/K)$ be trivial on $k$ with Kummer character $h_j$. Its conjugacy class consists of elements trivial on $k$ with Kummer character $h_j^{\pm1}$, and it meets the subgroup $\Gal(k(\Gamma^{1/4})/K(i))$. Restriction embeds this subgroup in $\Gal(k/K(i))\times\Gal(K(i,\Gamma^{1/4})/K(i))$, so it is abelian and each of its characters is the restriction of $\psi_1\psi_2$, with $\psi_1$ a character of $\Gal(k/K(i))$ and $\psi_2$ one of $\Gal(K(i,\Gamma^{1/4})/K(i))$. By class field theory $\psi_1$ is a Dirichlet character modulo $2^M$ composed with the norm to $\Q$, which maps $1+2^M\cO_{\mathfrak P}$ into $1+2^M\Z_2$ at each dyadic prime $\mathfrak P$ of $K(i)$, so the conductor of $\psi_1$ divides $2^M$. As $\Gamma$ consists of units, $K(i,\Gamma^{1/4})/K(i)$ is unramified outside $2$, and $\psi_2$ has order dividing $4$; a character of order dividing $4$ of a dyadic field with ramification index $e$ is trivial on $U^{(3e+1)}=(U^{(e+1)})^4$ (\cref{lem:squaring}). So every character of this subgroup has conductor dividing $2^M\prod_{\mathfrak P\mid2}\mathfrak P^{3e(\mathfrak P)+1}$, over the dyadic primes of $K(i)$, of norm $2^{2dM}\prod_{\mathfrak P\mid2}\Nm\mathfrak P^{3e(\mathfrak P)+1}\le2^{2dM+8d}=2^{2d(M+4)}$. Thorner and Zaman's bound for the least prime in a Chebotarev class \cite[Theorem~1.1]{ThornerZaman} gives a prime $\mathfrak Q_j$ of $K$ of degree one, unramified in $k(\Gamma^{1/4})$, with Frobenius class that of $\sigma_j$, and, for an absolute constant $c_{\rm TZ}$,
\[
\Nm\mathfrak Q_j\le c_{\rm TZ}\bigl(D_{K(i)}\,2^{2d(M+4)}(2d)^{d}\bigr)^{c_{\rm TZ}}\le C\cdot2^{2c_{\rm TZ}dN}.
\]
The $\mathfrak Q_j$ are distinct. They are odd, because $2^{M-1}>d$ exceeds every ramification index $e_v$ ($v\in S_2$), so every dyadic prime ramifies in $k$. They satisfy $\Nm\mathfrak Q_j\equiv1\pmod{2^M}$, so $\Nm\mathfrak Q_j>2^{M_Z}$ and $\mathfrak Q_j\notin Z$. And the quartic residue symbol $(x/\mathfrak Q_j)_4$ equals $h_j(x)^{\pm1}$ for $x\in\Gamma$. Put $Q=\{\mathfrak Q_1,\dots,\mathfrak Q_{d-1}\}$.

\emph{Step 3 (a correction at the auxiliary primes).} If $d=1$, put $Q=\emptyset$ and $M=N_1+1$. We show: \emph{for a character $\varphi$ of $\cO_K^\times$ with values in $\mu_{2^{N_1}}$ and $\varphi(-1)=1$ there are characters $\xi_j$ of $(\cO_K/\mathfrak Q_j)^\times$ with values in $\mu_{2^{M-1}}$ and $\xi_j(-1)=1$ such that $\varphi\prod_j\xi_j=1$ on $\cO_K^\times$,} the $\xi_j$ being read on $\cO_K^\times$ through reduction modulo $\mathfrak Q_j$. If $d=1$, then $\varphi=1$, as \mbox{$\cO_K^\times=\{\pm1\}$}. Let $d>1$, let $g_j$ generate the $2$-Sylow subgroup of $(\cO_K/\mathfrak Q_j)^\times$, cyclic of order $2^{f_j}$ with $f_j\ge M$, and let $\log_j\colon\cO_K^\times\to\Z/2^{f_j}$ be the induced map. Then $\log_j(x)\bmod4$ is determined by $(x/\mathfrak Q_j)_4$, so the matrix of the $\log_j$ on $u',w$ is congruent modulo $4$ to $D_0U$, with $D_0=\operatorname{diag}(1^a,2^b)$ and $U$ diagonal with odd entries. As $\log_j(-1)\equiv0\pmod4$, the matrix $L=(\log_j(u_i))_{i,j}$, lifted to $\Z_2$, satisfies $L=P(D_0U+4X)$ for some $P\in\mathrm{GL}_{d-1}(\Z)$ and some $X$, so \mbox{$v_2(\det L)=b\le d-1$}. Let $\eta$ be a primitive $2^{M-1}$-th root of unity and write $\varphi(u_i)^{-1}=\eta^{y_i}$ with $y_i\in2^{M-1-N_1}\Z\subseteq2^{d+1}\Z$; then $x=L^{-1}y\in\Z_2^{d-1}$. Let $\xi_j$ be the character of $(\cO_K/\mathfrak Q_j)^\times$ that is trivial on the odd part and sends $g_j$ to $\eta^{x_j}$. Then $\xi_j(-1)=\eta^{2^{f_j-1}x_j}=1$, as $f_j\ge M$, and $\prod_j\xi_j(u_i)=\eta^{(Lx)_i}=\varphi(u_i)^{-1}$.

\emph{Step 4 (the character).} Apply Step~3 to $\Phi_0$, and let $\xi_j$ be the result. Let $U_v=\cO_v^\times$ at finite $v$ and $U_v=\R^\times$ at real $v$, and consider the character of $\prod_vU_v$ that is $\chi_v$ at $v\in T_-\cup S_2\cup S_\infty$ and $\xi_j$ at $\mathfrak Q_j$ (not in $T_-$, as $v_2(\Nm\mathfrak Q_j-1)\ge M>N$), and is trivial elsewhere. On $u\in\cO_K^\times$ it equals $\Phi_0(u)\prod_j\xi_j(u)=1$, so it is a character of an open subgroup of finite index of $\mathbf A_K^\times/K^\times$. Any extension $\chi_1$ of it to $\mathbf A_K^\times/K^\times$ has order dividing $2^{M-1}\exp\operatorname{Cl}(K)$, is unramified outside $T_0\cup Q$, is tame at every odd prime, has conductor exponent at most $a_0$ at every $v\in S_2$, and has $\chi_{1,v}(-1)=s_v$ at every place $v$, as $\xi_j(-1)=1$. \Cref{lem:globalsq} gives $\vartheta_1$ with $\vartheta_1^2=\chi_1$ and $\delta\vartheta_1=\varsigma$.

\emph{Step 5 (ramification outside $T_0\cup Q$).} By \cref{lem:factor}, $\vartheta_1|_{G_{K_0}}$ is a homomorphism of finite order, so the set $\Sigma'$ of finite primes $v\notin T_0\cup Q$ with $\vartheta_1|_{I_v}\ne1$ is finite, and by \cref{lem:inertia} $\vartheta_1|_{I_v}$ is given by the Legendre symbol for $v\in\Sigma'$. Let $\varphi(x)=\prod_{v\in\Sigma'}(x/v)$ on $\cO_K^\times$, let $\varphi'$ be $\varphi$ if $\varphi(-1)=1$ and $\varphi\epsilon_{v_0}$ otherwise, and let $\xi'_j$ be given by Step~3 for $\varphi'$. The character of $\prod_vU_v$ that is the Legendre symbol at $v\in\Sigma'$, $\epsilon_{v_0}$ at $v_0$ if $\varphi'\ne\varphi$, and $\xi'_j$ at $\mathfrak Q_j$, and is trivial elsewhere, is trivial on $\cO_K^\times$. It extends to a character $\psi$ of $G_K$ of order dividing $2^{M-1}\exp\operatorname{Cl}(K)$, unramified outside $T_0\cup Q\cup\Sigma'$, with $\psi|_{I_v}=\vartheta_1|_{I_v}$ for $v\in\Sigma'$. Put $\vartheta=\vartheta_1\psi^{-1}$ and $\chi=\chi_1\psi^{-2}$.

Then $\delta\vartheta=\varsigma$ and $\vartheta^2=\chi$. The maps $\vartheta|_{G_{K_0}}$ and $\chi$ are unramified outside $T_0\cup Q$, since $\psi^2$ is trivial on $\cO_v^\times$ for $v\in\Sigma'$. The character $\chi$ is tame at every odd prime, and so is $\vartheta|_{G_{K_0}}$, whose square is tame, as wild inertia at an odd prime is pro-odd. The order $m$ of $\chi$ divides $2^{M-1}\exp\operatorname{Cl}(K)\le C\cdot2^N$. At $v\in S_2$, $\chi_1$ and $\psi$ restrict on $\cO_v^\times$ to powers of $\epsilon_v$, so the conductor exponent of $\chi$ there is at most $a_0$. Finally $[K':K]\le[K':K_0][K_0:K]\le2m[K_0:K]$, because $\vartheta^{2m}=\chi^m=1$.
\end{proof}

\section{Pairs of congruent-number twists of rank one}\label{app:twists}

This appendix proves \cref{thm:twists}, on which \cref{lem:pole}\labelcref{pole:complete} rests. \Cref{thm:twists} and its proof are \cite[Theorem~1.2, \S2 and Appendix~A]{Companion}. The notation of this appendix is its own. As in \cref{lem:pole}, $\mathcal E_N$ is the curve $y^2=x^3-N^2x$ for $N\in\Q^\times$. Vectors and matrices are over $\FF_2$. For a finite set $I$ and $X\subseteq I$, $\one_X\in\FF_2^I$ is the indicator vector of $X$, $\one=\one_I$, $\mathbf e_x=\one_{\{x\}}$, $v\cdot v'=\sum_xv_xv'_x$, and $\mathsf D_v$ is the diagonal matrix with diagonal $v$. A statement in brackets, such as $[x=x']$, is $1\in\FF_2$ if it holds and $0$ otherwise; for an odd prime $p$ and a $p$-adic unit $a$, $\sym ap\in\FF_2$ is $0$ exactly when $a$ is a square modulo $p$.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:twists}
Let $\beta>1$ and $\gamma\ge1$ be coprime squarefree integers with $\beta\equiv\gamma\equiv1\pmod8$, such that $\gamma$ is a square modulo every prime dividing $\beta$ and $\beta$ is a square modulo every prime dividing $\gamma$ \textup{(}we call such a pair \emph{admissible}\textup{)}. Then there is a positive squarefree integer $n$ such that $\mathcal E_n$ and $\mathcal E_{n\gamma}$ both have analytic rank one and Mordell--Weil rank one, and each has a rational point of infinite order with abscissa in $\beta\Q^{\times2}$.
\end{theorem}

\subsection*{Two-descent and the genus sum}
For a positive squarefree integer $N$ the curve \mbox{$Ny^2=x^3-x$} of \cite{TYZ} is isomorphic over $\Q$ to $\mathcal E_N$, by $(x,y)\mapsto(Nx,N^2y)$. The $2$-torsion of $\mathcal E_N$ is rational, and $2$-descent is the injection \cite[Proposition~X.1.4]{Silverman}
\[
\partial\colon\mathcal E_N(\Q)/2\mathcal E_N(\Q)\hookrightarrow(\Q^\times/\Q^{\times2})^2,\qquad\partial(x,y)=(x,x-N)\quad(x\ne0,N),
\]
with $\partial(0,0)=(-1,-N)$, $\partial(N,0)=(N,2)$, $\partial(-N,0)=(-N,-2N)$ and $\partial(O)$ trivial. We write $\Sel(N)$ for the $2$-Selmer group of $\mathcal E_N$ in these coordinates. For a positive squarefree integer $\delta$ let $\mathsf g(\delta)=\#2\operatorname{Cl}(\Q(\sqrt{-\delta}))$, as in \cite[p.~722]{TYZ}. For $N\equiv5\pmod8$ the first genus sum of \cite[Theorem~1.4]{TYZ} is $\Sigma_1(N)=\sum\prod_{i=0}^{\nu}\mathsf g(\delta_i)$, the sum over the unordered factorizations $N=\delta_0\delta_1\cdots\delta_\nu$ with all $\delta_i>1$ and $\delta_i\equiv1\pmod8$ for $i>0$, with $\nu=0$ allowed. \Cref{thm:twists} follows from the next two propositions, applied to $N=n$ and to $N=n\gamma$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:construction}
Let $(\beta,\gamma)$ be admissible. There are a positive squarefree integer $n$, divisible by $\beta$ and with $n/\beta$ prime to $2\beta\gamma$, and a divisor $\delta\equiv5\pmod8$ of $n/\beta$, such that for $N=n$ and for $N=n\gamma$\textup{:} $N\equiv5\pmod8$, $\dim_{\FF_2}\Sel(N)=3$, $(\beta,\delta)\in\Sel(N)$, and $\Sigma_1(N)$ is odd.
\end{proposition}

\begin{proposition}\label{prop:onetwist}
Let $N$ be positive and squarefree with $N\equiv5\pmod8$ and $\Sigma_1(N)$ odd. Suppose that $\dim_{\FF_2}\Sel(N)=3$ and that $\Sel(N)$ contains a class $(\beta,\delta)$. Then $\mathcal E_N$ has analytic rank one and Mordell--Weil rank one, and the class is $\partial(Q)$ for a point $Q$ of infinite order. In particular $x(Q)\in\beta\Q^{\times2}$.
\end{proposition}

\begin{proof}
Tian, Yuan and Zhang attach to $Ny^2=x^3-x$ a number $\mathcal L(N)$, defined up to sign, which vanishes if the order of vanishing of $L(\mathcal E_N,s)$ at $s=1$ exceeds one \cite[p.~722]{TYZ}. Their Theorem~1.4 \cite[pp.~723--724]{TYZ} states that $\mathcal L(N)$ is an integer and, for $N\equiv5\pmod8$, that $\Sigma_1(N)$ is even whenever $2^{-\varrho(N)}\mathcal L(N)$ is, where $\varrho(N)\ge0$ is the integer defined in \cite[p.~723]{TYZ}: for such $N$ the first of the two sums printed there is $\Sigma_1(N)$. So $\Sigma_1(N)$ odd gives $\mathcal L(N)\ne0$ and order at most one, and the root number is $-1$ \cite[p.~722]{TYZ}, so the order is exactly one.

The curve $\mathcal E_N$ has complex multiplication by $\Z[i]$, so it is modular \cite[Theorem~2]{Shimura}, and Gross and Zagier's theorem \cite[Ch.~I, (7.3)]{GrossZagier} gives $\operatorname{rank}\mathcal E_N(\Q)\ge1$. Since $\mathcal E_N[2]$ is rational, $\dim\mathcal E_N(\Q)/2\mathcal E_N(\Q)=2+\operatorname{rank}\mathcal E_N(\Q)$, and $\partial$ embeds this group in $\Sel(N)$, of dimension $3$. Hence the rank is one and $\partial$ is onto. So the class is $\partial(Q)$ for some $Q$; if $Q$ has finite order, replace it by $Q+2Q'$ with $Q'$ of infinite order. Then $x(Q)\notin\{0,\pm N\}$, so the first coordinate of $\partial(Q)$ is the class of $x(Q)$.
\end{proof}

\subsection*{The Selmer group as a linear system}
Let $N$ be odd, positive and squarefree, and $I$ its set of prime factors. For $p\in I$ put $y_p=\sym{-1}p$ and $z_p=\sym2p$, and for $p\ne p'$ in $I$ put $a_{pp'}=\sym{p'}p$. Thus $p\equiv1,3,5,7\pmod8$ according as $(y_p,z_p)=(0,0),(1,1),(0,1),(1,0)$, and reciprocity reads $a_{pp'}+a_{p'p}=y_py_{p'}$. Any data $(y,z,(a_{xx'})_{x\ne x'})$ on a finite set $I$ with $a_{xx'}+a_{x'x}=y_xy_{x'}$ will be called a \emph{configuration} on $I$. Its \emph{R\'edei matrix} $\mathsf A$ has entries $\mathsf A_{xx'}=a_{xx'}$ for $x\ne x'$ and $\mathsf A_{xx}=\sum_{x'\ne x}a_{xx'}$, so $\mathsf A\one=0$. Apart from \cref{lem:system,prop:redei} and the proof of \cref{prop:construction}, everything below is linear algebra over $\FF_2$ valid for all configurations. For $X\subseteq I$ put $Y_X=\sum_{x\in X}y_x$ and $Z_X=\sum_{x\in X}z_x$, and say that $X$ has \emph{type} $1,5,3,7$ when $(Y_X,Z_X)=(0,0),(0,1),(1,1),(1,0)$, which for a set of primes is their product modulo $8$. The column of $\mathsf A$ indexed by $x$ has sum $y_x(Y_I+1)$, so if $Y_I=0$,
\begin{equation}\label{eq:facts}
\mathsf A+\mathsf A^{\top}=yy^{\top}+\mathsf D_y,\qquad\mathsf A\one=0,\qquad\mathsf A^{\top}\one=y.
\end{equation}

\needspace{6\baselineskip}
\begin{lemma}\label{lem:system}
Let $N\equiv5\pmod8$. Then $\Sel(N)$ consists of the classes
\[
\Bigl((-1)^\eta\prod_{p\in I}p^{u_p},\ (-1)^\eta2^{z\cdot u}\prod_{p\in I}p^{w_p}\Bigr)
\]
for the solutions $(\eta,u,w)\in\FF_2\times\FF_2^I\times\FF_2^I$ of the system
\[
\textup{(S1) }\mathsf Au+\mathsf D_yw=\eta y,\qquad\textup{(S2) }(\mathsf A+\mathsf D_y)w+\mathsf D_zu+(z\cdot u)z=\eta y,\qquad\textup{(S3) }y\cdot w=y\cdot u.
\]
\end{lemma}

\begin{proof}
We compute the local images, using $|\mathcal E_N(\Q_p)/2\mathcal E_N(\Q_p)|=4|2|_p^{-1}$. At $\infty$ the image is generated by $\partial(0,0)$: the two coordinates have the same sign. At an odd prime $p\nmid N$ it is the group of unramified classes. At $p\in I$ the classes $\partial(0,0)$ and $\partial(N,0)$ have valuation vectors $(0,1)$ and $(1,0)$, so they span the image. At $2$, since $N/5\in\Q_2^{\times2}$ we may take $N=5$; the classes $\partial(0,0)=(-1,-5)$, $\partial(5,0)=(5,2)$ and $\partial(-4,6)=(-1,-9)$ are independent, so they span the image, of order $8$. Write $\alpha=2^{v_2(\alpha)}\alpha'$ for $\alpha\in\Q_2^\times$, with $\alpha'$ a unit, and put $\chi_4(\alpha)=[\alpha'\equiv3\bmod4]$ and $\chi_8(\alpha)=[\alpha'\equiv\pm3\bmod8]$. Then this image is the set of classes $(\alpha_1,\alpha_2)$ with $v_2(\alpha_1)=0$, $v_2(\alpha_2)=\chi_8(\alpha_1)$ and $\chi_4(\alpha_2)=\chi_4(\alpha_1)$.

A Selmer class is supported on $-1$, $2$ and the primes of $I$. The real condition equates the signs, and the condition at $2$ gives no $2$ in the first coordinate, the exponent $z\cdot u$ in the second, and \textup{(S3)}. At $p\in I$ the valuations $(u_p,w_p)$ force the local class to be $\partial(0,0)^{w_p}\partial(N,0)^{u_p}$, and comparing the unit parts of the two coordinates modulo squares gives row $p$ of \textup{(S1)} and \textup{(S2)}.
\end{proof}

Let $\mathsf M$ be the symmetric matrix of size $2|I|$ on the coordinates $(U,W)\in\FF_2^I\times\FF_2^I$, whose entries we write $U_x$ and $W_x$ $(x\in I)$,
\[
\mathsf M=\begin{pmatrix}\mathsf A+\mathsf A^{\top}&\mathsf A^{\top}\\\mathsf A&\mathsf D_z\end{pmatrix},\qquad\mathsf M_5=\begin{pmatrix}\mathsf M&\mathsf b\\\mathsf b^{\top}&0\end{pmatrix},\quad\mathsf b=\begin{pmatrix}y+z\\0\end{pmatrix},
\]
and write $\mathsf M(I)$, or $\mathsf M(N)$, when the configuration must be named. For $N\equiv5\pmod8$, $\mathsf M$ and $\mathsf M_5$ appear in \cite[Table~2]{Smith}, and the next lemma is Monsky's matrix description \cite[pp.~366--367]{Monsky} in these coordinates. Smith notes that $\mathsf M$ has corank one exactly when some bordered determinant of this shape is nonzero \cite[p.~3]{Smith}; \cref{lem:row5} proves the direction used here, for the border $\mathsf b$ and the class $(\beta,\delta)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:dictionary}
For a configuration of type $5$, the map $\Xi(u,w)=(u+w+(1+y\cdot u)\one,\ u+\one)$ is a bijection from the solutions of \textup{(S1)--(S3)} with $\eta=0$ and $z\cdot u=1$ onto $\ker\mathsf M$. The space of all solutions of \textup{(S1)--(S3)} has dimension $2+\operatorname{corank}\mathsf M$; in particular $\dim\Sel(N)=2+\operatorname{corank}\mathsf M$ for $N\equiv5\pmod8$.
\end{lemma}

\begin{proof}
Put $U=u+w+(1+y\cdot u)\one$ and $W=u+\one$. By \eqref{eq:facts}, \textup{(S1)} and \textup{(S2)} with $\eta=0$ and $z\cdot u=1$,
\[
\mathsf AU+\mathsf D_zW=\mathsf Au+\mathsf Aw+\mathsf D_zu+z=\mathsf D_yw+(\mathsf D_yw+\mathsf D_zu+z)+\mathsf D_zu+z=0,
\]
and, with $\mathsf A^{\top}w=y(y\cdot w)+\mathsf D_yw+\mathsf Aw$,
\[
(\mathsf A+\mathsf A^{\top})U+\mathsf A^{\top}W=y\bigl(y\cdot w+(1+y\cdot u)+1\bigr)=y\bigl(y\cdot(u+w)\bigr)=0
\]
by \textup{(S3)}. Conversely, for $(U,W)\in\ker\mathsf M$, summing the coordinates of the two block equations gives $y\cdot U=0$ and $z\cdot W=0$; then $u=W+\one$ and $w=U+u+(1+y\cdot W)\one$ solve \textup{(S1)--(S3)} with $\eta=0$ and $z\cdot u=1$, and the two maps are inverse to each other. The solutions with $\eta=0$ have index two, since $(1,0,\one)$, the class $\partial(0,0)$, has $\eta=1$. The condition $z\cdot u=1$ cuts out the nontrivial coset of a subgroup of index two, since $(0,\one,0)$, the class $\partial(N,0)$, has $z\cdot\one=1$. So the number of solutions is $4|\ker\mathsf M|$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:row5}
Let a configuration on $I$ have type $5$, let $I_\beta\subseteq I$ have type $1$, and let $w$ be the indicator vector of a subset of $I$ of type $5$. If $(0,\one_{I_\beta},w)$ solves \textup{(S1)--(S3)}, then $\mathsf k=(\one_{I_\beta}+w,\one_{I_\beta})\in\ker\mathsf M$ and $\mathsf b\cdot\mathsf k=1$. If moreover $\operatorname{corank}\mathsf M=1$, then $\det\mathsf M_5=1$. For $N\equiv5\pmod8$ and divisors $\beta\equiv1$ and $\delta\equiv5\pmod8$ of $N$, with $I_\beta$ the set of primes of $\beta$ and $w$ the indicator vector of the set of primes of $\delta$, the hypothesis says that $(\beta,\delta)\in\Sel(N)$.
\end{lemma}

\begin{proof}
Adding the solution $(0,\one,0)$ gives $u=\one_{I_\beta}+\one$, with $z\cdot u=Z_{I_\beta}+Z_I=1$ and $y\cdot u=Y_{I_\beta}+Y_I=0$, and $\Xi$ of it is $\mathsf k$. Then $\mathsf b\cdot\mathsf k=(y+z)\cdot\one_{I_\beta}+(y+z)\cdot w=1$, as $I_\beta$ has type $1$ and the support of $w$ has type $5$. If $\operatorname{corank}\mathsf M=1$, then $\ker\mathsf M=\langle\mathsf k\rangle$; if $(x,x')\in\ker\mathsf M_5$, that is, $\mathsf Mx+x'\mathsf b=0$ and $\mathsf b\cdot x=0$, then $0=\mathsf k^{\top}(\mathsf Mx+x'\mathsf b)=x'$, so $x\in\langle\mathsf k\rangle$, and $\mathsf b\cdot x=0$ forces $x=0$. The last assertion is \cref{lem:system}, as $z\cdot\one_{I_\beta}=Z_{I_\beta}=0$.
\end{proof}

\subsection*{The construction}
The primes of $I_\pi$ in \cref{lem:pinning} and the free bits of \cref{lem:toggles} adapt devices in \cite[\S5]{GlazerV13} and \cite[Lemma~3.6]{OpenAI}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:deletion}
Let $\mathsf S$ be a symmetric matrix over $\FF_2$ with $\mathsf S\mathsf k=0$ and $\mathsf k_{\mathsf c}=1$ for a coordinate $\mathsf c$. Then $\operatorname{corank}\mathsf S=1$ if and only if $\mathsf S^{(\mathsf c)}$, the matrix $\mathsf S$ with row and column $\mathsf c$ deleted, is invertible.
\end{lemma}

\begin{proof}
If $\mathsf S^{(\mathsf c)}$ is invertible and $\mathsf Sx=0$, then $x-x_{\mathsf c}\mathsf k\in\ker\mathsf S$ vanishes at $\mathsf c$, so it is $0$ and $x\in\langle\mathsf k\rangle$. Conversely, if $\mathsf S^{(\mathsf c)}x'=0$, extend $x'$ to $x$ by $x_{\mathsf c}=0$; then $(\mathsf Sx)_i=0$ for $i\ne\mathsf c$, and $(\mathsf Sx)_{\mathsf c}=\sum_{i\ne\mathsf c}\mathsf k_i(\mathsf Sx)_i=0$ as $\mathsf k^{\top}\mathsf S=0$. So $x\in\langle\mathsf k\rangle$ with $x_{\mathsf c}=0$, that is, $x=0$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:pinning}
Let a configuration on $I=I_\beta\sqcup I_\pi\sqcup I_q$ satisfy $Y_{I_\beta}=Z_{I_\beta}=0$, $|I_\pi|=|I_\beta|-1$, and, for $\pi\in I_\pi$\textup{:} $y_\pi=z_\pi=0$; $a_{b\pi}=a_{\pi b}=\mathsf C_{b\pi}$ for $b\in I_\beta$, where the columns of $\mathsf C\in\FF_2^{I_\beta\times I_\pi}$ form a basis of the even-weight vectors in $\FF_2^{I_\beta}$; and $a_{\pi x}=a_{x\pi}=0$ for every other $x$. Let $I'$ be the configuration on $\{\hat\beta\}\sqcup I_q$ with $y_{\hat\beta}=z_{\hat\beta}=0$, $a_{x\hat\beta}=a_{\hat\beta x}=\sum_{b\in I_\beta}a_{bx}$ for $x\in I_q$, and the data of $I$ on $I_q$. Then $\det\mathsf M(I)^{(\mathsf c)}=\det\mathsf M(I')^{(\mathsf c)}$ for every coordinate $\mathsf c$ of $I_q$.
\end{lemma}

\begin{proof}
Use the basis consisting of $\mathbf u_\beta=(\one_{I_\beta},0)$, $\mathbf w_\beta=(0,\one_{I_\beta})$, the vectors $(\mathsf h,0)$ and $(0,\mathsf h)$ for $\mathsf h$ in a basis of a complement $\mathsf H$ of $\langle\one_{I_\beta}\rangle$ in $\FF_2^{I_\beta}$, and the coordinate vectors of $I_\pi$ and of $I_q$. The row of $U_\pi$ in $\mathsf M$ is $\sum_b\mathsf C_{b\pi}\mathbf e_{W_b}$ and that of $W_\pi$ is $\sum_b\mathsf C_{b\pi}\mathbf e_{U_b}$. So $I_\pi$ pairs only with the $\mathsf H$-part, through $\mathsf C^{\top}|_{\mathsf H}$, which is invertible because $\ker\mathsf C^{\top}=\langle\one_{I_\beta}\rangle$. The Gram matrix has the shape
\[
\begin{pmatrix}\mathsf N_{11}&\mathsf N_{12}&0\\\mathsf N_{21}&\mathsf N_{22}&\mathsf Y\\0&\mathsf Y^{\top}&0\end{pmatrix}
\]
with $\mathsf Y$ invertible, so its determinant is $\det(\mathsf Y)^2\det\mathsf N_{11}$, also after deleting a coordinate of $I_q$. Finally $\mathsf N_{11}$ is $\mathsf M(I')$: for the bilinear form $\langle\cdot,\cdot\rangle$ of $\mathsf M$ and $x\in I_q$ we have
\begin{gather*}
\langle\mathbf u_\beta,\mathbf u_\beta\rangle=Y_{I_\beta}^2+Y_{I_\beta}=0,\quad\langle\mathbf w_\beta,\mathbf w_\beta\rangle=Z_{I_\beta}=0,\quad\langle\mathbf u_\beta,\mathbf w_\beta\rangle=\sum_{b,b'\in I_\beta}\mathsf A_{b'b}=\sum_{x\in I_q}a_{\hat\beta x},\\
\langle\mathbf u_\beta,U_x\rangle=y_xY_{I_\beta}=0,\quad\langle\mathbf u_\beta,W_x\rangle=\sum_ba_{xb}=a_{\hat\beta x},\quad\langle\mathbf w_\beta,U_x\rangle=a_{\hat\beta x},\quad\langle\mathbf w_\beta,W_x\rangle=0,
\end{gather*}
and the diagonal entry $\mathsf A_{xx}$ receives $a_{\hat\beta x}$ from $I_\beta$ and $0$ from $I_\pi$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:core}
Let $I'=\{\hat\beta,q_1,q_2,q_3,q_4\}$ with $(y,z)=(0,0)$ at $\hat\beta$, $(1,1)$ at $q_1,q_2,q_3$, and $(1,0)$ at $q_4$; $a_{q_iq_j}=0$ for $i<j$, so that $a_{q_jq_i}=1$; and $a_{\hat\beta q}=a_{q\hat\beta}=0,0,1,1$ for $q=q_1,\dots,q_4$. Then, in the order $\hat\beta,q_1,\dots,q_4$, the solutions of \textup{(S1)--(S3)} on $I'$ are $u=(u_0,\mathsf a,\mathsf a,\mathsf a,\mathsf a)$, $w=(\eta,\eta,\eta,\eta+u_0+\mathsf a,\eta+u_0+\mathsf a)$ with $\eta,u_0,\mathsf a\in\FF_2$. So $\operatorname{corank}\mathsf M(I')=1$, and \mbox{$(u,w)=(\mathbf e_{\hat\beta},\mathbf e_{q_3}+\mathbf e_{q_4})$} is a solution.
\end{lemma}

\begin{proof}
The R\'edei matrix has rows $(0,0,0,1,1)$, $(0,0,0,0,0)$, $(0,1,1,0,0)$, $(1,1,1,1,0)$, $(1,1,1,1,0)$. Number the coordinates $0,\dots,4$ in this order. Row by row, \textup{(S1)} gives $u_3=u_4$, $w_1=\eta$, $w_2=\eta+u_1+u_2$, $w_3=w_4=\eta+u_0+u_1+u_2+u_3$; \textup{(S2)} gives $w_3=w_4$, $u_2=u_3$, $u_1=u_3$, $w_0=\eta$; and \textup{(S3)} then holds. The count and \cref{lem:dictionary} give the corank.
\end{proof}

\begin{lemma}\label{lem:toggles}
Let $I_0$ be a configuration of type $5$, $x_0\in I_0$, and $I_\gamma$ a set of new indices with $Y_{I_\gamma}=Z_{I_\gamma}=0$ such that $\sum_{p\in I_\gamma}a_{xp}=\sum_{p\in I_\gamma}a_{px}=0$ for every $x\in I_0\setminus\{x_0\}$. Let the bits $\tau_p=a_{px_0}$ $(p\in I_\gamma)$ be free, all other data fixed. Let $\mathsf c$ be a coordinate of $I_0\setminus\{x_0\}$. If $\mathsf M(I_0)^{(\mathsf c)}$ is invertible, then $\mathsf M(I_0\cup I_\gamma)^{(\mathsf c)}$ is invertible for some $\tau\in\FF_2^{I_\gamma}$.
\end{lemma}

\begin{proof}
Changing $\tau_p$ changes $a_{px_0}$ and $a_{x_0p}$, so it adds $(\mathbf e_{x_0}+\mathbf e_p)(\mathbf e_{x_0}+\mathbf e_p)^{\top}$ to $\mathsf A$, and adds the corresponding off-diagonal blocks to $\mathsf M$. Let $\mathsf T$ be the change of basis $\mathbf e_{x_0}\mapsto\mathbf e_{x_0}+\one_{I_\gamma}$ on both blocks. Then $\mathsf T^{\top}(\mathbf e_{x_0}+\mathbf e_p)=\mathbf e_p$, so in $\mathsf M'=\mathsf T^{\top}\mathsf M(I_0\cup I_\gamma)\mathsf T$ the bit $\tau_p$ enters only the two entries $(U_p,W_p)$ and $(W_p,U_p)$, additively. With $\mathbf f=\mathbf e_{x_0}+\one_{I_\gamma}$, the entries of $\mathsf M'$ between $\mathbf f$ and the coordinates of $I_0$ are those of $\mathsf M(I_0)$ plus the sums $\sum_{I_\gamma}y$, $\sum_{I_\gamma}a_{xp}$, $\sum_{I_\gamma}a_{px}$, which vanish by hypothesis; the entries $(U_{\mathbf f},U_{\mathbf f})$ and $(W_{\mathbf f},W_{\mathbf f})$ are $0$ and $z_{x_0}+Z_{I_\gamma}=z_{x_0}$, and the entry $(U_{\mathbf f},W_{\mathbf f})$ is
\begin{align*}
\mathbf f^{\top}\mathsf A\mathbf f&=\mathsf A_{x_0x_0}+\sum_{p\in I_\gamma}(\mathsf A_{x_0p}+\mathsf A_{px_0})+\sum_{p,p'\in I_\gamma}\mathsf A_{pp'}\\
&=\mathsf A_{x_0x_0}(I_0)+\sum_{I_\gamma}a_{x_0p}+y_{x_0}Y_{I_\gamma}+\sum_{I_\gamma}a_{px_0}=\mathsf A_{x_0x_0}(I_0),
\end{align*}
with $\mathsf A=\mathsf A(I_0\cup I_\gamma)$: each $a_{pp'}$ with $p,p'\in I_\gamma$ occurs twice, so
\[
\sum_{p,p'\in I_\gamma}\mathsf A_{pp'}=\sum_{p\in I_\gamma}\sum_{x\in I_0}a_{px}=\sum_{I_\gamma}a_{px_0}
\]
by the hypothesis on $I_\gamma$, and $\sum_{I_\gamma}(a_{x_0p}+a_{px_0})=y_{x_0}Y_{I_\gamma}$; and the other entries on $I_0$ are unchanged. So $\mathsf M'$ restricted to $I_0$ is $\mathsf M(I_0)$. By \cref{lem:inv}, $\det\mathsf M'^{(\mathsf c)}$ is, as a function on $\FF_2^{I_\gamma}$, multilinear in $\tau$, and the coefficient of $\prod_p\tau_p$ is $\det\mathsf M(I_0)^{(\mathsf c)}=1$. A nonzero multilinear polynomial over $\FF_2$ has a nonzero value. Since $\mathsf T$ fixes the hyperplane $x_{\mathsf c}=0$, $\det\mathsf M'^{(\mathsf c)}=\det\mathsf M(I_0\cup I_\gamma)^{(\mathsf c)}$.
\end{proof}

\begin{proof}[Proof of \cref{prop:construction}]
Let $I_\beta=\{b_1,\dots,b_{|I_\beta|}\}$ be the set of primes of $\beta$, with $b_1$ the least, and $I_\gamma$ the set of primes of $\gamma$. For $b\in I_\beta$ and $1\le i\le|I_\beta|-1$ let $\mathsf C_{b,i}=[b\in\{b_1,b_{i+1}\}]$, and put $\mathsf C_b=\sum_i\mathsf C_{b,i}$ and $z_b=\sym2b$. For $\tau\in\FF_2^{I_\gamma}$, chosen below, we ask for primes, in this order, all different from the primes of $\beta\gamma$:
\begin{itemize}
\item $\pi_1,\dots,\pi_{|I_\beta|-1}\equiv1\pmod8$ with $\sym{\pi_i}b=\mathsf C_{b,i}$ $(b\in I_\beta)$, $\sym{\pi_i}p=0$ $(p\in I_\gamma)$ and $\sym{\pi_i}{\pi_h}=0$ $(h<i)$;
\item $q_1,q_2,q_3\equiv3$ and $q_4\equiv7\pmod8$ with $\sym{q_1}b=\mathsf C_b+z_b$, $\sym{q_2}b=0$, $\sym{q_3}b=[b=b_1]$ and $\sym{q_4}b=z_b+[b=b_1]$ for $b\in I_\beta$; $\sym q{\pi_i}=0$; $\sym{q_j}{q_i}=0$ for $i<j$; $\sym qp=0$ for $q\in\{q_2,q_3,q_4\}$ and $p\in I_\gamma$; and $\sym{q_1}p=\tau_p$ for $p\in I_\gamma$.
\end{itemize}
Each condition is a residue class modulo $8$ together with prescribed quadratic characters modulo earlier primes, so the Chinese remainder theorem and Dirichlet's theorem give such primes. Put $n=\beta\pi_1\cdots\pi_{|I_\beta|-1}q_1q_2q_3q_4$ and $\delta=q_3q_4\equiv5\pmod8$, and let $I_\pi=\{\pi_i\}$ and $I_q=\{q_1,\dots,q_4\}$. These conditions fix every symbol between primes of $n\gamma$, so the configuration of $n\gamma$ is determined by $\tau\in\FF_2^{I_\gamma}$; we choose $\tau$ below from the configuration alone, and then choose the primes. The sets $I_\beta$, $I_\gamma$ and each $\{\pi_i\}$ have type $1$, and $I_q$ has type $5$, so $n\equiv n\gamma\equiv5\pmod8$.

\emph{The class.} It is $\eta=0$, $u=\one_{I_\beta}$, $w=\mathbf e_{q_3}+\mathbf e_{q_4}$, with $z\cdot u=Z_{I_\beta}=0$. By reciprocity, \mbox{$\sum_b\sym bq=\sum_b\sym qb=0,0,1,1$} for $q=q_1,\dots,q_4$. Row $x$ of \textup{(S1)} reads \mbox{$(\mathsf A\one_{I_\beta})_x+y_xw_x=0$}. For $x\in I_\beta$, $(\mathsf A\one_{I_\beta})_x$ is the sum of the $\sym{x'}x$ with $x'\notin I_\beta$, that is, of $\mathsf C_x$, $\mathsf C_x+z_x$, $0$, $[x=b_1]$ and $z_x+[x=b_1]$, which is $0$, plus $\sym\gamma x=0$ for $n\gamma$; for $x=\pi_i$ it is a column sum of $\mathsf C$; for $x=q$ it is \mbox{$\sym\beta q=0,0,1,1=y_qw_q$}; for $x\in I_\gamma$ it is $\sym\beta x=0$. Row $x$ of \textup{(S2)} reads \mbox{$(\mathsf Aw)_x+y_xw_x+z_x[x\in I_\beta]=0$}. For $x\notin\{q_3,q_4\}$, $(\mathsf Aw)_x=\sym\delta x$, which is \mbox{$\sym{q_3}b+\sym{q_4}b=z_b$} at $b\in I_\beta$ and $0$ elsewhere. For $x=q_3$, $(\mathsf Aw)_{q_3}$ is the sum of $\sym\beta{q_3}=1$, $\sym{q_1}{q_3}=1$, $\sym{q_2}{q_3}=1$ and the $\sym{\pi_i}{q_3}=0$, which is $1=y_{q_3}$ (for $n\gamma$ add \mbox{$\sum_{p\in I_\gamma}\sym p{q_3}=Y_{I_\gamma}=0$}), and likewise at $q_4$. Finally \textup{(S3)} is \mbox{$y_{q_3}+y_{q_4}=0=Y_{I_\beta}$}. None of this involves $\tau$.

\emph{The dimension.} Let $\mathsf k=(\one_{I_\beta}+w,\one_{I_\beta})$, in $\ker\mathsf M$ for both $n$ and $n\gamma$ and every $\tau$ by \cref{lem:row5}, and let $\mathsf c=U_{q_3}$, where $\mathsf k_{\mathsf c}=1$. By \cref{lem:dictionary,lem:deletion}, for $N=n$ and $N=n\gamma$, $\dim\Sel(N)=3$ if and only if $\mathsf M(N)^{(\mathsf c)}$ is invertible. For $n$: by \cref{lem:pinning}, with $a_{\hat\beta q}=0,0,1,1$ for $q=q_1,\dots,q_4$, $\det\mathsf M(n)^{(\mathsf c)}=\det\mathsf M(I')^{(\mathsf c)}$ for the configuration $I'$ of \cref{lem:core}. There $\operatorname{corank}\mathsf M(I')=1$, and the solution $(0,\mathbf e_{\hat\beta},\mathbf e_{q_3}+\mathbf e_{q_4})$ gives by \cref{lem:row5} the kernel vector $(\mathbf e_{\hat\beta}+\mathbf e_{q_3}+\mathbf e_{q_4},\mathbf e_{\hat\beta})$ of $\mathsf M(I')$, whose $U_{q_3}$-entry is $1$; so $\det\mathsf M(I')^{(\mathsf c)}=1$ by \cref{lem:deletion}. For $n\gamma$: apply \cref{lem:toggles} with $I_0$ the set of primes of $n$, $x_0=q_1$ and the same $\mathsf c$. Its hypotheses hold: $Y_{I_\gamma}=Z_{I_\gamma}=0$ as $\gamma\equiv1\pmod8$; for $b\in I_\beta$, $\sum_{p\in I_\gamma}\sym pb=\sym\gamma b=0$ and $\sum_{p\in I_\gamma}\sym bp=\sym\gamma b+y_bY_{I_\gamma}=0$; for $\pi_i$ all symbols with $I_\gamma$ vanish; for $q\in\{q_2,q_3,q_4\}$, $\sum_p\sym qp=0$ and $\sum_p\sym pq=y_qY_{I_\gamma}=0$. So some $\tau$ makes $\mathsf M(n\gamma)^{(\mathsf c)}$ invertible.

\emph{The genus sum.} By \cref{lem:row5}, $\det\mathsf M_5=1$ for both $n$ and $n\gamma$, and by \cref{prop:sigma}, $\Sigma_1(n)$ and $\Sigma_1(n\gamma)$ are odd.
\end{proof}

\subsection*{The genus sum as a determinant}
Smith proves that the sums of Tian, Yuan and Zhang are determinants of matrices such as $\mathsf M_5$ \cite[Theorem~2.2, Table~2]{Smith}. We prove the case needed here, \cref{prop:sigma}, following his recursion, so that it depends only on R\'edei's theorem, \cref{prop:redei}; the spanning forests of \cref{lem:forest} and \cref{lem:parity} replace his induction on monomials. McCarthy's note on row~$5b$ of that table \cite[file \path{docs/research/tyz-5b.md}, \S3]{McCarthy} proves the first identity of \cref{prop:sigma}, and Smith's identity for that row, by the same forest expansion.

For $X\subseteq I$ let $\mathsf A_X$ be the R\'edei matrix of the restricted configuration, $z_X$ the restriction of $z$, and $\mathsf G(X)$ the determinant of $\mathsf A_X$ with one column replaced by $z_X$, which does not depend on the column because $\mathsf A_X\one=0$. Let $\mathsf L(X)$ be the sum, over the partitions of $X$ into blocks of type $1$, of the product of $\mathsf G$ over the blocks, with $\mathsf L(\emptyset)=1$, and $\Sigma_1(I)$ the same sum over the partitions of $I$ with exactly one block of type $5$ and all others of type $1$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:redei}
Let $\delta>1$ be a squarefree integer with $\delta\equiv1\pmod4$ and set of prime factors $X$. Then $\mathsf g(\delta)$ is odd if and only if $\mathsf G(X)=1$. Consequently, for $N\equiv5\pmod8$ with set of prime factors $I$, $\Sigma_1(N)\equiv\Sigma_1(I)\pmod2$.
\end{proposition}

\begin{proof}
This is R\'edei's criterion \cite{Redei}; here is the form we need. Let $L=\Q(\sqrt{-\delta})$, with conjugation $\alpha\mapsto\bar\alpha$; its discriminant is $-4\delta$. The number $\mathsf g(\delta)$ is odd if and only if $\operatorname{Cl}(L)[2]\cap2\operatorname{Cl}(L)=1$. Since conjugation acts on $\operatorname{Cl}(L)$ by inversion, $\operatorname{Cl}(L)[2]$ is the group of classes fixed by conjugation. If $\bar{\mathfrak a}=\alpha\mathfrak a$ then $\Nm(\alpha)=1$, so $\alpha=\mu/\bar\mu$ by Hilbert's Theorem~90, and $\mathfrak a\mu$ is an ideal in the class of $\mathfrak a$ fixed by conjugation. So $\operatorname{Cl}(L)[2]$ consists of the classes of the ideals $\mathfrak a_a$, products of ramified primes of norm $a\mid2\delta$, and, since $L$ has only the units $\pm1$, such an ideal is principal only for $a\in\{1,\delta\}$.

A class $[\mathfrak a]$ is a square if and only if $\Nm\mathfrak a$ is the norm of an element of $L$: if $\mathfrak a=\mathfrak b^2(\lambda)$, then $\mathfrak b^2=(\Nm\mathfrak b)\mathfrak b/\bar{\mathfrak b}$ gives $\Nm\mathfrak a=\Nm(\lambda\Nm\mathfrak b)$; conversely, if $\Nm\mathfrak a=\Nm(\alpha)$, then $\mathfrak a\alpha^{-1}$ has norm $(1)$, so it equals $\mathfrak c/\bar{\mathfrak c}=\mathfrak c^2/(\Nm\mathfrak c)$. By Hasse--Minkowski \cite[Ch.~IV, \S3.2]{SerreCourse}, a positive divisor $a$ of $2\delta$ is a norm if and only if $(a,-\delta)_v=1$ for the quadratic Hilbert symbol at every place $v$. This is automatic at $\infty$ and at odd $p\nmid\delta$, and at $2$ it follows from the others by the product formula \cite[Ch.~III, \S2.1]{SerreCourse}. At $p\in X$, with $a=2^{x_2}\prod_{p'\in X}p'^{x_{p'}}$, the formula for the Hilbert symbol \cite[Ch.~III, \S1.2, Theorem~1]{SerreCourse} gives, additively, $(\mathsf A_Xx)_p+x_2z_p$.

So $a\mapsto[\mathfrak a_a]$ identifies $\operatorname{Cl}(L)[2]\cap2\operatorname{Cl}(L)$ with $\ker[\mathsf A_X\mid z_X]/\langle(\one,0)\rangle$. This is trivial if and only if $[\mathsf A_X\mid z_X]$ has rank $|X|$, which, as $\mathsf A_X\one=0$, is $\mathsf G(X)=1$. For the consequence: every $\delta_i$ in $\Sigma_1(N)$ is $\equiv1\pmod4$, and a factorization is a partition of $I$ with one block of type $5$.
\end{proof}

\needspace{3\baselineskip}
\begin{lemma}\label{lem:inv}
For a symmetric matrix $\mathsf S$ over $\FF_2$, $\det\mathsf S=\sum_\iota\prod_{\iota(x)=x}\mathsf S_{xx}\prod_{\{x,x'\}}\mathsf S_{xx'}$, the sum over the involutions $\iota$ of the index set and the second product over the $2$-cycles of $\iota$.
\end{lemma}

\begin{proof}
In the permutation expansion pair each permutation with its inverse when the two differ; the two products agree by symmetry.
\end{proof}

The next lemma is the case of $\FF_2$ of the all-minors matrix-tree theorem of Chaiken \cite{Chaiken}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:forest}
Let $\mathsf A$ be the R\'edei matrix of a configuration on $I$, and $J,J'\subseteq I$ with $|J|=|J'|$. Then $\det\mathsf A[I\setminus J,I\setminus J']$ \textup{(}rows $I\setminus J$, columns $I\setminus J'$\textup{)} is the sum, weighted by $\prod_{x\notin J}a_{x\psi(x)}$, over the maps $\psi\colon I\setminus J\to I$ with $\psi(x)\ne x$ whose functional graph is a forest with root set $J$ in which each tree contains exactly one element of $J'$.
\end{lemma}

\begin{proof}
Expand over the bijections $f\colon I\setminus J\to I\setminus J'$, and expand each diagonal entry $\mathsf A_{xx}=\sum_{x'\ne x}a_{xx'}$. The terms correspond to the pairs $(\psi,\Delta)$ with $\Delta=\{x:f(x)\ne x\}$ and $\psi=f$ on $\Delta$ for which $f_\Delta$, equal to $\psi$ on $\Delta$ and to the identity off $\Delta$, is a bijection onto $I\setminus J'$. Fix $\psi$. If $\psi$ has a cycle, a valid $\Delta$ contains all of it or none of it; adding or removing the cycle through the least vertex, in a fixed order of $I$, that lies on a cycle is then an involution on the valid $\Delta$ without fixed points, so these terms cancel in pairs. If $\psi$ is a forest with root set $J$, then $f_\Delta$ maps each tree into itself, so it maps the tree minus its root bijectively onto the tree minus $J'$, which forces the tree to contain exactly one element of $J'$; and if that element is $x'$, the only valid choice of $\Delta$ within the tree is the path from $x'$ up to, but excluding, the root.
\end{proof}

Two consequences. Expanding along the replaced column, $\mathsf G(X)=\sum_{x\in X}z_x\mathsf t_x(X)$, where $\mathsf t_x(X)$ is the weighted number of spanning trees of $X$ oriented to the root $x$. And if $Y_X=1$, then also $\one^{\top}\mathsf A_X=0$, so all cofactors of $\mathsf A_X$ are equal, $\mathsf t_x(X)=\mathsf t(X)$ for all $x$, and $\mathsf G(X)=\mathsf t(X)Z_X$; in particular $\mathsf G(X)=0$ for $X$ of type $7$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:expansions}
Let $I$ be a configuration, $x_*\in I$, and $\mathsf E(X)$ the sum, over the partitions of $X$ into blocks of type $3$, of the product of $\mathsf G$ over the blocks. Then\textup{:}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\det\mathsf M(I)=\mathsf E(I)$ if $Y_I=0$, and $\det\mathsf M(I)=0$ if $Y_I=1$. In particular $\det\mathsf M(I)=0$ if $I$ has type $5$.
\item If $Y_I=Z_I=0$, then $\det\mathsf M^{(U_{x_*})}(I)=\sum_{x_*\in X\subseteq I,\ X\text{ of type }1}\mathsf G(X)\det\mathsf M(I\setminus X)$.
\item If $I$ has type $5$, then $\det\mathsf M_5(I)=\sum_{X\subseteq I,\ X\text{ of type }5}\mathsf G(X)\det\mathsf M(I\setminus X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The entries of $\mathsf M$ are $\mathsf M_{U_xU_{x'}}=y_xy_{x'}$ $(x\ne x')$, $\mathsf M_{U_xU_x}=0$, $\mathsf M_{U_xW_{x'}}=\mathsf A_{x'x}$, \mbox{$\mathsf M_{W_xW_{x'}}=0$ $(x\ne x')$} and $\mathsf M_{W_xW_x}=z_x$. In \cref{lem:inv}, an involution pairs each $U_x$ with some $U_{x'}$ or $W_{x'}$, and fixes or pairs each $W_{x'}$. Let $J'$ be the set of $x$ with $U_x$ paired to a $U$, and $J$ the set of $x'$ with $W_{x'}$ fixed. The $U$--$W$ pairs form a bijection $I\setminus J\to I\setminus J'$ contributing $\det\mathsf A[I\setminus J,I\setminus J']$, and the perfect matchings of $J'$ are odd in number, each of weight $y^{J'}=\prod_{x\in J'}y_x$. So, with $z^J=\prod_{x\in J}z_x$,
\[
\det\mathsf M=\sum_{|J'|=|J|\text{ even}}y^{J'}z^J\det\mathsf A[I\setminus J,I\setminus J'].
\]

In $\mathsf M^{(U_{x_*})}$ the vertex $U_{x_*}$ is missing. We count $x_*$ in $J'$, so that the pairs among the $U$'s form a perfect matching of $J'\setminus\{x_*\}$. In $\mathsf M_5$ the border vertex has diagonal entry $0$, entry $\mathsf b_x=y_x+z_x$ with $U_x$ and entry $0$ with each $W_{x'}$, so it pairs with some $U_x$. We count this $x$ in $J'$, so that the pairs among the $U$'s form a perfect matching of $J'\setminus\{x\}$. Hence
\[
\begin{gathered}
\det\mathsf M^{(U_{x_*})}=\sum_{x_*\in J',\ |J'|=|J|\text{ odd}}y^{J'\setminus\{x_*\}}z^J\det\mathsf A[I\setminus J,I\setminus J'],\\
\det\mathsf M_5=\sum_{|J'|=|J|\text{ odd}}\Bigl(\sum_{x\in J'}\mathsf b_xy^{J'\setminus\{x\}}\Bigr)z^J\det\mathsf A[I\setminus J,I\setminus J'].
\end{gathered}
\]

By \cref{lem:forest}, $\det\mathsf A[I\setminus J,I\setminus J']$ is a sum over the spanning forests of $I$ with root set $J$ in which every tree contains exactly one element of $J'$, its mark. With the factor $z^J$, each tree carries the weight $z_{\mathrm{root}}\prod_xa_{x\psi(x)}$, the product over its vertices $x$ other than the root. Summing over the marks, an ordinary tree with vertex set $X$ contributes the factor $Y_X$, the tree marked by the border contributes $Y_X+Z_X$, and the tree containing $x_*$ in $\mathsf M^{(U_{x_*})}$, whose mark is $x_*$, contributes $1$. The number of trees is $|J|$, even for $\mathsf M$ and odd for $\mathsf M^{(U_{x_*})}$ and $\mathsf M_5$.

Group the forests by their vertex partitions. By the first of the two consequences above, the spanning trees on a block $X$, with all roots, have total weight $\mathsf G(X)$. In (1) a block $X$ contributes $Y_X\mathsf G(X)$, which by the second consequence is $0$ unless $X$ has type $3$. The number of blocks is then $\equiv Y_I$. Since each block also has $Z_X=1$, a partition of a set $V$ into blocks of type $3$ has a number of blocks $\equiv Y_V$ and $\equiv Z_V$; so $\mathsf E(V)=0$ if $V$ has type $5$. In (2) and (3) let $X$ be the block of the tree containing $x_*$, or of the tree marked by the border. The other trees have type $3$ and are even in number, so $Y_X=Y_I=0$, and they give $\mathsf E(I\setminus X)=\det\mathsf M(I\setminus X)$ by (1). In (2), $X$ of type $5$ would leave $I\setminus X$ of type $5$, where $\mathsf E=0$. In (3) the factor $Y_X+Z_X=Z_X$ forces type $5$.
\end{proof}

\needspace{3\baselineskip}
\begin{lemma}\label{lem:parity}
If $Y_I=Z_I=0$, then $\operatorname{corank}\mathsf M(I)$ is even, and $\det\mathsf M^{(U_x)}(I)=\det\mathsf M(I)$ for every $x\in I$.
\end{lemma}

\begin{proof}
Let $\mathsf S=\mathsf M(I)$ and let $\mathsf d=(0,z)$ be its diagonal. With $\one$ also denoting the all-ones vector of $\FF_2^I\times\FF_2^I$, \eqref{eq:facts} gives $\mathsf S\one=\mathsf d$. For the form $\langle x,x'\rangle=x^{\top}\mathsf Sx'$ we have \mbox{$\langle x,x\rangle=\mathsf d\cdot x=\langle\one,x\rangle$} and $\langle\one,\one\rangle=Z_I=0$. If $\mathsf d=0$, the form is alternating and has even rank. Otherwise $\mathsf V=\{x:\langle\one,x\rangle=0\}$ is a hyperplane containing $\one$ and $\ker\mathsf S$, the form is alternating on $\mathsf V$, and its radical there is $\ker\mathsf S+\langle\one\rangle$; so $\dim\ker\mathsf S$ is even. Now $\det\mathsf S^{(U_x)}=\operatorname{adj}(\mathsf S)_{U_xU_x}$. If $\operatorname{corank}\mathsf S\ge2$, the adjugate vanishes. If $\mathsf S$ is invertible, then $\operatorname{diag}(\mathsf S^{-1})=\mathsf S^{-1}\mathsf d=\one$, so $\operatorname{adj}(\mathsf S)_{U_xU_x}=1=\det\mathsf S$.
\end{proof}

\begin{proposition}[{\cite[Theorem~2.2]{Smith}}]\label{prop:sigma}
If $X$ has type $1$, then $\det\mathsf M(X)=\mathsf L(X)$. If $I$ has type $5$, then $\det\mathsf M_5(I)=\Sigma_1(I)$. Hence $\Sigma_1(N)\equiv\det\mathsf M_5(N)\pmod2$ for $N\equiv5\pmod8$.
\end{proposition}

\begin{proof}
For type $1$ use induction on $|X|$: for $x_*\in X$, by \cref{lem:parity} and \cref{lem:expansions}(2), $\det\mathsf M(X)=\det\mathsf M^{(U_{x_*})}(X)=\sum_{x_*\in X'}\mathsf G(X')\mathsf L(X\setminus X')=\mathsf L(X)$, sorting partitions by the block containing $x_*$. The second assertion is \cref{lem:expansions}(3) with the first; the last is \cref{prop:redei}.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT Astra~6.2 (OpenAI) were used throughout this work, in the mathematical research, in checking the proofs and in the writing, under the authors' direction. The authors read and approved the final manuscript and take full responsibility for its content.

\bibliographystyle{amsplain}
\bibliography{refs}
\enlargethispage{3\baselineskip}

\end{document}